\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amssymb,mathtools,booktabs,longtable,tikz}
\usepackage[a4paper,margin=1.15in]{geometry}
\usepackage[section]{placeins}
\usepackage[hidelinks]{hyperref}

\hypersetup{pdftitle={Every 58 points contain a convex heptagon},pdfauthor={Mack Grenfell, Wilhelm Klopp, Leo Ubbiali, Dave Askey, James Robert Brisbourne, Josh McStay, Johann Klopp, Lorenz K\"obis, Lukas Koebis}}

\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem*{definition}{Definition}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\ES}{\operatorname{ES}}
\newcommand{\key}[1]{\texttt{#1}}
\newcommand{\rev}[1]{\overline{#1}}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cC}{\mathcal C}
\newcommand{\hash}[1]{{\scriptsize\texttt{#1}}}
\numberwithin{equation}{section}
\title{Every 58 points contain a convex heptagon}
\author{Mack Grenfell}
\author{Wilhelm Klopp}
\author{Leo Ubbiali}
\author{Dave Askey}
\author{James Robert Brisbourne}
\author{Josh McStay}
\author{Johann Klopp}
\author{Lorenz K\"obis}
\author{Lukas Koebis}
\date{27 December 2026}


\begin{document}
\begin{abstract}
We prove that every $58$ points in the plane, no three on a line, contain the vertices of a convex heptagon, so that $\ES(7)\le58$. The best bound known to us was our $60$. A signed order is an abstract version of a finite set of points without a convex heptagon, seen from a vertex of its hull. Let $b$ be a number such that every signed order without six-cups has at most $b$ points. We show $\ES(7)\le b+16$. By our paper on $60$ points one can take $b=42$. The proof has three steps. First, in every nonempty finite set in general position without a convex heptagon one can delete at most three points such that some vertex of the hull of the rest is not a corner of a triangle of a certain kind. Second, the view from this vertex has a set of points that contains an end of every six-cup and avoids the ends of all five-caps. Third, the order can be changed, without changing the number of its points, into an order in which at most eleven points meet all six-cups. The third step uses $29$ propositional formulas. A SAT solver refuted them, and other programs replayed the certificates. The bound $b=42$ rests on $4{,}682$ further formulas. AI systems found the proof and checked it. No person has checked it, it has not been peer reviewed, and there is no formal proof of the whole.
\end{abstract}
\maketitle

\section{Introduction}\label{intro}

Let $\ES(n)$ be the least number such that every $\ES(n)$ points in the plane, no three on a line, contain the vertices of a convex $n$-gon. Erd\H{o}s and Szekeres \cite{ES35,ES60} proved that $\ES(n)$ exists and is at least $2^{n-2}+1$, and they conjectured equality. For $n=7$ the conjectured value is $33$. Rey Gonz\'alez \cite{RG} proved $\ES(7)\le69$. We lowered this to $68$ in \cite{G}, to $67$ in \cite{H}, to $66$ in \cite{I}, to $65$ in \cite{J}, to $63$ in \cite{K} and to $60$ in \cite{L}. Here we prove $\ES(7)\le58$.

\begin{theorem}\label{main}
Every $58$ points in the plane, no three on a line, contain the vertices of a convex heptagon. So $\ES(7)\le58$.
\end{theorem}

As in our earlier papers we use \emph{signed orders}. These are finite ordered sets with a sign for each triple that satisfies three rules (Section~\ref{basic}). If $S$ is a set of points in the plane, no three on a line, without a convex heptagon, and $o$ is a vertex of its hull, then the other points of $S$ in their order around $o$ are a signed order. The definition does not ask that a signed order comes from points. We say that an integer $b$ is a \emph{bound for signed orders without six-cups} if every signed order without a six-cup has at most $b$ points.

\begin{theorem}\label{general}
Let $b$ be a bound for signed orders without six-cups. Then $\ES(7)\le b+16$.
\end{theorem}

There is no other condition on the integer $b$. No step of the proof compares $b$ with another number, and $b$ is used only once, in the last count (Section~\ref{count}).

By \cite[Theorem~92]{L}, $b=42$ is a bound for signed orders without six-cups. This gives Theorem~\ref{main}. We use this theorem as it is stated there and do not prove it again. By \cite[Proposition~5]{J}, $b=44$ is a bound, too. So Theorem~\ref{general} gives $\ES(7)\le60$ without \cite[Theorem~92]{L}. A smaller $b$ would give a smaller bound without any change in the proof. We do not claim that a bound smaller than $42$ is known. A bound that holds only for signed orders that come from points in the plane would not be enough, because we apply it to an order that has been changed.

\subsection*{What is new}
In \cite{G} to \cite{L} all vertices of the hull are treated alike, and three views are compared with one another. Here we compare views only to choose a vertex. After that one view is used, the one from this vertex.
\begin{itemize}
\item We call a triangle with corners in $S$ \emph{saturated} if each of its sides belongs to a convex hexagon whose other four vertices lie inside the triangle. A vertex of the hull is \emph{free} if it is not a corner of a saturated triangle. We show that one can delete at most three points from a nonempty $S$ such that the rest is not empty and has a free hull vertex (Theorem~\ref{three}).
\item In the view from a free vertex no six-cup is supported by a five-cap at its first point and a five-cap at its last point. From this we get a set $B$ of points, the \emph{paid set}, that contains an end of every six-cup, no end of a five-cap, and at most one end of each four-cap (Theorem~\ref{paid}).
\item We may exchange neighbouring points of the order, one in $B$ and one outside, if certain signs allow it, and we may remove a point from $B$ if the rules for $B$ still hold. This does not change the number of points of the order. Among all pairs of an order and a set $B$ that can be reached we take one with the smallest $B$. Then in some order that can be reached from it by exchanges all six-cups are met by at most eleven points (Theorem~\ref{eleven}). These eleven points need not belong to $B$.
\end{itemize}
Theorem~\ref{eleven} replaces the bound for transversals in \cite{I} and the comparison of the three views in \cite{K} and \cite{L}. None of the formulas of those papers is used here, apart from those behind the number $b$.

\subsection*{Outline}
Section~\ref{basic} recalls signed orders. Section~\ref{view} describes the view from a hull vertex and saturated triangles. In Section~\ref{matching} we compare two saturated triangles, and in Section~\ref{colours} we use this to give each corner of a saturated triangle one of three colours. Sections~\ref{support} and~\ref{finite} contain two local statements about caps at the ends of a six-cup. Sections~\ref{ranks} and~\ref{closing} prove that three deletions are enough. These sections are about points in the plane and use no formula. Section~\ref{payment} constructs the paid set, and Section~\ref{exchange} treats the exchanges. Section~\ref{paths} selects six-cups with the help of flows, and Section~\ref{places} finds orders in which certain payments come shortly before certain points. In Section~\ref{cases} we go through the cases $|B|\ge17$, $|B|=16$, $15$, $14$, $13$, $12$ and $|B|\le11$. Section~\ref{count} contains the final count. Section~\ref{formulas} describes the $29$ formulas and gives the reason for every group of clauses. Section~\ref{checks} says what was checked and what was not.

\subsection*{What the result rests on}
\begin{enumerate}
\item[(a)] The arguments of this paper. No proof checker has checked them as a whole.
\item[(b)] The unsatisfiability of the $29$ formulas of Section~\ref{formulas}, and the arguments there that a counterexample would satisfy all clauses of at least one of them.
\item[(c)] For Theorem~\ref{main}: the bound $b=42$, that is, \cite[Theorem~92]{L}. It rests on the unsatisfiability of $4{,}682$ other formulas. The deduction of the bound from these formulas has been checked in Lean, but no person has compared the Lean statement with the definitions. That the formulas are unsatisfiable is an assumption of the Lean theorem \cite[Section~14.6]{L}. We did not check these formulas again for this paper.
\item[(d)] The refutations. The solver CaDiCaL \cite{Cad} found them, and other programs replayed its certificates. These programs and the records of the runs have to be trusted, the solver does not.
\end{enumerate}
The count has no slack. An error of $1$ in $b$, in the number three of deletions or in the number eleven of Theorem~\ref{eleven} would change the result.

The proof was found by AI systems. Section~\ref{checks} says what other AI systems checked. No person has checked it, and it has not been peer reviewed. The same holds for \cite{G} to \cite{L}.

\section{Signed orders}\label{basic}

We recall the definitions and facts that we need from \cite[Section~2]{L}. Let $Q$ be a finite ordered set in which every triple $x<y<z$ has a sign $[x,y,z]\in\{+,-\}$. We call the elements of $Q$ points. A set of at least two points is a \emph{cup} if all its triples are positive and a \emph{cap} if all its triples are negative. A $k$-cup and a $k$-cap have $k$ points and $k-1$ \emph{edges}. We write a cup or a cap as a list in increasing order. It \emph{starts} at its first point, \emph{ends} at its last point, and both are its \emph{ends}. The other points are its \emph{inner points}.

\begin{definition}
A \emph{signed order} is a finite ordered set with a sign for each triple $x<y<z$ such that
\begin{enumerate}
\item[(S1)] for $i<j<k<l$ the sequence $[i,j,k],[i,j,l],[i,k,l],[j,k,l]$ changes sign at most once,
\item[(S2)] there is no seven-cup, and a cup and a cap with the same two ends have together at most $8$ points, where the ends are counted twice,
\item[(S3)] there is no six-cap.
\end{enumerate}
\end{definition}
Every subset of a signed order is a signed order. The empty set is one. The \emph{reversal} $\rev Q$ of $Q$ has the reverse order and the same sign for every triple. It is again a signed order, with the same cups and caps. Every statement below has a mirror statement, which we get by applying it to $\rev Q$.

\smallskip\noindent\textbf{Four signs.} We call (S1) the \emph{four-sign rule}, and we speak of \emph{the four signs of} $i<j<k<l$, always in the order of (S1). If two of the four signs are known and equal, the signs between them are the same. If two are known and different, the signs before the first one are equal to the first one, and those after the second one are equal to the second one. In particular, if $[i,j,k]=[j,k,l]$, all four signs agree. So a set with at least two points is a cup or a cap if and only if its consecutive triples have the corresponding sign. We use this all the time.

\smallskip\noindent\textbf{Six-cups.} Let a six-cup of a signed order begin with $s,t$ and end with $z,e$.
\begin{itemize}
\item \emph{Chord property.} If $s<i<e$, then $[s,i,e]=+$. Otherwise $s,i,e$ is a cap, and it has together with the six-cup $9$ points, against (S2). This holds for all points $i$ between $s$ and $e$.
\item \emph{Nonextension.} If $i<s$, then $[i,s,t]=-$, and if $j>e$, then $[z,e,j]=-$. Otherwise there is a seven-cup.
\end{itemize}
There is also nonextension for caps. If a five-cap begins with $s,t$ and ends with $z,e$, then $[i,s,t]=+$ for $i<s$ and $[z,e,j]=+$ for $j>e$, by (S3).

\begin{lemma}\label{promote}
Let $g<u<x$, where $u$ and $x$ are consecutive in the order, let $[g,u,x]=+$, and let $u,f,h,\dots$ be a six-cup. Then $x<f$, and $x,f,h,\dots$ is a six-cup.
\end{lemma}
\begin{proof}
By nonextension $[g,u,f]=-$. So $f\ne x$ and $x<f$. The first two of the four signs of $g<u<x<f$ are $+,-$. So $[u,x,f]=-$. The first of the four signs of $u<x<f<h$ is $-$ and the third one is $+$. So $[x,f,h]=+$.
\end{proof}
We say that we \emph{promote} the start of the six-cup from $u$ to $x$. By reflection we can promote an end.

\smallskip\noindent\textbf{Ranks.} For $x<y$ let $I(x,y)$ and $D(x,y)$ be the largest numbers of edges in a cup and in a cap whose last edge is $xy$, and let $O(x,y)$ and $W(x,y)$ be the same numbers for cups and caps whose first edge is $xy$. All four are at least $1$, and
\begin{equation}\label{sums}
I(x,y)+O(x,y)\le6,\qquad D(x,y)+W(x,y)\le5 .
\end{equation}
If $[x,y,z]=+$, then
\begin{equation}\label{grow}
\begin{gathered}
I(y,z)\ge I(x,y)+1,\qquad O(x,y)\ge O(y,z)+1,\\
I(x,z)\ge I(x,y),\qquad O(x,z)\ge O(y,z),
\end{gathered}
\end{equation}
and if $[x,y,z]=-$, the same holds with $D,W$ in place of $I,O$.

\smallskip\noindent\textbf{Slopes.} By \cite[Lemma~9]{I} one can assign different integers $\mu(i,j)$ to the pairs $i<j$ of a signed order such that for $i<j<k$
\begin{equation}\label{slopes}
[i,j,k]=+\iff\mu(i,j)<\mu(j,k).
\end{equation}

\smallskip\noindent\textbf{Transversals.} Let $F$ be a family of six-cups. A \emph{transversal} of $F$ is a set of points that meets every member of $F$. The \emph{cost} of $F$ is the least size of a transversal. A transversal of a signed order is one of the family of all its six-cups. If we remove the points of a transversal from a signed order, the rest is a signed order without six-cups.

\smallskip\noindent\textbf{Orientations.} An \emph{alternating orientation} $\chi$ on a finite set assigns a sign $\chi(x,y,z)$ to any three different elements and changes its sign when two arguments are exchanged. In particular $\chi(x,y,z)=\chi(y,z,x)$.

\begin{lemma}[{\cite[Lemma~8]{L}}]\label{heptagon}
Let a linear order on a finite set $Q$ and an alternating orientation $\chi$ on $Q$ be given such that the signs $[i,j,k]=\chi(i,j,k)$ for $i<j<k$ satisfy \textup{(S1)}. Then $Q$ is a signed order if and only if it has no six-cap and there are no seven different elements $z_1,\dots,z_7$ of $Q$ such that all $\chi(z_i,z_j,z_k)$ with $i<j<k$ are equal.
\end{lemma}

\section{The view from a hull vertex}\label{view}

In this section and up to Section~\ref{closing} all points are points of the plane. $S$ is a finite set of points, no three on a line, without a convex heptagon. We write $[i,j,k]$ for the orientation of three different points, in any order: it is $+$ if $i,j,k$ is a left turn. So $[i,j,k]=[j,k,i]=-[j,i,k]$. A vertex of the convex hull of a set is a \emph{hull vertex} of the set. If the set has one or two points, all its points are hull vertices.

We call a list of points \emph{positive} if $[p_i,p_j,p_k]=+$ for all $i<j<k$, and \emph{negative} if all these signs are $-$. A list with at least three points is positive if and only if it is the list of the vertices of a convex polygon, counterclockwise from some vertex. So a rotation of a positive list is positive, and the reverse of a positive list is negative.

\smallskip\noindent\textbf{The view.} Let $o$ be a hull vertex of a finite set $M$ of points. We order $M\setminus\{o\}$ by
\begin{equation}\label{order}
i<j\iff[o,i,j]=- .
\end{equation}
We call this order \emph{the view from $o$}. To see that it is a linear order, we move $o$ to the origin such that all other points of $M$ have a positive second coordinate, and we apply the map $(x,y)\mapsto(x/y,-1/y)$ to $M\setminus\{o\}$. In homogeneous coordinates it is the linear map $(x,y,1)\mapsto(x,-1,y)$ with determinant $1$, followed by a division by $y>0$. So it keeps the orientation of every triple. The points $i,j$ satisfy \eqref{order} if and only if the image of $i$ has the smaller first coordinate. So we can think of the view as the order from left to right of a set of points in the plane. For $i<j<k$ the sign of the triple is $[i,j,k]$. A cup is a positive list and a cap a negative list that is increasing in the view.

The four-sign rule holds in the view, because the slope of $i,k$ lies between the slopes of $i,j$ and of $j,k$. A seven-cup is a convex heptagon. A six-cap forms one together with $o$, since $[o,i,j]=-$ for $i<j$. If $M$ has no convex heptagon, the view is a signed order by Lemma~\ref{heptagon}. We may use the view of any subset $M$ of $S$ from any of its hull vertices. An orientation does not depend on the view, but the order does.

We use one more fact about convex polygons.

\begin{lemma}\label{arcs}
Let a positive or a negative list with at least three points be given whose points belong to $M\setminus\{o\}$. In the view from $o$ the points increase from the first one to the last one along both arcs of the polygon. In particular, if a point comes after both of its neighbours, it is the last point of the polygon in the view, and if it comes before both of its neighbours, it is the first one in the view.
\end{lemma}
\begin{proof}
The map above sends convex polygons to convex polygons. A vertical line that meets the inside of a convex polygon meets the boundary in exactly two points. So the first coordinate has only one local maximum and one local minimum among the vertices.
\end{proof}

\smallskip\noindent\textbf{Saturated triangles.} A triangle with corners in a set $M$ is \emph{saturated in $M$} if for each of its sides there are four points of $M$ strictly inside the triangle that form a convex hexagon together with the two ends of the side. The four points are \emph{witnesses} for the side. Witnesses for different sides may coincide. A triangle that is saturated in a subset of $M$ is saturated in $M$. A hull vertex of $M$ is \emph{free} in $M$ if it is not a corner of a triangle that is saturated in $M$.

Let $x,y,z$ be a triangle with $[x,y,z]=+$. A point $p$ is $\alpha x+\beta y+\gamma z$ with $\alpha+\beta+\gamma=1$, and the signs of $\alpha,\beta,\gamma$ are
\begin{equation}\label{bary}
[p,y,z],\qquad[x,p,z],\qquad[x,y,p].
\end{equation}
We call $\alpha$ the coordinate of $p$ at $x$, and so on. For $[x,y,z]=-$ the signs of the coordinates are the negatives of these. We say that $p$ is \emph{beyond} the corner $x$ if $\alpha>0$ and $\beta,\gamma<0$. Then $\alpha>1$, and $x$ lies strictly inside the triangle $p,y,z$, which contains the triangle $x,y,z$.

\begin{lemma}\label{beyond}
Let a triangle be saturated in $S$. Every other point of $S$ lies strictly inside it or is beyond exactly one of its corners.
\end{lemma}
\begin{proof}
No coordinate of $p$ is $0$, and they are not all negative. Suppose that exactly one is negative, say the one at $x$. Let $K$ be a convex hexagon with the side $yz$ and four vertices inside the triangle, and let $v$ be the neighbour of $y$ on $K$ that is not $z$. In the directions $z-y$ and $x-y$ the point $v$ has two positive coefficients, while $p$ has a positive one at $z-y$ and a negative one at $x-y$. So $p$ and $z$ are on the same side of the line $yv$. The same holds at $z$. So $p$ is on the inner side of the two edges of $K$ next to $yz$, and on the outer side of $yz$. The edges of a convex polygon that are visible from an outer point are consecutive. So $yz$ is the only visible one, and $K$ and $p$ form a convex heptagon, a contradiction.
\end{proof}

\begin{lemma}\label{triangle}
Let $o$ be a hull vertex of a set $M\subseteq S$ that contains the corners of a triangle that is saturated in $S$. We use the view of $M$ from $o$.
\begin{enumerate}
\item[(i)] If $o$ is not a corner, let $l<m<r$ be the corners. Then $[l,m,r]=+$ and $o$ is beyond $m$. If $o$ is a corner, let $l<r$ be the other two and put $m=o$. Again $[l,m,r]=+$.
\item[(ii)] Points of $M$ inside the triangle lie strictly between $l$ and $r$. Points beyond $l$ come before $l$, and points beyond $r$ come after $r$. If $m=o$, no point of $M$ is beyond $m$, and every point $p$ with $l<p<r$ is inside.
\item[(iii)] Let $M$ contain witnesses for the side $lr$. Together with $l$ and $r$ they form a six-cup from $l$ to $r$.
\item[(iv)] Let $M$ contain witnesses for the side $lm$. In a suitable order $p_1,\dots,p_4$ they give a negative list $l,p_1,\dots,p_4,m$. If $m=o$, then $l,p_1,\dots,p_4$ is a five-cap. Let $M$ contain witnesses for the side $mr$. In a suitable order they give a negative list $m,p_1,\dots,p_4,r$. If $m=o$, then $p_1,\dots,p_4,r$ is a five-cap.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) If $m=o$, then $[l,o,r]=-[o,l,r]=+$. Otherwise $[o,m,r]=-$, $[l,o,r]=+$ and $[l,m,o]=[o,l,m]=-$. If $[l,m,r]=-$, exactly one coordinate of $o$ is negative by \eqref{bary}, against Lemma~\ref{beyond}. So $[l,m,r]=+$, and $o$ is beyond $m$.

(ii) The function $\det(o,l,\cdot)$, whose sign is the orientation, is affine. It is $0$ at $l$, negative at $r$, and negative at $m$ or $0$ if $m=o$. So it is negative inside the triangle, and it is positive at a point beyond $l$, whose coordinates at $m$ and $r$ are negative. This is the claim about $l$. The claim about $r$ is the mirror statement. Let $m=o$. A point beyond $o$ would have $o$ inside a triangle, but $o$ is a hull vertex. If $l<p<r$, then $[p,o,r]=-[o,p,r]=+$ and $[l,o,p]=-[o,l,p]=+$. So at least two coordinates are positive, and $p$ is inside by Lemma~\ref{beyond}.

(iii) The closing side $rl$ of the hexagon is an edge of the triangle $l,m,r$ in its positive direction. So the hexagon, counterclockwise from $l$, is a positive list $l,w_1,\dots,w_4,r$. We have to show that it is increasing, that is, that $o$ is strictly to the right of each edge $vv'$ of this path. The corners $l$ and $r$ are weakly to the left. The edge meets the inside of the triangle, so $m$ is strictly to the right, since otherwise the whole inside of the triangle is strictly to the left. If $m\ne o$, then $m$ lies inside the triangle $l,o,r$ by (i). As $l,r$ are weakly to the left and $m$ is strictly to the right, $o$ is strictly to the right.

(iv) The sides $lm$ and $mr$ are edges of the triangle in its positive direction. So the hexagon on $lm$, clockwise from $l$, ends at $m$, and this is the first list. The second one is found in the same way. If $m=o$, we rotate the list to $o,l,p_1,\dots,p_4$. It is negative, so $l<p_1<\dots<p_4$. In the same way $p_1<\dots<p_4<r$ in the second case.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.8,line width=.5pt,every node/.style={font=\small}]
\coordinate (o) at (0,-4.1);
\coordinate (l) at (-4,1.6);\coordinate (r) at (4,1.6);
\draw[black!45] (l)--(o)--(r)--cycle;
\draw (l)--(-2.75,.57)--(-.92,-.01)--(.63,-.45)--(2.68,.36)--(r);
\draw[dashed] (l)--(-2.83,1.17)--(-1.38,-.6)--(-.96,-1.24)--(-.15,-3.33);
\draw[dashed] (.58,-2.07)--(1.03,-.78)--(1.61,.3)--(2.76,1.01)--(r);
\foreach \p in {(l),(r),(o),(-2.75,.57),(-.92,-.01),(.63,-.45),(2.68,.36),(-2.83,1.17),(-1.38,-.6),(-.96,-1.24),(-.15,-3.33),(.58,-2.07),(1.03,-.78),(1.61,.3),(2.76,1.01)} \fill \p circle(1.7pt);
\node[above left=0pt] at (l) {$l$};\node[above right=0pt] at (r) {$r$};\node[below=1pt] at (o) {$o$};
\end{tikzpicture}
\caption{A saturated triangle with the corner $o$. In the view from $o$ the hexagon on the side $lr$ is a six-cup (solid). The hexagons on the other two sides give a five-cap from $l$ and a five-cap to $r$ (dashed). The $15$ points are in general position and contain no convex heptagon.}\label{saturated}
\end{figure}

\smallskip\noindent\textbf{Reflection.} If the plane is reflected, all orientations change, and the view from $o$ is reversed. The sign of each triple in the view does not change. So the mirror statements of Section~\ref{basic} are statements about the reflected set. Saturated triangles and free vertices are not affected.

\section{Two saturated triangles}\label{matching}

\begin{proposition}\label{match}
Let $T\ne T'$ be triangles that are saturated in $S$. There is a bijection between their corners that respects the cyclic order, matches each common corner with itself, and has the following property. If different corners $x$ of $T$ and $x'$ of $T'$ are matched, then either $x'$ is beyond the corner $x$ of $T$ and $x$ is inside $T'$, or $x$ is beyond the corner $x'$ of $T'$ and $x'$ is inside $T$.
\end{proposition}
Most of the work is in the following lemma, which says that the two triangles overlap in a certain view.

\begin{lemma}\label{separation}
Let $o$ be a corner of $T$ and a hull vertex of the set $M$ that consists of the corners of $T$ and $T'$ and of witnesses for all their sides. Let $l<r$ be the other corners of $T$ in the view from $o$. Let $p$ be the first and $q$ the last corner of $T'$ in this view, where $o$ is left out if it is a corner of $T'$. Then $p<r$ and $l<q$.
\end{lemma}
\begin{proof}
The two claims are mirror images of each other. Suppose that $r\le p$. By Lemma~\ref{triangle} there are two six-cups and a five-cap
\[
l,a,b,c,d,r\qquad p,i,j,k,z,q\qquad w,g,h,e,r,
\]
where the cap comes from the side $or$ of $T$, and $l<w$. By nonextension
\begin{align}
[d,r,v]=-,\quad[e,r,v]=+&\qquad\text{for all $v>r$,}\label{sepone}\\
[v,p,i]=-&\qquad\text{for all $v<p$.}\label{septwo}
\end{align}
By the chord property $[l,e,r]=+$, and $[p,v,q]=+$ for $p<v<q$.

\smallskip\noindent\emph{A claim on $w$ and $b$.} Let $r<p$, and suppose that there is a point $t$ with $p<t<q$ and $[r,p,t]=[e,p,t]=+$. We claim that $w<b$. We have $[b,r,p]=-$, since otherwise $l,a,b,r,p,t,q$ is a seven-cup. We have $[h,r,p]=+$ and $[h,e,p]=+$, since otherwise $w,g,h,r,p,i$ or $w,g,h,e,p,i$ is a six-cap by \eqref{septwo}. Suppose $b\le w$. Then $b<h$. The last two of the four signs of $b<h<r<p$ are $-,+$, so $[b,h,r]=-$. In $l<b<h<r$ the second sign is $+$ and the last one is $-$, so $[l,b,h]=+$. In $l<a<b<h$ the first and the third sign are $+$, so $[l,a,h]=+$. If $[a,h,e]=-$, the four-cap $a,h,e,r$ has the same ends as the five-cup $a,b,c,d,r$, against (S2). So $[a,h,e]=+$, and $l,a,h,e,p,t,q$ is a seven-cup, a contradiction. This proves the claim.

\smallskip\noindent\emph{Two caps.} Suppose that there is a five-cap $p,t,v,n,s$ in $M$ with $s<q$. This is the case if $o$ is a corner of $T'$. For $y<p$ we have $[y,p,t]=+$ by nonextension and $[p,t,q]=+$, hence $[y,p,q]=+$. If $r=p$, this contradicts \eqref{sepone} for $y=d$, $v=q$. So $r<p$. The claim applies, since $[r,p,t]=[e,p,t]=+$, and we get $w<b$. In the mirror statement of the claim the two triangles change their roles, and $s,n,v,t,p$ and $q,z,k,j,i,p$ take the places of $w,g,h,e,r$ and $l,a,b,c,d,r$. It needs a point $t'$ with $l<t'<r$ and $[t',r,p]=[t',r,t]=+$. We can take $t'=e$ by \eqref{sepone}, and we get $k<s$. Hence
\[
w<b<c<r<p<i<j<k<s .
\]
We show that $w,b,c,i,j,s$ is a six-cap. If $[w,b,c]=+$, then $w,b,c,d,r$ is a five-cup with the ends of $w,g,h,e,r$. If $[i,j,s]=+$, then $p,i,j,s$ is a four-cup with the ends of $p,t,v,n,s$. Both contradict (S2). Next $[b,c,p]=-$, since otherwise $l,a,b,c,p,t,q$ is a seven-cup, where $[c,p,t]=+$ by nonextension. And $[c,r,p]=-$, since otherwise $l,a,b,c,r,p,t$ is one. With $[r,p,i]=-$ all four signs of $c<r<p<i$ are negative. So $[c,r,i]=[c,p,i]=-$, and with $[b,c,p]=-$ we get $[b,c,i]=-$ from $b<c<p<i$. We have $[r,i,j]=-$, since otherwise $l,e,r,i,j,k,z$ is a seven-cup. With $[c,r,i]=-$ we get $[c,i,j]=-$. So all consecutive triples of $w,b,c,i,j,s$ are negative, a contradiction to (S3).

\smallskip\noindent\emph{The other case.} Now $o$ is not a corner of $T'$. Let $p<m<q$ be the corners, so $[p,m,q]=+$. The point $l$ comes before $p$. So it is not inside $T'$ and not beyond $q$, and its coordinate at $q$ is negative. This says $[p,m,l]=[l,p,m]=-$. If $r=p$, then $[l,e,r]=[e,r,m]=+$ gives $[l,r,m]=+$, a contradiction. So $r<p$. By the chord property
\begin{equation}\label{nolm}
\text{there is no six-cup from $l$ to $m$.}
\end{equation}
In particular $[c,d,m]=[c,r,m]=-$. Let $p,t,v,n,s,m$ be the negative list of the hexagon on the side $pm$. Its other points are inside $T'$, so $p$ is the first one in the view. If $s<m$, then $m$ is the last one by Lemma~\ref{arcs}, and the list is a six-cap. So $m<s$. The coordinate of $s$ at $p$ is positive, so $[s,m,q]=+$, that is,
\begin{equation}\label{msq}
[m,s,q]=- .
\end{equation}

\emph{We show $v<n$.} Suppose $n<v$. By Lemma~\ref{arcs} $m<s<n<v$, and this is a cup. We have $[r,m,s]=-$, since otherwise $l,e,r,m,s,n,v$ is a seven-cup.

Let $w<c$. Then $[w,c,d]=-$, since otherwise the four-cup $w,c,d,r$ has the ends of the five-cap $w,g,h,e,r$. So
\begin{equation}\label{dms}
[d,m,s]=+ ,
\end{equation}
since otherwise $w,c,d,m,s,q$ is a six-cap. If $v<t$, then $d,m,s,n,v,t$ is a six-cup, so $[d,r,t]=+$, against \eqref{sepone}. So $t<v$, and $[d,p,t]=+$, since otherwise the four-cap $d,p,t,v$ has the ends of the five-cup $d,m,s,n,v$. The second of the four signs of $d<r<p<t$ is $-$ and the third is $+$, so
\begin{equation}\label{rpt}
[r,p,t]=+ .
\end{equation}
With $[p,t,q]=+$ we get $[r,p,q]=+$. So the coordinate of $r$ at $m$, whose sign is $[p,r,q]$, is negative. As $r<p$, the point $r$ is beyond $p$, and $[r,m,q]=+$. In $r<m<s<q$ the second sign is $+$ and the last one is $-$. So
\begin{equation}\label{rms}
[r,m,s]=+,
\end{equation}
a contradiction.

Let $c\le w$. For $f\in\{g,h\}$ we have $[f,r,m]=+$, since otherwise $w,f,r,m,s,q$ is a six-cap. With $[c,r,m]=-$ we get $[c,f,r]=-$ from $c<f<r<m$. From $a<c<g<r$ we get $[a,c,g]=+$, and then $[a,b,g]=+$ from $a<b<c<g$. In the same way we get $[l,c,h]=+$ and $[l,a,h]=+$. We have $[b,g,h]=+$, since otherwise the five-cap $b,g,h,e,r$ has the ends of the four-cup $b,c,d,r$. So $[g,h,m]=-$, since otherwise $l,a,b,g,h,m$ is a six-cup, against \eqref{nolm}. Then $[h,m,s]=+$, since otherwise $w,g,h,m,s,q$ is a six-cap. From $l<h<r<m$ we get $[l,h,m]=+$. If $v<t$, then $l,h,m,s,n,v,t$ is a seven-cup. So $t<v$. We have $[a,h,e]=+$, since otherwise $a,h,e,r$ has the ends of $a,b,c,d,r$. If $[h,e,m]=+$, then $[a,h,m]=+$, and $l,a,h,m,s,n,v$ is a seven-cup. So $[h,e,m]=-$, and $[e,m,s]=+$ from $h<e<m<s$. Then $[e,p,t]=+$, since otherwise the four-cap $e,p,t,v$ has the ends of the five-cup $e,m,s,n,v$. We have $[h,e,p]=+$, since otherwise $w,g,h,e,p,i$ is a six-cap. So $l,a,h,e,p,t,q$ is a seven-cup, a contradiction.

This proves $v<n$. By Lemma~\ref{arcs} $p<t<v<n$. If $n<s$, then $p,t,v,n,s$ is a five-cap with $s<q$, and we are in the case of two caps. So $m<s<n$, and $m,s,n$ is a cup. We have \eqref{rpt}, since otherwise $d,r,p,t,v,n$ is a six-cap. As above, \eqref{rpt} implies \eqref{rms}. From $[e,r,p]=[r,p,t]=+$ we get $[e,p,t]=+$. So the claim gives $w<b<c$, and as above we have \eqref{dms}.

Now $[e,t,v]=+$, since otherwise the four-cap $e,t,v,n$ has the ends of the five-cup $e,r,m,s,n$. From $e<p<t<v$ we get $[e,p,v]=+$. We have $[h,e,p]=+$ as before, and $[l,h,e]=+$, since otherwise the four-cap $l,h,e,r$ has the ends of the five-cup $l,a,b,c,r$. So $[e,p,k]=-$, since otherwise $l,h,e,p,k,z,q$ is a seven-cup. In particular $v\ne k$.

If $v<k$, then $e<p<v<k$ gives $[e,v,k]=-$, and $e<p<v<q$ gives $[e,v,q]=+$, since $[p,v,q]=+$. So $[v,k,q]=+$ from $e<v<k<q$ and $[v,z,q]=+$ from $v<k<z<q$. We have $[t,v,z]=+$, since otherwise the four-cap $p,t,v,z$ has the ends of the five-cup $p,i,j,k,z$. From $h<e<p<t$ we get $[h,e,t]=+$. So $l,h,e,t,v,z,q$ is a seven-cup, a contradiction.

So $k<v<n$. Then $[j,k,n]=-$, since otherwise the five-cup $p,i,j,k,n$ has the ends of the four-cap $p,t,v,n$. And $[r,j,k]=-$, since otherwise $l,e,r,j,k,z,q$ is a seven-cup. With $[d,r,j]=-$ we see that $d,r,j,k,n$ is a five-cap. It has the ends of the four-cup $d,m,s,n$, a contradiction.
\end{proof}

\begin{proof}[Proof of Proposition~\textup{\ref{match}}]
Let $M$ be as in Lemma~\ref{separation}. The hull vertices of $M$ are corners. Let $o$ be one of them, and by symmetry let it be a corner of $T$. We use the view from $o$. Let $l<r$ be the other corners of $T$, let $p$ be the first and $q$ the last corner of $T'$ other than $o$, and let $m$ be the third corner of $T'$, which may be $o$. By Lemma~\ref{separation} $p<r$ and $l<q$. We match $l$ with $p$, $o$ with $m$, and $r$ with $q$. This respects the cyclic order by Lemma~\ref{triangle}(i).

If $m=o$, the claim follows from Lemma~\ref{triangle}(ii). For example, if $l<p$, then $l<p<r$, so $p$ is inside $T$, and $l$ comes before $p$, so it is neither inside $T'$ nor beyond $o$ or $q$.

Let $m\ne o$. \emph{We claim $l<m<r$.} Suppose $m\le l$. Then $p<l$. As $o$ is a hull vertex, a point of $M$ that comes before $l$ is beyond $l$ in $T$. So $p$ is beyond $l$, and $m=l$ or $m$ is beyond $l$. In both cases
\begin{equation}\label{mlr}
[l,o,r]=+\quad\text{and}\quad m=l\ \text{ or }\ [m,l,r]=+,
\end{equation}
since the coordinate of $m$ at $o$ is negative in the second case.

If $q<r$, then $l<q<r$, so $q$ is inside $T$ and $[l,q,r]=+$. If $m<l$, the four signs of $m<l<q<r$ give $[m,q,r]=+$, and for $m=l$ this is clear. So the coordinate of $r$ at $p$ in $T'$, whose sign is $[r,m,q]=[m,q,r]$, is positive. But $r$ comes after $q$, so it is beyond $q$ or beyond $m$ and has a negative coordinate at $p$, a contradiction.

If $q\ge r$, then $q$ is the last point of all corners in the view from $o$. So it is a hull vertex of $M$. We look at the view from $q$. In it $o<l$, since $[q,o,l]=[o,l,q]=-$. If $q=r$, then $q$ is a corner of $T$ and $o<l$ are the other ones. If $q>r$, then $q$ is beyond $r$ in $T$. By Lemma~\ref{triangle}(i), applied in the view from $q$, the corner $r$ is between the other two, and the first corner is $o$ and the last one is $l$. In $T'$ we have $[q,m,p]=-[p,m,q]=-$, so $m<p$ in the view from $q$. We claim that $l\le m$ in this view. Let $m\ne l$. We have to show $[q,l,m]=[l,m,q]=-$, that is, $[m,l,q]=+$. For $q=r$ this is \eqref{mlr}. For $q>r$ the coordinate of $q$ at $o$ in $T$ is negative, so $[l,r,q]=+$, and the four signs of $m<l<r<q$ give the claim. So in the view from $q$ all corners of $T$ other than $q$ come before or at the first of the two corners $m<p$ of $T'$. This contradicts Lemma~\ref{separation} for the pair $T',T$ and the hull vertex $q$. So $l<m$, and by reflection $m<r$.

So $m$ is inside $T$, and $o$ is beyond $m$ in $T'$ by Lemma~\ref{triangle}(i). This is the property for the pair $o,m$. Now consider $l$ and $p$. We claim $[l,m,q]=+$. If $q=r$, this holds because $m$ is inside $T$. If $r<q$, then $q$ is beyond $r$ in $T$, so $[l,r,q]=+$, and with $[l,m,r]=+$ we get it from $l<m<r<q$. If $q<r$, the point $r$ comes after $q$, so its coordinate at $p$ in $T'$ is negative and $[m,q,r]=-$. With $[l,m,r]=+$ we get it from $l<m<q<r$. So $l$ is not beyond $m$ in $T'$. If $l<p$, then $p$ is inside $T$, since $l<p<r$, and $l$ is beyond $p$ in $T'$, since it is not inside, not beyond $q$ and not beyond $m$. If $p<l$, then $p$ is beyond $l$ in $T$, and $l$ is inside $T'$, since $p<l<m<q$ excludes that it is beyond $p$ or $q$. The pair $r,q$ is treated by reflection.

A common corner is matched with itself: we have $p<r$, $l<q$ and $l<m<r$ or $m=o$. So the only possible equalities are $l=p$, $r=q$ and $o=m$.
\end{proof}

\section{Three colours}\label{colours}

In this section we suppose that $S$ is not empty and has no free hull vertex. So every hull vertex of $S$ is a corner of a saturated triangle. In particular there are saturated triangles.

\begin{lemma}\label{align}
Let $o$ be a hull vertex of $S$. In the view from $o$ let $l,m,r$ be the corners of a saturated triangle $T$ as in Lemma~\textup{\ref{triangle}(i)}, and let $l',m',r'$ be those of $T'\ne T$. The bijection of Proposition~\textup{\ref{match}} matches $l$ with $l'$, $m$ with $m'$ and $r$ with $r'$.
\end{lemma}
\begin{proof}
Otherwise it is a nontrivial rotation, and after an exchange of $T$ and $T'$ the corner $l$ is matched with $r'$. If $l$ is beyond $r'$ in $T'$ and $r'$ is inside $T$, then $l>r'$ and $r'>l$ by Lemma~\ref{triangle}(ii). If $r'$ is beyond $l$ in $T$ and $l$ is inside $T'$, then $r'<l$ and $l<r'$. So $l=r'$. Then all corners of $T'$ other than $o$ are at or before $l$, and all corners of $T$ other than $o$ are at or after $l$. As $T\ne T'$, there is another matched pair of different corners, and one of them, say the corner $x$ of $T$, is inside the other triangle $T'$. It is not $o$, since $o$ is a hull vertex. So $x\ge l$, but $x<r'=l$, a contradiction. The other case is the same.
\end{proof}

Fix a hull vertex $o$ of $S$. Let $\cA$, $\cB$ and $\cC$ be the sets of all corners $l$, $r$ and $m$ of saturated triangles in the view from $o$. By Lemma~\ref{align} and Proposition~\ref{match} these sets are disjoint: a common corner of two triangles is matched with itself, so it has the same role in both. We call the three sets the \emph{colours}. Each saturated triangle has one corner of each colour. Let $x\ne x'$ have the same colour. We say that $x'$ is \emph{outside} $x$ if $x'$ is beyond $x$ in one, and hence in every, saturated triangle with the corner $x$. (If we fix a triangle with the corner $x'$, Proposition~\ref{match} says that this holds if and only if $x$ is inside the fixed triangle. So it does not depend on the triangle with the corner $x$. With the roles exchanged we see that it does not depend on the triangle with the corner $x'$ either.) By Proposition~\ref{match} exactly one of $x$ and $x'$ is outside the other one, and then the other one is inside every saturated triangle with the first one as a corner. On $\cA$ a point outside $x$ comes before $x$ in the view from $o$, and on $\cB$ it comes after $x$.

The point $o$ belongs to $\cC$, since it is a corner of a saturated triangle, and it is outside all other points of $\cC$ by Lemma~\ref{triangle}(i). The first point of the view from $o$ is a hull vertex of $S$. So it is a corner of a saturated triangle, and being the first point it is in $\cA$ and outside all other points of $\cA$. In the same way the last point of the view is in $\cB$ and outside all other points of $\cB$. We call these points $a_0$, $b_0$ and $c_0=o$.

\begin{lemma}\label{threeviews}
In the view from $c_0$ every saturated triangle has the first corner in $\cA$, the last one in $\cB$ and the third one in $\cC$. In the view from $a_0$ it has the first corner in $\cB$, the last one in $\cC$ and the third one in $\cA$. In the view from $b_0$ it has the first corner in $\cC$, the last one in $\cA$ and the third one in $\cB$.
\end{lemma}
\begin{proof}
The first claim is the definition. Consider $a_0$. By Proposition~\ref{match} $a_0$ is equal to the corner in $\cA$ of a saturated triangle or beyond it, since a hull vertex is not inside a triangle. By Lemma~\ref{triangle}(i) this corner is the third one in the view from $a_0$. If $a,b,c$ are the corners in $\cA,\cB,\cC$, then $[a,c,b]=+$ by the first view, hence $[b,a,c]=+$. So $b$ is the first and $c$ the last corner by Lemma~\ref{triangle}(i). The view from $b_0$ is treated in the same way.
\end{proof}
So the relation ``outside'' is a linear order on each colour, for $\cC$ by the view from $a_0$. We number the points of each colour from the outside to the inside:
\[
\cA=\{a_0,a_1,\dots\},\qquad\cB=\{b_0,b_1,\dots\},\qquad\cC=\{c_0,c_1,\dots\}.
\]
Lemma~\ref{threeviews} says that the names may be rotated: we may start with $a_0$ in place of $c_0$, and then the points $a_i,b_i,c_i$ get the names $c_i,a_i,b_i$. So if a statement about $a_i,b_i,c_i$ is proved without a further assumption that distinguishes the colours, it also holds with $b_i,c_i,a_i$ in their place. For $i<j$ the three views give
\begin{equation}\label{samecolour}
\begin{aligned}
{}[c_0,a_i,a_j]&=[a_0,b_i,b_j]=[b_0,c_i,c_j]=-,\\
[c_0,b_i,b_j]&=[a_0,c_i,c_j]=[b_0,a_i,a_j]=+.
\end{aligned}
\end{equation}

\begin{lemma}\label{threecolour}
For all $a\in\cA$, $b\in\cB$ and $c\in\cC$ we have $[a,b,c]=-$.
\end{lemma}
\begin{proof}
Let $a,b',c'$ be the corners of a saturated triangle $T_a$. We have $[a,b',c']=-$ by Lemma~\ref{triangle}(i). Suppose first that $b$ is equal to $b'$ or outside it, and $c$ is equal to $c'$ or inside it. The triangle $a,b,c'$ contains $T_a$ and has the same orientation, and $c$ is $c'$ or strictly inside it. So $[a,b,c]=-$. The same holds if $c$ is equal to $c'$ or outside it and $b$ is inside $b'$. Now let both be equal to $b',c'$ or outside. Let $\beta_a,\beta_b,\beta_c$ and $\gamma_a,\gamma_b,\gamma_c$ be the coordinates of $b$ and of $c$ in $T_a$. Then $\beta_b=1+|\beta_a|+|\beta_c|>|\beta_c|$ and $\gamma_c=1+|\gamma_a|+|\gamma_b|>|\gamma_b|$. So $\beta_b\gamma_c-\beta_c\gamma_b>0$, and $[a,b,c]=[a,b',c']=-$.

So the claim holds unless $b$ and $c$ are both strictly inside $T_a$. In the same way it holds unless $a$ and $c$ are strictly inside a saturated triangle $T_b$ with the corner $b$, and $a$ and $b$ strictly inside a saturated triangle $T_c$ with the corner $c$. Suppose that all this is the case. Then $c\ne c_0$, and in the view from $c_0$ we have $a<c$, because $c$ is inside $T_a$, and $c<b$, because $c$ is inside $T_b$. Consider the picture in which the view is the order from left to right. Let $l<c<r$ be the corners of $T_c$. Since $[l,c,r]=+$, the corner $c$ is below the line $lr$. The line through $c$ that is parallel to $lr$ has $T_c$ except $c$ strictly above it, in particular $a$ and $b$. As $a$ is to the left and $b$ to the right of $c$, we get $[a,c,b]=+$.
\end{proof}

\begin{lemma}\label{halfplane}
Let $x=a_i$. The points of $\cB\cup\cC\cup\{a_j:j>i\}$ lie in an open half-plane whose boundary contains $x$, and all $a_j$ with $j>i$ are strictly inside the triangle $x,b_0,c_0$. The corresponding statements hold for the other colours.
\end{lemma}
\begin{proof}
For $j>i$ the signs $[a_j,b_0,c_0]$, $[x,a_j,c_0]=[c_0,x,a_j]$ and $[x,b_0,a_j]=-[b_0,x,a_j]$ are negative by Lemma~\ref{threecolour} and \eqref{samecolour}. So $a_j$ is inside the triangle, by \eqref{bary} and the remark after it. Now it is enough to consider $\cB\cup\cC$. Measure angles at $x$ clockwise from the direction of $b_0$. By Lemma~\ref{threecolour} the turn from each $b\in\cB$ to each $c\in\cC$ is by an angle between $0$ and $\pi$. So the points of $\cC$ have angles in $(0,\pi)$. Let $\gamma_1\le\gamma_2$ be the least and the largest of them. For each $c$ with the angle $\gamma$, the direction of $b$ is in the arc $(\gamma-\pi,\gamma)$. All these arcs are contained in $(-\pi,\pi)$ and contain $0$. So $b$ has an angle in $(\gamma_2-\pi,\gamma_1)$. So all the directions lie in an arc of length less than $\pi$.
\end{proof}

\begin{lemma}\label{expose}
\begin{enumerate}
\item[(i)] The convex hull of $S$ is the triangle $a_0,b_0,c_0$.
\item[(ii)] Let $x=a_i$, and let $D\subseteq S\setminus\{x\}$ contain all $a_j$ with $j<i$. If $S\setminus D$ has no free hull vertex, then $x$ is a hull vertex of $S\setminus D$. The same holds for the other colours.
\item[(iii)] Let $D$ consist of the first $i$ points of $\cA$, the first $j$ points of $\cB$ and the first $k$ points of $\cC$, and suppose that $a_i$, $b_j$ and $c_k$ exist. If $S\setminus D$ has no free hull vertex, its convex hull is the triangle $a_i,b_j,c_k$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) All hull vertices are coloured. By Lemma~\ref{halfplane} with $i=0$, and its versions for the other colours, all coloured points are in the triangle $a_0,b_0,c_0$.

(ii) Every hull vertex of $S\setminus D$ is a corner of a triangle that is saturated in $S\setminus D$. This triangle is saturated in $S$, so the hull vertex has a colour in $S$. If $x$ is not a hull vertex, all hull vertices are in the open half-plane of Lemma~\ref{halfplane}, and so is their convex hull. But $x$ is not in this half-plane.

(iii) By (ii) these three points are hull vertices. By (i), applied to $S\setminus D$, the hull is a triangle.
\end{proof}

\section{Caps at the ends of a six-cup}\label{support}

\begin{lemma}\label{twocaps}
Let $V_1$ and $V_2$ be views of subsets of $S$, not necessarily from the same point and possibly equal. Let both of them contain $u,x,d,e,r,y$. Let $V_1$ also contain the other points of the two cups below, and $V_2$ the other points of the two five-caps. In $V_1$ let a cup end with $u,x$ and a cup start with $r,y$, where $x<r$, and let the two cups have four edges together, each at least one. In $V_2$ let $u<x$ and $r<y$, and let
\[
x,d,d_2,d_3,d_4\qquad\text{and}\qquad e_1,e_2,e_3,e,r
\]
be five-caps. In $V_1$ let $x<d<r$, $x<e<r$ and $[x,d,r]=[x,e,r]=+$. Then it is not possible that the following holds: if $e<d$ in $V_1$ and $[x,e,d]=[e,d,r]=+$, then $e<d$ in $V_2$.
\end{lemma}
\begin{proof}
Nonextension of the five-caps in $V_2$ gives $[u,x,d]=+$ and $[e,r,y]=+$. In $V_1$ we have $[d,r,y]=-$, since otherwise the first cup, $d$ and the second cup form a cup with $7$ points. In the same way $[u,x,e]=-$. So $d\ne e$. If $d<e$ in $V_1$, the four signs of $u<x<d<e$ give $[x,d,e]=-$, and those of $d<e<r<y$ give $[d,e,r]=-$. So the four signs of $x<d<e<r$ are $-,+,+,-$, a contradiction. Hence $e<d$ in $V_1$. Now $u<x<e<d$ gives $[x,e,d]=+$, and $e<d<r<y$ gives $[e,d,r]=+$.

Suppose that then $e<d$ in $V_2$. If $e<x$ in $V_2$, then $[e,x,d]=-$, and $e$ and the first five-cap form a six-cap. If $r<d$ in $V_2$, then $[e,r,d]=-$, and the second five-cap and $d$ form a six-cap. So $x<e<d<r$ in $V_2$. The four signs of $e_3<e<d<r$ give $[e_3,e,d]=-$, since the second one is $-$ and the last one is $+$. In $x<e<d<d_2$ the first sign is $+$ and the third one is $-$, so $[e,d,d_2]=-$. So $e_1,e_2,e_3,e,d,d_2,d_3,d_4$ is an eight-cap, a contradiction.
\end{proof}

In a signed order we say that a six-cup from $x$ to $r$ is \emph{supported} if some five-cap starts at $x$ and some five-cap ends at $r$.

\begin{lemma}\label{contain}
In a signed order let a six-cup from $x$ to $r$, a five-cap $x,d,d_2,d_3,d_4$ and a five-cap $e_1,e_2,e_3,e,r$ be given. Then all points of the two caps other than $x$ and $r$ lie strictly between $x$ and $r$. Moreover, if there is a six-cup from $x$ to $r$ and a five-cap $x,d,d_2,d_3,d_4$, and if $r<d$, then $[x,r,d]=-$.
\end{lemma}
\begin{proof}
We begin with the last claim. If $[x,r,d]=+$, then $[r,d,d_2]=-$ from $x<r<d<d_2$, since $[x,d,d_2]=-$. Let $g$ be the point before $r$ on the six-cup. By nonextension $[g,r,d]=-$, and $g,r,d,d_2,d_3,d_4$ is a six-cap, a contradiction. The mirror statement is: if $e<x$, then $[e,x,r]=-$.

Suppose $r<d$. By nonextension of the second cap $[e,r,d]=+$. If $e=x$, this contradicts $[x,r,d]=-$. If $x<e$, then $[x,e,r]=+$ by the chord property, and we get $[x,r,d]=+$, a contradiction. If $e<x$, then $[e,x,d]=+$ by nonextension of the first cap, and the four signs of $e<x<r<d$ are $-,+,+,-$, a contradiction. So $d\le r$ and by reflection $x\le e$. Suppose $d=r$. If $x<e$, then $[x,e,r]=[e,r,d_2]=+$ gives $[x,r,d_2]=+$, but $[x,d,d_2]=-$. If $x=e$, then $e_1,e_2,e_3,x,r,d_2,d_3,d_4$ is an eight-cap. So $d<r$, and by reflection $x<e$.

By reflection it remains to show $x<e_1$. If $e_1=x$, the cap violates the chord property. Let $e_1<x$. Then $[e_1,x,d]=+$ by nonextension and $[x,d,r]=+$ by the chord property, so $[e_1,x,r]=+$. But in $e_1<x<e<r$ the third sign is $-$ and the last one is $+$, so $[e_1,x,r]=-$, a contradiction.
\end{proof}

\begin{lemma}\label{saturates}
Let $o$ be a hull vertex of $M\subseteq S$. If in the view of $M$ from $o$ a six-cup from $x$ to $r$ is supported, the triangle $x,o,r$ is saturated in $M$. So in the view from a free hull vertex no six-cup is supported.
\end{lemma}
\begin{proof}
If $x<v<r$ and $[x,v,r]=+$, the point $v$ is inside the triangle, since $[x,o,r]=[x,v,r]=+$, $[v,o,r]=-[o,v,r]=+$ and $[x,o,v]=-[o,x,v]=+$. By Lemma~\ref{contain} and the chord property this holds for all points of the six-cup and the two five-caps other than $x$ and $r$. The six-cup is a hexagon on the side $xr$. The five-cap from $x$ forms a hexagon with $o$ on the side $xo$, since $[o,i,j]=-$ for $i<j$, and the five-cap to $r$ forms one on the side $or$.
\end{proof}

\begin{lemma}\label{rankpair}
Let $T$ be a saturated triangle, $o$ a hull vertex of $S$, and let $l<r$ be the first and the last corner of $T$ in the view from $o$. There are no two cups in this view, with four or more edges together and at least one each, such that the first one ends with $u,l$, where $u$ is beyond $l$, and the second one starts with $r,y$, where $y$ is beyond $r$.
\end{lemma}
\begin{proof}
We may omit the first points of the first cup and the last points of the second one. So let there be four edges. Let $m$ be the third corner. We apply Lemma~\ref{twocaps} with $x=l$, where $V_1$ is the view from $o$. If $m=o$, let $V_2=V_1$, and take the five-caps of Lemma~\ref{triangle}(iv).

If $m\ne o$, let $V_2$ be the view from $m$ of the set that consists of $l,m,r,u,y$ and of witnesses for the sides $lm$ and $mr$. The coordinate at $m$ is $1$ at $m$, less than $1$ at the witnesses, $0$ at $l$ and $r$ and negative at $u$ and $y$. So $m$ is a hull vertex of this set. As $[l,m,r]=+$, we have $l<r$ in $V_2$, and by Lemma~\ref{triangle} $u<l$, $r<y$, and there are five-caps from $l$ and to $r$.

In both cases $d$ and $e$ are witnesses. So they lie between $l$ and $r$ in $V_1$, and $[l,d,r]=[l,e,r]=+$ by \eqref{bary}. It remains to check the last condition if $m\ne o$. Let $[l,e,d]=[e,d,r]=+$. Then $l$ and $r$ are strictly to the left of the line from $e$ to $d$. As $e$ is inside $T$ and lies on the line, $m$ is strictly to the right. So $[m,e,d]=[e,d,m]=-$, that is, $e<d$ in $V_2$. Lemma~\ref{twocaps} gives a contradiction.
\end{proof}

\section{A cap and a finite triangle}\label{finite}

The next lemma is used twice in Section~\ref{ranks}. It compares a five-cap in one view with a saturated triangle none of whose corners is the point of view.

\begin{lemma}\label{capfinite}
Let $o$ be a hull vertex of $M\subseteq S$. In the view of $M$ from $o$ let $x<r$, let a cup with at least two edges end with $u,x$, and let a cup with at least one edge start with $r,y$, where the two cups have four edges together. Let $x,t,d_2,d_3,d_4$ be a five-cap. Let $s,q,r$ be the corners of a triangle that is saturated in $M$, with $s<q<r$, $x<q$, and $y$ beyond $r$, and let
\[
s,f_1,f_2,f_3,f_4,q\qquad\text{and}\qquad q,e_1,e_2,e_3,e,r
\]
be the negative lists of witnesses for the sides $sq$ and $qr$. Then the following two conditions do not both hold.
\begin{enumerate}
\item[(1)] If one of $e_1,e_2,e_3,e$ comes before $x$, it is $u$, and in this case $u$ and $x$ are consecutive in the view.
\item[(2)] If $x<e$, then $[x,e,r]=+$. If $t<r$, then $[x,t,r]=+$. If $t>r$ and $t\ne y$, then $[x,r,t]=-$.
\end{enumerate}
\end{lemma}
Nothing is assumed about the order of $s$ and $x$.
\begin{proof}
Suppose that (1) and (2) hold. All witnesses lie between $s$ and $r$. Consider the view from $q$ of the set of $q,r,y$ and $e_1,e_2,e_3,e$. As in the proof of Lemma~\ref{rankpair}, where we add $s$ to the set to apply Lemma~\ref{triangle} and omit it afterwards, $q$ is a hull vertex of this set, $e_1,e_2,e_3,e,r$ is a five-cap in this view, and $r<y$. By nonextension
\begin{equation}\label{ery}
[e,r,y]=+ .
\end{equation}
The coordinate of $y$ at $s$ is negative, so $[y,q,r]=-$, that is, $[q,r,y]=-$. We go back to the view from $o$.

\smallskip\noindent\emph{A five-cap from $e$.} We claim that if $e\ge x$, then $e$ is the first point of a five-cap $e,t',\dots$, namely the given one if $e=x$, and
\begin{equation}\label{fromE}
e,t,d_2,d_3,d_4\ \text{ with $e<t$, if $e>x$.}
\end{equation}
Let $e>x$. By (2) and \eqref{ery} we have $[u,x,e]=-$, since otherwise the two cups and $e$ form a seven-cup. By nonextension $[u,x,t]=+$. So $e\ne t$. Suppose $t<e$. Then $t<r$ and $[x,t,r]=+$, and $[t,r,y]=-$, since otherwise the two cups and $t$ form a seven-cup. From $u<x<t<e$ we get $[x,t,e]=-$, and from $t<e<r<y$ and \eqref{ery} we get $[t,e,r]=-$. So the four signs of $x<t<e<r$ are $-,+,+,-$, a contradiction. So $e<t$, and $u<x<e<t$ gives $[x,e,t]=+$. As $[x,t,d_2]=-$, the four signs of $x<e<t<d_2$ give $[e,t,d_2]=-$.

\smallskip\noindent\emph{We claim $e<e_3$.} If $e<x$, then $e=u$ by (1), and $e_3<e$ would give $e_3=u$ too. So let $e\ge x$ and suppose $e_3<e$. By nonextension of the five-cap from $e$ we have $[e_3,e,t]=+$, and $[e_3,e,r]=-$. So $t\ne r$.

Let $t<r$. If $e=x$, then $[e,t,r]=+$ by (2). If $e>x$, then $[t,r,y]=-$ as above, and with \eqref{ery} the four signs of $e<t<r<y$ give $[e,t,r]=+$. In both cases the four signs of $e_3<e<t<r$ change twice, a contradiction.

Let $t>r$. The four signs of $e_3<e<r<t$ give $[e,r,t]=+$. So $[x,r,t]=+$, which is clear if $e=x$ and follows from $[x,e,r]=+$ otherwise. By (2) $t=y$. As $[x,y,d_2]=-$, the four signs of $x<r<y<d_2$ give $[r,y,d_2]=-$. So $q,r,y,d_2,d_3,d_4$ is a six-cap, a contradiction. This proves the claim.

\smallskip\noindent\emph{Two six-cups.} On the hexagon $q,e_1,e_2,e_3,e,r$ the point $e$ comes before its neighbours $e_3$ and $r$, and all points come before $r$. By Lemma~\ref{arcs} $e<e_3<e_2<e_1<q<r$, and this is a six-cup. On the hexagon $s,f_1,f_2,f_3,f_4,q$ the first point is $s$. If $f_4<q$, then $q$ is the last point, and the list is a six-cap. So $q<f_4$. As $e_1$ and $f_4$ are inside the triangle, their coordinates at $r$ are positive, so $[s,q,e_1]=[s,q,f_4]=+$. The four signs of $s<e_1<q<f_4$ give $[e_1,q,f_4]=+$. So $e,e_3,e_2,e_1,q,f_4$ is a six-cup. If $f_4<f_3$, then $q,f_4,f_3$ is a cup, because $f_3,f_4,q$ is a negative list, and $e,e_3,e_2,e_1,q,f_4,f_3$ is a seven-cup. So $f_3<f_4$. By Lemma~\ref{arcs} $f_4$ is the last point of the hexagon, and $s,f_1,f_2,f_3,f_4$ is a five-cap.

So there is a six-cup from $e$ to $f_4$ and a five-cap from $s$ to $f_4$, where $s<e$. If $e\ge x$, a five-cap starts at $e$. This contradicts Lemma~\ref{contain}. If $e<x$, then $e=u$, and $u$ and $x$ are consecutive. The first cup has at least two edges, so it has a point $g$ before $u$ with $[g,u,x]=+$. By Lemma~\ref{promote} there is a six-cup from $x$ to $f_4$. A five-cap starts at $x$, and $s<e<x$. This contradicts Lemma~\ref{contain} again.
\end{proof}

\section{Three deletions: ranks and the first points}\label{ranks}

\begin{theorem}\label{three}
Let $S$ be a nonempty finite set of points in the plane, no three on a line, without a convex heptagon. There is a set $D\subseteq S$ with at most three points such that $S\setminus D$ is not empty and has a free hull vertex.
\end{theorem}
The proof takes this section and the next one. We suppose that the theorem is false for $S$. So for every $D\subseteq S$ with $|D|\le3$ and $S\setminus D\ne\emptyset$,
\begin{equation}\label{resist}
\text{$S\setminus D$ has no free hull vertex.}
\end{equation}
In particular $S$ has none, and we have the colours and the numbering of Section~\ref{colours}.

\subsection*{The first four points}
Each colour has at least four points. Otherwise we delete all points of the colour. There is no saturated triangle in the rest, but the rest is not empty, against \eqref{resist}. Let $i\le3$, and delete $a_0,\dots,a_{i-1}$. By Lemma~\ref{expose}(iii) the hull of the rest is $a_i,b_0,c_0$. The first point in the view from $c_0$ is a hull vertex, so it is $a_i$. With the same argument for $b_0,\dots,b_{i-1}$ and with the rotated names we get:
\begin{equation}\label{firstfour}
\begin{aligned}
&\text{the view from $c_0$ begins with $a_0,a_1,a_2,a_3$ and ends with $b_3,b_2,b_1,b_0$,}\\
&\text{the view from $a_0$ begins with $b_0,b_1,b_2,b_3$ and ends with $c_3,c_2,c_1,c_0$,}\\
&\text{the view from $b_0$ begins with $c_0,c_1,c_2,c_3$ and ends with $a_3,a_2,a_1,a_0$.}
\end{aligned}
\end{equation}
This includes the points without a colour.

\subsection*{Partners}
We call two points \emph{partners} if they are corners of a common saturated triangle. Then they have different colours.

\begin{lemma}\label{partners}
Let $i\le3$. Then $a_i$ has at least $4-i$ partners in $\cB$ and at least $4-i$ partners in $\cC$. The same holds for the other colours.
\end{lemma}
\begin{proof}
Suppose that $a_i$ has at most $3-i$ partners in $\cB$. Delete them and $a_0,\dots,a_{i-1}$. These are at most three points. By \eqref{resist} and Lemma~\ref{expose}(ii) $a_i$ is a hull vertex of the rest, and it is a corner of a triangle that is saturated in the rest. This triangle has a corner in $\cB$, which is a partner of $a_i$ and was not deleted, a contradiction.
\end{proof}

For a point $x$ of a colour let $\mathrm P(x)$ be the largest number of edges in a positive list of points of this colour that ends at $x$ and goes from the outside to the inside. A list with $k$ points has $k-1$ edges. A list with two points has no triple, so it is positive and negative at the same time, and its edge counts for both signs. Let $\mathrm N(x)$ be the same number for negative lists. So $\mathrm P(a_i),\mathrm N(a_i)\ge1$ for $i\ge1$.

\begin{lemma}\label{linked}
Let $a\in\cA$ and $b\in\cB$ be partners. Then none of the following holds:
\[
\mathrm P(a)\ge2,\ \mathrm N(b)\ge2;\qquad\mathrm P(a)\ge3,\ \mathrm N(b)\ge1;\qquad\mathrm P(a)\ge1,\ \mathrm N(b)\ge3 .
\]
The same holds if the names are rotated, that is, for partners $b\in\cB$, $c\in\cC$ and for partners $c\in\cC$, $a\in\cA$, in this order.
\end{lemma}
\begin{proof}
In the view from $c_0$ the points of $\cA$ increase from the outside to the inside. So a positive list ending at $a$ is a cup ending at $a$. The points of $\cB$ decrease. So the reverse of a negative list ending at $b$ is a cup that starts at $b$. All other points of the two lists are outside $a$ or $b$, so they are beyond these corners of a common saturated triangle. Now use Lemma~\ref{rankpair}.
\end{proof}

\subsection*{The first three signs}

\begin{lemma}\label{transition}
Let $k\in\{2,3\}$. Then $[a_0,a_1,a_2]=+$ and $[b_{k-2},b_{k-1},b_k]=-$ do not both hold. The same is true for the rotated names.
\end{lemma}
\begin{proof}
Suppose that both hold. We write
\[
a=a_0,\quad u=a_1,\quad x=a_2,\qquad r=b_k,\quad y=b_{k-1},\quad z=b_{k-2}.
\]
In the view from $c_0$ we have $a<u<x<r<y<z$, both $a,u,x$ and $r,y,z$ are cups, and by \eqref{firstfour} the first three points of the view are $a,u,x$ and the last $k+1$ points are $b_k,\dots,b_0$.

\smallskip\noindent\emph{Step 1: a chord.} We claim that
\begin{equation}\label{chord}
[x,w,r]=+\qquad\text{for all $w$ with $x<w<r$ in the view from $c_0$.}
\end{equation}
By Lemma~\ref{partners} $u$ has at least three partners in $\cB$. One of them is $b_j$ with $j\ge k-1$. By Lemma~\ref{triangle}(iii) there is a six-cup from $u$ to $b_j$. We promote its start from $u$ to $x$ and, if $b_j=y$, its end from $y$ to $r$ (Lemma~\ref{promote}). So there is a six-cup from $x$ to some $v\in\cB$ with $v\le r$. Also $y$ has at least $4-(k-1)\ge2$ partners in $\cA$, and one of them is $a_i$ with $i\ge1$. In the same way we get a six-cup from some $h\in\cA$ to $r$ with $h\ge x$. If $v=r$ or $h=x$, the claim is the chord property. Otherwise $x<h<v<r$, since $\cA$ comes before $\cB$. The two chords give $[x,h,v]=[h,v,r]=+$. So all four signs of $x<h<v<r$ are positive. For $x<w<v$ we have $[x,w,v]=[x,v,r]=+$, and the four signs of $x<w<v<r$ give the claim. For $w=v$ it is clear. For $v<w<r$ we have $[x,h,r]=[h,w,r]=+$, and the four signs of $x<h<w<r$ give the claim.

\smallskip\noindent\emph{Step 2: another view.} By Lemma~\ref{partners} $x$ has two partners in $\cB$ and $r$ has one in $\cA$. So there are saturated triangles
\[
T\ \text{ with the corners }x,b_j,c_s,\ j\ge1,\qquad U\ \text{ with the corners }a_i,r,c_t .
\]
Since $\mathrm P(x)\ge2$ and $\mathrm N(r)\ge2$, Lemma~\ref{linked} gives $j\ne k$ and $i\ne2$. If $i>2$, it gives $\mathrm P(a_i)\le1$, so
\begin{equation}\label{negpair}
[a,u,a_i]=-\qquad\text{if $i>2$,}
\end{equation}
and if $j>k$, it gives $\mathrm N(b_j)\le1$, so
\begin{equation}\label{pospair}
[z,y,b_j]=+\qquad\text{if $j>k$.}
\end{equation}
Let $M$ consist of the corners of $T$ and $U$, of witnesses for all their sides and of $a,u,x,r,y,z$. Let $o=c_{\min(s,t)}$. By Lemma~\ref{halfplane} for the point $o$, all points of $\cA\cup\cB$ and the points of $\cC$ inside $o$ lie in an open half-plane with $o$ on its boundary. A witness is inside a triangle whose corners are $o$ or in this half-plane. So all points of $M\setminus\{o\}$ are in the half-plane, and $o$ is a hull vertex of $M$. \emph{We claim that in the view of $M$ from $o$}
\begin{equation}\label{neworder}
a<u<x<r<y<z .
\end{equation}
In this view every point of $\cA$ comes before every point of $\cB$ by Lemma~\ref{threecolour}. The points $a,u$ are beyond $x$ in $T$. The corner $x$ is the first one of $T$ in the view from $o$, because $o$ is the corner $c_s$ or outside it, hence beyond it. So $a,u<x$ by Lemma~\ref{triangle}(ii). In the same way $r<y,z$.

We show $a<u$. If $i=0$, then $u$ is inside $U$ and $a$ is its first corner. If $i=1$, then $a$ is beyond the corner $u$. Now let $i>2$. If $o=c_0$, there is nothing to show. Otherwise $o$ is a point of the view from $c_0$, and in this view $a,u$ come before $a_i$ and $o$. In the view from $o$ the point $u$ is beyond the first corner $a_i$ of $U$, so $[u,a_i,o]=[o,u,a_i]=-$. If $a_i<o$ in the view from $c_0$, the first of the four signs of $a<u<a_i<o$ is negative by \eqref{negpair}, and so is the last one. If $o<a_i$, the second of the four signs of $a<u<o<a_i$ is $-$ and the last one, $[u,o,a_i]$, is $+$. In both cases $[a,u,o]=-$, that is, $[o,a,u]=-$ and $a<u$ in the view from $o$.

We show $y<z$. Note that $j\ge1\ge k-2$. If $j=k-2$, then $z$ is the last corner of $T$ and $y$ is inside $T$. If $j=k-1$, then $z$ is beyond the corner $y$. Let $j>k$. Again let $o\ne c_0$. In the view from $c_0$ both $b_j$ and $o$ come before $y<z$. In the view from $o$ the point $y$ is beyond the last corner $b_j$ of $T$, so $[o,b_j,y]=-$. By \eqref{pospair} $[b_j,y,z]=-[z,y,b_j]=-$. If $o<b_j$ in the view from $c_0$, the first and the last sign of $o<b_j<y<z$ are negative. If $b_j<o$, the first sign of $b_j<o<y<z$ is $+$ and the third one is $-$. In both cases $[o,y,z]=-$, so $y<z$ in the view from $o$. This proves \eqref{neworder}.

\smallskip\noindent\emph{Step 3: the witnesses.} A witness is not a corner of its triangle and not beyond one. The points $a,z,c_0$, and $b_0$ if $k=3$, are corners of $T$ or beyond one, and the same holds for $U$. Here we use $j\ge k-2$ for $z$ and $T$. So none of these points is a witness for $T$ or $U$. By the order of the view from $c_0$ and \eqref{chord},
\begin{equation}\label{witnesses}
\text{every witness $w\notin\{u,x,r,y\}$ of $T$ or $U$ satisfies $[x,w,r]=+$.}
\end{equation}
This is a statement on orientations, so we can use it in the view from $o$. Moreover:
\begin{equation}\label{before}
\begin{aligned}
&\text{if $o$ is a corner of $T$, the points of $M$ before $x$ in the view from $o$ are $a$ and $u$,}\\
&\text{if $o$ is a corner of $U$, the points of $M$ after $r$ in the view from $o$ are $y$ and $z$.}
\end{aligned}
\end{equation}
Indeed, if $o$ is a corner of $T$, a point $w<x$ is beyond $x$ by Lemma~\ref{triangle}(ii). So it comes before $x$ also in the view from $c_0$, and it is $a$ or $u$ by \eqref{firstfour}. The second claim is proved in the same way. If $k=3$, then $b_0$ is not in $M$: it is not a witness, and it is not a corner, since $j\ge1$.

\smallskip\noindent\emph{Step 4: the contradiction.} Let $s=t$. Then $o$ is a corner of $T$ and of $U$. In the view from $o$ there are a five-cap $x,d,d_2,d_3,d_4$ of witnesses for $T$ and a five-cap $e_1,e_2,e_3,e,r$ of witnesses for $U$. If $d\ge r$, then $d_2,d_3,d_4$ are three witnesses after $r$, but by \eqref{before} only $y$ is possible, since $z$ is not a witness. So $x<d<r$ and $[x,d,r]=+$ by \eqref{witnesses}. In the same way $x<e<r$ and $[x,e,r]=+$. By \eqref{neworder} $a,u,x$ and $r,y,z$ are cups in this view. This contradicts Lemma~\ref{twocaps} with $V_1=V_2$.

Let $s<t$. Then $o=c_s$ is a corner of $T$, and $q=c_t$ is inside $T$, since it is inside $c_s$. In the view from $o$ the triangle $U$ has the corners $a_i<q<r$, and $x<q$. A five-cap $x,t',d_2,d_3,d_4$ of witnesses for $T$ starts at $x$, and $y$ is beyond $r$ in $U$. We apply Lemma~\ref{capfinite} with the cups $a,u,x$ and $r,y,z$. Condition (1) holds by \eqref{before}, since $a$ is not a witness. Consider condition (2). If $x<e$, then $e$ is a witness with $x<e<r$. So $e\notin\{u,x,r,y\}$, and \eqref{witnesses} gives $[x,e,r]=+$. The point $t'$ is a witness with $t'>x$. If $t'<r$, we get $[x,t',r]=+$ in the same way. If $t'>r$ and $t'\ne y$, then again $t'\notin\{u,x,r,y\}$, and $t'\ne z$, since $z$ is not a witness. So \eqref{witnesses} gives the orientation $[x,t',r]=+$, that is, $[x,r,t']=-$. This is a contradiction.

Let $t<s$. We reflect the plane. The view from $o$ is reversed, and the names $a,u,x,r,y,z$ and $T$, $U$ become $z,y,r,x,u,a$ and $U$, $T$. The statements \eqref{neworder}, \eqref{witnesses} and \eqref{before} are symmetric, so the last argument applies again.
\end{proof}

A cyclic sequence of three signs that are not all equal contains a $+$ that is followed by a $-$. So by Lemma~\ref{transition} with $k=2$ the three signs $[a_0,a_1,a_2]$, $[b_0,b_1,b_2]$, $[c_0,c_1,c_2]$ are equal. If they are negative, we reflect the plane and exchange the names $\cB$ and $\cC$. Reflection does not change which of two points of a colour is outside the other one. So we may suppose that the three signs are positive. By Lemma~\ref{transition} with $k=3$ the signs $[a_1,a_2,a_3]$, $[b_1,b_2,b_3]$, $[c_1,c_2,c_3]$ are positive, too. In the views of \eqref{firstfour} the four-sign rule applies to the first four points of a colour, so
\begin{equation}\label{allpositive}
[a_i,a_j,a_k]=[b_i,b_j,b_k]=[c_i,c_j,c_k]=+\qquad\text{for $i<j<k\le3$.}
\end{equation}
So in the view from $c_0$ the points $a_0,a_1,a_2,a_3$ form a cup and $b_3,b_2,b_1,b_0$ form a cap.

\section{Three deletions: the end of the proof}\label{closing}

We keep the assumptions of the last section and use \eqref{allpositive}. The names may be rotated in all statements.

\subsection*{The partners of the fourth point}

\begin{lemma}\label{fourth}
Every saturated triangle with the corner $a_3$ has the corners $a_3,b_0,c_h$ for some $h$ with $h=2$ or $h\ge4$. If $a_1,b_j,c_s$ with $j\ge1$ are the corners of a saturated triangle, then $s<h$ for every such $h$.
\end{lemma}
\begin{proof}
We have $\mathrm P(a_3)\ge3$ by \eqref{allpositive}, and $\mathrm N(b_j)\ge1$ for $j\ge1$, because of the list $b_0,b_j$ with one edge. So by Lemma~\ref{linked} the partner in $\cB$ is $b_0$. By rotation the partner of $c_3$ in $\cA$ is $a_0$, so $h\ne3$. Let $T$ be the triangle $a_3,b_0,c_h$.

Let $U$ be a saturated triangle $a_1,b_j,c_s$ with $j\ge1$, and suppose $s\ge h$. Let $M$ consist of the corners of $T$ and $U$, of witnesses for all their sides and of $a_0,a_1,a_2,a_3$. As in the proof of Lemma~\ref{transition}, $o=c_h$ is a hull vertex of $M$. We use the view from $o$. A point of $M$ before $a_3$ is beyond the corner $a_3$ of $T$. So it comes before $a_3$ in the view from $c_0$, and it is $a_0$, $a_1$ or $a_2$. All three are beyond $a_3$. In $U$ the point $a_0$ is beyond $a_1$, and $a_2$ is inside. So the view begins with $a_0<a_1<a_2<a_3$, which is a cup. The point $b_j$ is inside $T$, so $a_3<b_j<b_0$. We promote the six-cup of $U$ from $a_1$ to $b_j$ twice and get a six-cup from $a_3$ to $b_j$.

A five-cap $a_3,t,d_2,d_3,d_4$ of witnesses for $T$ starts at $a_3$. Let $s=h$. Then a five-cap of witnesses for $U$ ends at $b_j$, and by Lemma~\ref{contain} and the chord property the assumptions of Lemma~\ref{twocaps} hold with $x=a_3$, $r=b_j$, $V_1=V_2$ and the cups $a_0,a_1,a_2,a_3$ and $b_j,b_0$, a contradiction.

Let $s>h$. Then $q=c_s$ is inside $T$, so $a_3<q$, and it is the third corner of $U$, so $a_1<q<b_j$. We apply Lemma~\ref{capfinite} with $x=a_3$, $u=a_2$, $r=b_j$, $y=b_0$ and the triangle $a_1,q,b_j$. The point $b_0$ is beyond $b_j$. A witness of $U$ is not $a_0$ or $a_1$, so (1) holds. The first two parts of (2) follow from the chord of the six-cup from $a_3$ to $b_j$, and the third part from the last claim of Lemma~\ref{contain}. This is a contradiction. So $s<h$.

It remains to show $h\ge2$. Delete $a_0,b_0,c_0$. By \eqref{resist} and Lemma~\ref{expose}(iii) $a_1$ is a hull vertex of the rest and a corner of a triangle that is saturated in the rest. It is saturated in $S$, and its corners are $a_1,b_j,c_s$ with $j,s\ge1$. So $h>s\ge1$.
\end{proof}

\subsection*{The partners of the second point}

\begin{lemma}\label{crossing}
In the view from $c_0$ there are no point $h$ with $a_3<h<b_3$ and six-cups from $a_1$ to $h$ and from $d$ to $b_3$, where $d=a_2$ or $a_3<d<h$.
\end{lemma}
\begin{proof}
We promote the start of the first six-cup to $a_2$, and get $[a_2,a_3,h]=+$ from its chord. We promote the start again and get a six-cup from $a_3$ to $h$. We claim $[a_3,h,b_3]=+$. If $d=a_2$, we promote the start of the second six-cup to $a_3$ and use its chord. If $a_3<d<h$, the chords of the two six-cups give $[a_3,d,h]=[d,h,b_3]=+$, and the claim follows. Let $f$ be the point before $h$ on the six-cup from $a_3$ to $h$. By nonextension $[f,h,b_3]=-$. So $[h,b_3,b_2]=+$, since otherwise $f,h,b_3,b_2,b_1,b_0$ is a six-cap. But now $a_0,a_1,a_2,a_3,h,b_3,b_2$ is a seven-cup.
\end{proof}

\begin{lemma}\label{second}
The partners of $a_1$ in $\cB$ are $b_0,b_1,b_2$. By rotation those of $b_1$ in $\cC$ are $c_0,c_1,c_2$, and those of $c_1$ in $\cA$ are $a_0,a_1,a_2$.
\end{lemma}
\begin{proof}
There is a saturated triangle with the corner $b_3$. By Lemma~\ref{fourth} its corners are $b_3,c_0,d$ with $d=a_2$ or $d=a_i$, $i\ge4$. So $a_1$ is not a partner of $b_3$, and there is a six-cup from $d$ to $b_3$ in the view from $c_0$. If $b_j$ with $j\ge4$ is a partner of $a_1$, there is a six-cup from $a_1$ to $b_j$. With $h=b_j$ this contradicts Lemma~\ref{crossing}, since $\cA$ comes before $\cB$. By Lemma~\ref{partners} $a_1$ has at least three partners in $\cB$.
\end{proof}

\subsection*{The third corner has index two}

\begin{proposition}\label{late}
Every saturated triangle with the corner $a_3$ has the corners $a_3,b_0,c_2$.
\end{proposition}
\begin{proof}
By Lemma~\ref{fourth} we have to exclude the corners $a_3,b_0,q$ with $q=c_i$, $i\ge4$. Suppose that $T$ is such a triangle. Let $U$ be a saturated triangle with the corner $b_3$. By Lemma~\ref{fourth} its corners are $d,b_3,c_0$ with $d=a_2$ or $d=a_m$, $m\ge4$. We use the view from $c_0$ unless we say otherwise. By Lemma~\ref{triangle}(iii),(iv) there are a six-cup and a five-cap
\[
d,f,p,g,w,b_3\qquad\text{and}\qquad d,t,y,n,s,\qquad s<b_3 .
\]

\smallskip\noindent\emph{Preparations.} The points of $\cC$ other than $c_0$ are inside $U$, so they lie strictly between $d$ and $b_3$. Since $[c_0,c_i,c_j]=+$ for $1\le i<j\le3$, we have
\[
a_0<a_1<a_2<a_3<c_3<c_2<c_1<b_3<b_2<b_1<b_0 .
\]
Also $a_3<q<b_3$, since $a_3$ is the first corner of $T$ and $q$ the third one. The following signs do not depend on the position of $q$ among $c_2$ and $c_1$. By \eqref{samecolour}
\begin{equation}\label{ccb}
[c_2,c_1,b_0]=+ .
\end{equation}
We have
\begin{equation}\label{qcc}
[q,c_2,c_1]=+,
\end{equation}
since otherwise $[c_1,c_2,q]=+$. In the view from $b_0$ we have $c_0<c_1<c_2<q$ and $[c_0,c_1,c_2]=+$. So $c_0,c_1,c_2,q$ is a cup in this view and a positive list. Then $\mathrm P(q)\ge3$. But $q$ and $a_3$ are partners, and $\mathrm N(a_3)\ge1$ because of the list $a_0,a_3$ with one edge. This is the second case that Lemma~\ref{linked} excludes, for the pair $q\in\cC$, $a_3\in\cA$. The sign \eqref{qcc} is essential: tests with a solver found that the remaining conditions can be satisfied without it (Section~\ref{checks}).

By Lemma~\ref{second} $b_1$ and $c_2$ are partners. In the view from $a_0$, which begins with the cup $b_0,b_1,b_2,b_3$, there is a six-cup from $b_1$ to $c_2$, and we promote its start to $b_3$. Let $v\ne c_1,c_2$ be a point with $a_0<v<b_3$ in the view from $c_0$. By \eqref{firstfour} it lies strictly between $b_3$ and $c_2$ in the view from $a_0$. So
\begin{equation}\label{bvc}
[b_3,v,c_2]=+\qquad\text{for $a_0<v<b_3$, $v\ne c_1,c_2$.}
\end{equation}
If we delete $c_0$ and $c_1$, the hull is the triangle $a_0,b_0,c_2$ by Lemma~\ref{expose}(iii). So
\begin{equation}\label{vcb}
[v,c_2,b_0]=+\qquad\text{for $a_0<v<c_2$,}
\end{equation}
since $v$ is inside this triangle.

\smallskip\noindent\emph{Two observations.} Let $a_0<k<b_3$ and $[k,b_3,b_2]=-$. Then
\begin{align}
&\text{$k\le c_2$ or $k=c_1$,}\label{obsone}\\
&\text{no four-cup runs from $k$ to $b_0$, and $[k,c_2,c_1]=-$ if $k<c_2$.}\label{obstwo}
\end{align}
Indeed, $k,b_3,b_2,b_1,b_0$ is a five-cap. If $c_2<k\ne c_1$, then $[c_2,k,b_3]=-[b_3,k,c_2]=-$ by \eqref{bvc}, and we have a six-cap that starts at $c_2$. The first part of \eqref{obstwo} is (S2), and the second one follows with \eqref{ccb}.

By nonextension both apply to $k=w$. They do not apply to $q$: we have $q\ne c_1,c_2$, and $q<c_2$ would contradict \eqref{qcc}. So
\begin{equation}\label{qpos}
[q,b_3,b_2]=+\qquad\text{and}\qquad q\ne w .
\end{equation}

\smallskip\noindent\emph{The point $w$.} We claim
\begin{equation}\label{xqw}
a_3<w\qquad\text{and}\qquad[a_3,q,w]=- .
\end{equation}
If $d=a_2$, we promote the six-cup to $a_3$ and see that $a_3<f<w$. Otherwise $a_3<d<w$.

Let $w<q$. The four signs of $w<q<b_3<b_2$ and \eqref{qpos} give $[w,q,b_3]=-$. The point $b_3$ is inside $T$, since it is inside $b_0$. So its coordinate at $b_0$ is positive and $[a_3,q,b_3]=+$. The four signs of $a_3<w<q<b_3$ give $[a_3,w,q]=+$. This is the claim. From $g<w<q<b_3$ and $[g,w,b_3]=+$ we also get $[g,w,q]=+$. So
\begin{equation}\label{newend}
\text{if $w<q$, then $d,f,p,g,w,q$ is a six-cup.}
\end{equation}
Let $q<w$. If $w$ is $c_1$ or $c_2$, it is beyond $q$ in $T$, and its coordinate at $b_0$ is negative. This is the claim. Otherwise $w<c_2$ by \eqref{obsone}. By \eqref{qcc}, \eqref{obstwo} and the four signs of $q<w<c_2<c_1$ we get
\begin{equation}\label{qwc}
[q,w,c_2]=[q,w,c_1]=+ .
\end{equation}
We have $[a_3,q,c_2]=-$, since $c_2$ is beyond $q$ in $T$. So $a_3<q<w<c_2$ gives $[a_3,q,w]=-$.

\smallskip\noindent\emph{We show $d\ne a_2$.} The point $a_2$ is beyond $a_3$ in $T$. So its coordinate at $b_0$ is negative, and $[a_2,a_3,q]=[a_3,q,a_2]=-$. Let $d=a_2$. If $w<q$, this contradicts the chord of the six-cup from $a_2$ to $q$ in \eqref{newend}. If $q<w$, the four-cap $a_2,a_3,q,w$ has the ends of the five-cup $d,f,p,g,w$. Both are impossible. So $d=a_m$ with $m\ge4$, and $a_3<d$.

\smallskip\noindent\emph{Signs at $d$.} As $d$ and $b_3$ are partners and $\mathrm N(b_3)\ge1$, Lemma~\ref{linked} gives $\mathrm P(d)\le2$. So by \eqref{allpositive}
\begin{equation}\label{intod}
[a_1,a_2,d]=[a_1,a_3,d]=[a_2,a_3,d]=-,
\end{equation}
since otherwise there is a positive list $a_0,a_1,a_2,d$ or $a_0,a_1,a_3,d$ or $a_1,a_2,a_3,d$. The point $d$ is inside $T$, so $[a_3,q,d]=+$ and $[a_3,d,q]=-$. We claim
\begin{equation}\label{dneg}
[a_3,d,v]=-\qquad\text{for $v=w,c_2,c_1$.}
\end{equation}
We have $[a_3,q,v]=-$ by \eqref{xqw} and since $c_2,c_1$ are beyond $q$. If $q<v$, use the first and the third sign of $a_3<d<q<v$. If $v<q$, use the second and the third sign of $a_3<d<v<q$. On the other hand
\begin{equation}\label{dpos}
[a_3,d,t]=[a_3,d,y]=+.
\end{equation}
The first sign is nonextension of the five-cap. If the second one is wrong, $a_2,a_3,d,y,n,s$ is a six-cap. So $t$ and $y$ are different from $w,c_2,c_1$. As $[d,t,b_3]=+$ by the chord, we also have $[a_3,t,b_3]=+$. This has the following consequence:
\begin{equation}\label{norise}
\text{if $[a_3,t,y]=-$, then $[t,b_3,b_2]=-$.}
\end{equation}
Indeed $[a_2,a_3,t]=+$, since otherwise $a_2,a_3,t,y,n,s$ is a six-cap. If $[t,b_3,b_2]=+$, then $a_0,a_1,a_2,a_3,t,b_3,b_2$ is a seven-cup.

\smallskip\noindent\emph{We show $w<y<c_2$.} Suppose $y<w$. From $a_3<d<y<w$, \eqref{dneg} and \eqref{dpos} we get $[a_3,y,w]=[d,y,w]=-$. So $[t,y,w]=+$, since otherwise the four-cap $d,t,y,w$ has the ends of the five-cup $d,f,p,g,w$. The four signs of $a_3<t<y<w$ give $[a_3,t,y]=-$. In $U$ the point $b_0$ is beyond $b_3$, so its coordinate at $c_0$ is negative and $[d,b_3,b_0]=+$. With $[d,w,b_3]=+$ we get $[d,w,b_0]=+$ from $d<w<b_3<b_0$, and with $[d,y,w]=-$ we get $[y,w,b_0]=+$ from $d<y<w<b_0$. So $t,y,w,b_0$ is a four-cup, and $[t,b_3,b_2]=+$ by \eqref{obstwo}. This contradicts \eqref{norise}. So $w<y$.

Let $Y\in\{y,s\}$. We claim $[Y,b_3,b_2]=-$. If it is $+$, then $[w,Y,b_3]=-$ from $w<Y<b_3<b_2$ and $[g,w,Y]=+$ from $g<w<Y<b_3$. So $d,f,p,g,w,Y$ is a six-cup, against $[d,t,Y]=-$. By \eqref{obsone}
\begin{equation}\label{Ypos}
Y\le c_2\ \text{ or }\ Y=c_1\qquad\text{for $Y=y$ and $Y=s$.}
\end{equation}
As $y\ne c_1,c_2$, we get $y<c_2$.

\smallskip\noindent\emph{The list $d,t,y,c_2$ is a cap.} Suppose $[t,y,c_2]=+$. From $a_3<d<y<c_2$, \eqref{dneg} and \eqref{dpos} we get $[a_3,y,c_2]=-$. So $a_3<t<y<c_2$ gives $[a_3,t,y]=-$. By \eqref{vcb} $t,y,c_2,b_0$ is a four-cup, so $[t,b_3,b_2]=+$ by \eqref{obstwo}. This contradicts \eqref{norise}.

\smallskip\noindent\emph{The contradiction.} From $a_1<a_3<d<w$, \eqref{intod} and \eqref{dneg} we get $[a_1,d,w]=-$. With $[d,p,w]=+$ the four signs of $a_1<d<p<w$ give $[a_1,d,p]=-$, and with $[a_1,a_2,d]=-$ those of $a_1<a_2<d<p$ give $[a_1,a_2,p]=-$.

As $w<y<c_2$, we have $[w,c_2,b_3]=[b_3,w,c_2]=+$ by \eqref{bvc} and $[w,c_2,c_1]=-$ by \eqref{obstwo}. So $[g,w,c_2]=-$, since otherwise $d,f,p,g,w,c_2,b_3$ is a seven-cup, and $[g,c_2,c_1]=-$ from $g<w<c_2<c_1$. Also $[p,g,c_2]=-$, since otherwise the five-cup $d,f,p,g,c_2$ has the ends of the four-cap $d,t,y,c_2$. So $[a_2,p,g]=+$, since otherwise $a_1,a_2,p,g,c_2,c_1$ is a six-cap. Hence $a_2,p,g,w$ is a four-cup.

If $w<q$, then by \eqref{newend} $a_2,p,g,w,q$ is a five-cup. It has the ends of the four-cap $a_2,a_3,d,q$, a contradiction. So $q<w$. Then $[d,q,w]=+$, since otherwise the five-cap $a_2,a_3,d,q,w$ has the ends of $a_2,p,g,w$. We have \eqref{qwc}. We claim $[q,w,s]=+$. By \eqref{Ypos} this follows from \eqref{qwc} if $s$ is $c_1$ or $c_2$. Let $s<c_2$. Then $[s,c_2,b_0]=+$ by \eqref{vcb}, so $[w,s,c_2]=-$ by \eqref{obstwo}, and the four signs of $q<w<s<c_2$ give the claim. So $d,q,w,s$ is a four-cup with the ends of the five-cap $d,t,y,n,s$, a contradiction.
\end{proof}

\subsection*{Conclusion}

\begin{lemma}\label{pairwise}
If $a_1,b_2,c_1$ are pairwise partners, they are the corners of a saturated triangle.
\end{lemma}
\begin{proof}
In the view from $c_0$ there is a six-cup from $a_1$ to $b_2$. Let $v$ be one of its inner points. By \eqref{firstfour} it is not one of $a_0,a_1,b_0,b_1,b_2,c_0$. Let $v\ne c_1$. Then $v$ lies strictly between $b_2$ and $c_1$ in the view from $a_0$, and strictly between $c_1$ and $a_1$ in the view from $b_0$. In these views there are six-cups from $b_2$ to $c_1$ and from $c_1$ to $a_1$. So
\[
[a_1,v,b_2]=[b_2,v,c_1]=[c_1,v,a_1]=+ .
\]
By \eqref{bary} for the positive triangle $a_1,c_1,b_2$ the point $v$ is inside this triangle. The point $c_1$ is not on the six-cup. Otherwise let $v$ be another inner point. If $v<c_1$, then $[a_1,v,c_1]=+$, against $[c_1,v,a_1]=+$. If $v>c_1$, then $[c_1,v,b_2]=+$, against $[b_2,v,c_1]=+$. So the four inner points are inside the triangle.

Delete $c_0$. By Lemma~\ref{expose}(iii) $c_1$ is a hull vertex of the rest. We use the view from $c_1$. The hexagon on the side $a_1b_2$ is a six-cup from $a_1$ to $b_2$ by the proof of Lemma~\ref{triangle}(iii), which uses only this hexagon. The points $a_1,c_1$ are corners of a saturated triangle. In it $c_0$ is beyond $c_1$, so $c_0$ is not a corner and not a witness, and the triangle is saturated in $S\setminus\{c_0\}$. By Lemma~\ref{triangle}(iv) a five-cap starts at $a_1$. In the same way a five-cap ends at $b_2$. So the six-cup is supported, and the claim is Lemma~\ref{saturates}.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{three}}]
There is a saturated triangle with the corner $a_3$, and by Proposition~\ref{late} and rotation there is one with the corners $c_3,a_0,b_2$. The second claim of Lemma~\ref{fourth}, rotated such that $a,b,c$ become $c,a,b$, says: if $c_1,a_j,b_s$ with $j\ge1$ are the corners of a saturated triangle, then $s<2$. By Lemma~\ref{partners} $c_1$ has at least three partners in $\cB$, so it has a partner $b_s$ with $s\ge2$. The third corner of a common saturated triangle is then $a_0$. So $c_1$ and $a_0$ are partners. Also $b_2$ and $a_0$ are partners.

We use the view from $a_0$. By Lemma~\ref{second} there is a six-cup from $b_1$ to $c_1$. Its start can be promoted to $b_2$. By Lemma~\ref{triangle}(iv) a five-cap starts at $b_2$, since $b_2$ and $a_0$ are corners of a saturated triangle, and a five-cap ends at $c_1$. By Lemma~\ref{saturates} the triangle $a_0,b_2,c_1$ is saturated, and $b_2$ and $c_1$ are partners. By Lemma~\ref{second} $a_1$ is a partner of $b_2$ and of $c_1$. So $a_1,b_2,c_1$ are the corners of a saturated triangle by Lemma~\ref{pairwise}. This contradicts the statement above with $j=1$, $s=2$.
\end{proof}

\section{The paid set}\label{payment}

From now on we work with signed orders. Let $Q$ be a signed order.

\begin{definition}
A set $B\subseteq Q$ is a \emph{paid set} of $Q$ if
\begin{enumerate}
\item[(P1)] every six-cup of $Q$ starts or ends in $B$,
\item[(P2)] no five-cap of $Q$ starts or ends in $B$,
\item[(P3)] no four-cap of $Q$ has both ends in $B$.
\end{enumerate}
\end{definition}
The points of $B$ are called \emph{paid}, or \emph{payments}, and the other points \emph{unpaid}. For a subset $Q'$ of $Q$ the set $B\cap Q'$ is a paid set of $Q'$. If $B$ is a paid set of $Q$, it is one of the reversal.

\begin{theorem}\label{paid}
Let $Q$ be a signed order in which no six-cup is supported. Then $Q$ has a paid set.
\end{theorem}
By Lemma~\ref{saturates} this applies to the view from a free hull vertex. For the proof we need two lemmas. We write $U(x,y)$ if there is a six-cup from $x$ to $y$, and $C(x,y)$ if there is a four-cap from $x$ to $y$. By (S2) $U(x,y)$ and $C(x,y)$ do not both hold.

\begin{lemma}\label{shorten}
In a signed order let $F$ be a cap with four or five points from $a$ to $b$, let $c,u_1,u_2,u_3,u_4,b$ be a six-cup, and let $c,q,r,d$ be a four-cap. Suppose that $a<c$ or $b<d$. Then $a<d$. If $F$ has four points, then $C(a,d)$. If $F$ has five points, some five-cap ends at $d$.
\end{lemma}
\begin{proof}
By the chord property $a\ne c$ and $d\ne b$. So either $a<c$ and $d<b$, or $b<d$. In both cases $a<d$. Let $F$ end with $l,p,b$.

\smallskip\noindent\emph{Let $d<b$, so $a<c<q<r<d<b$.} If $[a,c,b]=-$, then $[a,c,q]=-$ from $a<c<q<b$, since $[c,q,b]=+$. So $a,c,q,r,d$ is a five-cap, and $a,c,q,d$ is a four-cap. Let $[a,c,b]=+$. Then $p\ne c$, since $[a,p,b]=-$. If $c<p$, the last three of the four signs of $a<c<p<b$ are $+,-,+$, a contradiction. So $p<c$. From $a<c<d<b$ we get $[a,d,b]=+$, since $[c,d,b]=+$. From $a<p<d<b$ we get $[p,d,b]=+$, and from $l<p<d<b$ we get $[l,p,d]=-$. So we can replace $b$ by $d$ in $F$.

\smallskip\noindent\emph{Let $b<d$, and let $F$ have four points.} If $c<a$, we are in the reflected first case with the two four-caps exchanged. Let $a<c$. Then $[a,u_2,u_3]=-$, since otherwise the five-cup $a,u_2,u_3,u_4,b$ has the ends of $F$. In the same way $[u_2,u_3,d]=-$, since otherwise $c,u_1,u_2,u_3,d$ is a five-cup. So $a,u_2,u_3,d$ is a four-cap.

\smallskip\noindent\emph{Let $b<d$, and let $F$ have five points.} If $[l,p,d]=-$, we replace $b$ by $d$. Let $[l,p,d]=+$. Then $[p,b,d]=+$ from $l<p<b<d$. We claim $[c,b,d]=+$. This is clear if $p=c$, and it follows from $[c,p,b]=+$ if $c<p$. Let $p<c$. Then $[l,p,c]=+$, since otherwise the first four points of $F$ together with $c,u_1$ form a six-cap by nonextension. So $[p,c,b]=-$ from $l<p<c<b$, and $p<c<b<d$ gives the claim. Now $q\ne b$, because $[c,q,d]=-$. If $q<b$, the first three signs of $c<q<b<d$ are $+,-,+$, a contradiction. So $b<q$. From $c<b<q<d$ we get $[c,b,q]=+$, and from $c<b<q<r$ we get $[b,q,r]=-$. By nonextension $u_4,b,q,r,d$ is a five-cap.
\end{proof}

\begin{lemma}\label{splice}
In a signed order let $l<x<y<r$. If $U(l,y)$, $U(x,r)$ and $C(x,y)$, then $U(l,r)$.
\end{lemma}
\begin{proof}
Let $l,l_1,l_2,l_3,l_4,y$ and $x,r_1,r_2,r_3,r_4,r$ be the six-cups and $x,u,v,y$ the four-cap. Suppose that there is no six-cup from $l$ to $r$. Then
\begin{equation}\label{spl}
[l_3,l_4,r]=[l_3,y,r]=-,\qquad[x,y,r]=+,\qquad[l,x,r_1]=-,
\end{equation}
where the third sign is a chord and the last one is nonextension.

\smallskip\noindent\emph{We show $l_3<x$.} By \eqref{spl} $l_3\ne x$. Suppose $x<l_3$. We first show $[l,x,l_3]=+$. Let $x<l_2$. Then $[x,l_2,l_3]=-$, since otherwise the five-cup $x,l_2,l_3,l_4,y$ has the ends of the four-cap. So $l<x<l_2<l_3$ gives the claim. For $x=l_2$ it is clear. Let $l_2<x$. Then $[l_2,x,u]=+$, since otherwise the five-cap $l_2,x,u,v,y$ has the ends of the four-cup $l_2,l_3,l_4,y$. As $[x,u,r]=+$ by the chord property, $[l_1,l_2,x]=-$, since otherwise $l,l_1,l_2,x,u,r$ is a six-cup. So $[l_1,x,l_3]=+$ from $l_1<l_2<x<l_3$, and $l<l_1<x<l_3$ gives the claim.

By \eqref{spl} $l_3\ne r_1$. If $l_3<r_1$, then $[l_3,r_1,r_2]=-$, since otherwise there is a six-cup from $l_3$ to $r$ with the chord $[l_3,y,r]=+$. So $[x,l_3,r_1]=+$ from $x<l_3<r_1<r_2$. But then the first, second and fourth sign of $l<x<l_3<r_1$ are $+,-,+$, a contradiction. If $r_1<l_3$, then $[x,r_1,l_3]=+$ from $l<x<r_1<l_3$. We have $[r_1,l_3,l_4]=+$, since otherwise the four-cap $r_1,l_3,l_4,r$ has the ends of the five-cup $r_1,\dots,r_4,r$. So $x,r_1,l_3,l_4,y$ is a five-cup with the ends of the four-cap, a contradiction. This proves $l_3<x$, and by reflection $y<r_2$.

\smallskip\noindent\emph{The two cups can be joined.} We show $[l_1,l_2,r_3]=+$. By reflection we then have $[l_2,r_3,r_4]=+$, and $l,l_1,l_2,r_3,r_4,r$ is a six-cup, a contradiction. We have $[l_1,x,u]=[l_1,u,v]=+$, since otherwise $l_1,x,u,y$ or $l_1,u,v,y$ is a four-cap with the ends of the five-cup $l_1,\dots,l_4,y$. In the same way $[u,v,r_4]=+$. So $l_1,u,v,r_4$ is a cup, and $l_1<x<u<r_4$ gives $[l_1,x,r_4]=+$. By nonextension $[l_1,x,r_1]=-$, so $[l_1,r_1,r_4]=+$ from $l_1<x<r_1<r_4$ and $[l_1,r_3,r_4]=+$ from $l_1<r_1<r_3<r_4$.

We have $[v,y,r_3]=+$, since otherwise the five-cap $x,u,v,y,r_3$ has the ends of the four-cup $x,r_1,r_2,r_3$. As $[l,v,y]=+$ by the chord property, $[y,r_3,r_4]=-$, since otherwise $l,v,y,r_3,r_4,r$ is a six-cup. By nonextension $[l_4,y,r_3]=-$. So all four signs of $l_4<y<r_3<r_4$ are negative and $[l_4,r_3,r_4]=-$. With $[l_1,r_3,r_4]=+$ we get $[l_1,l_4,r_3]=+$ from $l_1<l_4<r_3<r_4$, and $[l_1,l_2,r_3]=+$ from $l_1<l_2<l_4<r_3$.
\end{proof}
The two lemmas do not assume that inner points of different cups or caps are different.

\begin{proof}[Proof of Theorem~\textup{\ref{paid}}]
Let $E$ be the set of ends of five-caps and $S$ the set of their starts. By assumption $U(x,y)$ does not hold for $x\in S$, $y\in E$. Let $F$ consist of $E$ and of all $d$ for which there are $c,y$ with
\begin{equation}\label{added}
y\in E,\qquad U(c,y),\qquad C(c,d),\qquad d<y .
\end{equation}
Let $L$ be the set of starts of six-cups that end in $F$, let $R$ be the set of ends of six-cups that do not start in $L$, and put $B=L\cup R$. Then (P1) holds. We show:
\begin{enumerate}
\item[(a)] If $y\in E$, $U(c,y)$ and $C(c,z)$, then $z\in F$.
\item[(b)] If $x\in L$ and $C(x,z)$, then $z\in F$.
\item[(c)] $L\cap S=\emptyset$ and $R\cap F=\emptyset$.
\end{enumerate}
(a) We have $z\ne y$. If $z<y$, use the definition of $F$. If $y<z$, Lemma~\ref{shorten} with a five-cap that ends at $y$ gives $z\in E$.

(b) Let $U(x,d)$ with $d\in F$. If $d\in E$, use (a). Otherwise let $c,y$ be as in \eqref{added}. Then $x\ne c$, since $U(x,d)$ and $C(c,d)$. If $x<c$, Lemma~\ref{splice} gives $U(x,y)$, and we use (a) with $x$ in place of $c$. If $c<x$, Lemma~\ref{shorten} with the four-cap from $c$ to $d$, the six-cup from $x$ to $d$ and the four-cap from $x$ to $z$ gives $C(c,z)$, and we use (a).

(c) The second claim holds by definition. Let $x\in L\cap S$ and $U(x,d)$ with $d\in F$. By assumption $d\notin E$. Let $c,y$ be as in \eqref{added}. If $x<c$, Lemma~\ref{splice} gives $U(x,y)$, against the assumption. If $c<x$, we apply the mirror statement of Lemma~\ref{shorten} to a five-cap that starts at $x$, the six-cup from $x$ to $d$ and the four-cap from $c$ to $d$. It gives $c\in S$. This contradicts $U(c,y)$.

Now (P2): no five-cap starts in $L$ or ends in $R$ by (c), as $E\subseteq F$. If a five-cap ends at $x\in L$, we take a six-cup that starts at $x$ and append its second point to the five-cap. By nonextension this is a six-cap, a contradiction. By reflection no five-cap starts in $R$.

For (P3) let a four-cap from $i$ to $j$ have both ends in $B$. If $j\in L$, we append the second point of a six-cup from $j$ and get a five-cap that starts at $i$, against (P2). By reflection $i\notin R$. So $i\in L$ and $j\in R$. By (b) $j\in F$, against (c).
\end{proof}

\section{Exchanges}\label{exchange}

A \emph{state} is a pair $(Q,B)$ of a signed order $Q$ and a paid set $B$ of $Q$. We describe two ways to change it. We extend the signs of $Q$ to an alternating orientation $\chi$ on the set of its points.

\begin{definition}
Let $x\in B$ and $u\notin B$ be consecutive points of $Q$, $x<u$, such that $[v,x,u]=-$ for all $v<x$ and $[x,u,w]=+$ for all $w>u$. An \emph{exchange to the right} of $x$ and $u$ changes the order of $x$ and $u$ and keeps $\chi$ and all other comparisons. An \emph{exchange to the left} is the inverse of an exchange to the right. If $x\in B$ and $B\setminus\{x\}$ is a paid set, we may \emph{drop} $x$, that is, replace $B$ by $B\setminus\{x\}$.
\end{definition}
A state is \emph{reachable} from another one if there is a finite sequence of exchanges and drops that leads to it. None of these steps changes the set of points or $\chi$. A drop does not remove a point.

After an exchange to the right we have $u<x$, and the signs with both points have changed: $[v,u,x]=+$ for all $v<u$ and $[u,x,w]=-$ for all $w>x$. So an exchange to the left is an exchange to the right in the reversal.

\begin{lemma}\label{keep}
An exchange turns a state into a state. A cup whose ends are unpaid is a cup in the new order, with the same order of its points. A cup that is lost by an exchange to the right of $x$ and $u$ starts with $x,u$, and one that is lost by an exchange to the left ends with $u,x$.
\end{lemma}
\begin{proof}
By reflection we may consider an exchange to the right. We begin with (S1). Only four points that contain $x$ and $u$ matter. According to the position of the two other points the four signs change as
\[
p\,q\,{-}\,{-}\ \to\ q\,p\,{+}\,{+},\qquad{-}\,p\,q\,{+}\ \to\ {+}\,q\,p\,{-},\qquad{+}\,{+}\,p\,q\ \to\ {-}\,{-}\,q\,p .
\]
In the first case (S1) excludes, on both sides, exactly $p=-$, $q=+$. In the second one it excludes $p=+$, $q=-$, and in the third one $p=-$, $q=+$. So (S1) is preserved.

A cup or cap of the new order that is not one of the old order contains $u$ and $x$. If it is a cap, it starts with $u,x$, since $[v,u,x]=+$ for $v<u$. If it is a cup, it ends with $u,x$. A new six-cap gives, without $u$, an old five-cap that starts at $x$, against (P2). So there is no six-cap in the new order. By Lemma~\ref{heptagon} the new order is a signed order, because $\chi$ has not changed. A new six-cup ends at $x\in B$, so (P1) holds. A new five-cap starts at $u\notin B$. If it ends in $B$, then without $u$ it is an old four-cap with both ends in $B$, against (P3). So (P2) holds. A new four-cap starts at $u$, so (P3) holds. A lost cup contains $x$ and $u$, and it starts with them, since $[v,x,u]=-$ for $v<x$. In particular its first point is paid.
\end{proof}
The reversal of a state is a state, and a sequence of exchanges and drops for the reversal gives one for the state, step by step. So in a proof we may replace a state by its reversal. This is a symmetry of the argument. It is not a third way to change a state, and we do not say that the reversal is reachable.

\smallskip
\noindent\textbf{The minimal state.} We state the main result of this part.

\begin{theorem}\label{eleven}
Let $(Q_0,B_0)$ be a state. There is a reachable state $(Q,B)$ and a set of at most eleven points that meets all six-cups of $Q$.
\end{theorem}
\begin{remark}
The eleven points belong to the order $Q$. We do not claim that these or any other eleven points meet all six-cups of $Q_0$. An exchange can destroy six-cups that contain both exchanged points, so a set that meets all six-cups of $Q$ can miss one of $Q_0$. For $Q_0$ itself we know only the bound $16$: by (P1) the set $B_0$ meets all six-cups, and $|B_0|\le16$ by (P3) and Proposition~\ref{seventeen} below. We also do not claim that $Q$ can be reached by exchanges alone. None of this is needed. The count in Section~\ref{count} uses only that $Q$ is a signed order with as many points as $Q_0$.
\end{remark}

For the proof we choose a reachable state $(Q,B)$ for which $n=|B|$ is minimal. The \emph{class} of the state consists of all orders that can be reached from $Q$ by exchanges alone. The set $B$ is a paid set of all of them. By minimality no payment can be dropped in any order of the class. The rules (P2) and (P3) hold for all subsets of $B$. So for every $x\in B$ and every order of the class
\begin{equation}\label{witness}
\text{there is a six-cup with the end $x$ whose other end is unpaid.}
\end{equation}
It may start or end at $x$, and its inner points may be paid. We suppose from now on that
\begin{equation}\label{noeleven}
\text{in no order of the class at most eleven points meet all six-cups.}
\end{equation}
We have to find a contradiction. We have $n\ge12$ by (P1). Both the minimality and \eqref{noeleven} are preserved if we replace the state by its reversal. We number the payments from $0$ to $n-1$ in their order. This is their \emph{rank}. We number the unpaid points from $1$ to $N$ and use the numbers as names. Exchanges change neither numbering. In every order of the class let $q(x)$ be the number of unpaid points before the payment $x$. The order is given by the nondecreasing function $q$.

\subsection*{Guards}
For $x\in B$ we say that $\mathsf D(x)$ holds if $x$ is the last point of a negative triple whose first point is paid or the last point of a four-cap. The \emph{guard point} is then the second to last point of such a cap. $\mathsf E(x)$ is the mirror statement.

\begin{lemma}\label{guards}
$\mathsf D(x)$ and $\mathsf E(x)$ are the same for all orders of the class.
\end{lemma}
\begin{proof}
By reflection it is enough that $\mathsf D(x)$ is preserved by an exchange to the right of $y$ and $u$ and by one to the left. A cap that contains both points and is lost by an exchange to the right ends with $y,u$, since $[y,u,w]=+$. But it ends at $x$, which is paid. A cap that is lost by an exchange to the left starts with $u,y$. A triple whose first point is paid does not do this. If a four-cap $u,y,w,x$ is lost, then $y,w,x$ is a negative triple whose first point is paid.
\end{proof}
Let $H$ be the set of payments $x$ with $\mathsf D(x)$, $\mathsf E(x)$ and a rank between $2$ and $n-3$. Let $H_0$ be the set of payments that are the last point of a negative triple contained in $B$ and the first point of another one. Both sets are the same for all orders of the class. A point of $H_0$ has at least two payments before it and two after it. So $H_0\subseteq H$.

\begin{lemma}\label{ten}
$|H|\ge|H_0|\ge n-10$. If $|H|=n-10$, then $H=H_0$.
\end{lemma}
\begin{proof}
The set $B$ is a signed order without four-caps. Let $V$ be the set of its points that are not the last point of a negative triple in $B$, and $W$ the set of those that are not the first point of one. Each of them has at least two points, since the first two points of $B$ are in $V$ and the last two in $W$. Then $V$ and $W$ are cups, so they have at most six points each. We have to show $|V\cup W|\le10$.

The end $x$ of a six-cup in $B$ belongs to $W$. Otherwise let $[x,y,z]=-$, and let $p$ be the point before $x$ on the cup. By nonextension $[p,x,y]=-$, and $p,x,y,z$ is a four-cap. In the same way the start of a six-cup belongs to $V$. No six-cup of $B$ ends where another one starts: let $a,\dots,t,p,x$ and $x,q,u,\dots$ be such cups. By nonextension $[a,x,q]=-$. If $[t,p,q]=+$, we can replace $x$ by $q$ in the first cup, and the chord property gives $[a,x,q]=+$. So $[t,p,q]=-$, and by reflection $[p,q,u]=-$. Then $t,p,q,u$ is a four-cap.

If $V$ and $W$ have at most five points each, we are done. If $|V|=6$, the last point of $V$ belongs to $W$. If $|W|=6$, the first point of $W$ belongs to $V$. If both have six points, these two points are different. In all cases $|V\cup W|\le10$.
\end{proof}
The set $H$ consists of \emph{all} payments that have both guards and a rank between $2$ and $n-3$. The guard points and the other points of the caps may be unpaid. When a configuration in Section~\ref{cases} says that $H$ has two or three points, this is a statement about the whole set $H$. It is not enough to know that $H_0$ has two or three points. With this weaker hypothesis the statements 12.8 and 13.8 below are satisfiable in the encoding of Section~\ref{another}.

\subsection*{Moving a payment}

\begin{lemma}\label{move}
In an order of the class let $\mathsf D(x)$ hold, and let $x,f,g,\dots$ be a six-cup.
\begin{enumerate}
\item[(i)] $f$ is unpaid, and $[x,f,k]=+$ for all $k>f$.
\item[(ii)] If $w$ is a payment with $x<w<f$, then $w,f,g,\dots$ is a six-cup.
\item[(iii)] Either there is an unpaid point $a$ with $x<a<f$ such that $a,f,g,\dots$ is a six-cup, or the next unpaid point after $x$ can be brought before $x$ by exchanges to the right.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $j$ be a guard point for $\mathsf D(x)$. By (P2), (P3) and (S3) we have
\begin{equation}\label{guard}
\begin{gathered}[]
[j,x,w]=+\ \text{ for all payments }w>x,\\
\text{if }[j,x,k]=-,\text{ then }k\text{ is unpaid and }[x,k,k']=+\text{ for all }k'>k .
\end{gathered}
\end{equation}
Indeed, in the first case we would get a four-cap with two paid ends or a five-cap that ends in $B$, and in the second case a five-cap that starts in $B$ or a six-cap.

(i) By nonextension $[j,x,f]=-$. Now use \eqref{guard}.

(ii) From $j<x<w<f$ we get $[x,w,f]=-$, and from $x<w<f<g$ we get $[w,f,g]=+$.

(iii) Suppose that there is no such $a$. Let $u$ be the next unpaid point after $x$. So $u\le f$, and only payments are between $x$ and $u$. Let $w$ be $x$ or one of them. By (ii) and nonextension $[v,w,f]=-$ for all $v<w$. We claim
\begin{equation}\label{block}
[v,w,u]=-\ \text{ for all }v<w,\qquad[w,u,k]=+\ \text{ for all }k>u .
\end{equation}
For $u=f$ the first part is clear. If $u<f$, then $[u,f,g]=-$ by assumption, and $[w,f,g]=+$. So $w<u<f<g$ gives $[w,u,f]=+$, and $v<w<u<f$ gives the first part. For $w=x$ the second part follows from the first one with $v=j$ and \eqref{guard}. For $w>x$ we have $[x,w,u]=-$ and $[x,u,k]=+$, and $x<w<u<k$ gives it. Now we exchange $u$ with these payments, the last one first. When $w$ is exchanged with $u$, the payments $w'>w$ that have already been exchanged come after $u$, and the sign of $w,u,w'$ is now $-[w,w',u]=+$. So all these exchanges are allowed.
\end{proof}

\subsection*{The two extreme orders}

\begin{lemma}\label{extreme}
There are nondecreasing functions $L\le R$ on $B$ with values in $\{0,\dots,N\}$ such that the orders of the class are exactly those given by the nondecreasing functions $q$ with $L\le q\le R$. If in an order of the class $x\in B$ and $j\notin B$ are consecutive, $x<j$, and $L(x)<j\le R(x)$, then the exchange of $x$ and $j$ to the right is allowed.
\end{lemma}
\begin{proof}
An exchange to the right increases one value of $q$ by one. If two such exchanges are possible in an order, their pairs are disjoint. After one of them the other one is still possible, since each pair is on one side of the other one, and the result does not depend on the order in which they are done. So by induction all maximal sequences of exchanges to the right from a given order end at the same order. An exchange does not change this last order. So it is the same for the whole class. Let $R$ be its function $q$. By reflection we get $L$. We have $L\le q\le R$ for all orders of the class.

Take a maximal sequence of exchanges to the right that begins with the order $L$. It ends with $R$. For each payment $x$ and each $j$ with $L(x)<j\le R(x)$ the points $x$ and $j$ are exchanged exactly once. At this moment the points before them are the payments before $x$ and the unpaid points before $j$. So whenever $x$ and $j$ are consecutive in an order of the class with $x<j$, the points before them and after them are the same as at that moment. This proves the last claim.

Let $q$ be nondecreasing with $L\le q\le R$. Start with the order $L$. As long as the present function $q'$ is different from $q$ and $q'\le q$, let $x$ be the last payment with $q'(x)<q(x)$. The next point after $x$ is not a payment $y$, since then $q'(y)=q'(x)<q(x)\le q(y)$. So it is the unpaid point $j=q'(x)+1$, and $L(x)<j\le R(x)$. We exchange $x$ and $j$. In this way we reach $q$.
\end{proof}
We call the orders with $q=L$ and $q=R$ the \emph{left} and the \emph{right extreme order}. The proof shows that we can also go from an order $q'$ to an order $q\ge q'$ by exchanges to the right only. If $q(w)=q'(w)$ for all payments $w<x$, then only payments $w\ge x$ are moved.

We say that $(x,j)$ is a \emph{label} if $x\in H$, $j$ is unpaid and $L(x)<j\le R(x)$. Then $j$ is a \emph{mark} and $x$ is its \emph{user}. A mark may have several users, and a user several marks. Since $L$ and $R$ are nondecreasing,
\begin{equation}\label{uncross}
\text{if $(x,j')$ and $(x',j)$ are labels, $x<x'$ and $j<j'$, then $(x,j)$ and $(x',j')$ are labels.}
\end{equation}

\begin{lemma}\label{persist}
Let $x\in B$. If $\mathsf D(x)$ holds, then in an order of the class with $q(x)=R(x)$ no six-cup starts at $x$ and ends at an unpaid point. If $\mathsf E(x)$ holds, then in an order of the class with $q(x)=L(x)$ no six-cup starts at an unpaid point and ends at $x$.
\end{lemma}
\begin{proof}
Let $x,f,\dots$ be a six-cup of the first kind. By (P1) there is no $a$ as in Lemma~\ref{move}(iii). So $x$ can be moved to the right, against the definition of $R$. The second claim is the mirror statement.
\end{proof}

\begin{lemma}\label{dandf}
Let $x_1<\dots<x_m$ be the points of $H$. For each $i$ there are labels $(x_i,d_i)$ and $(x_i,f_i)$ with $d_i\le f_i$ such that in every order of the class the following holds.
\begin{enumerate}
\item[(i)] There is a six-cup from an unpaid point to $x_i$ if and only if $q(x_i)\ge d_i$. In this case there is one whose second to last point is $d_i$, and there is none whose second to last point is smaller.
\item[(ii)] There is a six-cup from $x_i$ to an unpaid point if and only if $q(x_i)<f_i$. In this case there is one whose second point is $f_i$, and there is none whose second point is larger.
\end{enumerate}
Moreover $d_1\le\dots\le d_m$ and $f_1\le\dots\le f_m$. The same is true with $H_0$ in place of $H$.
\end{lemma}
\begin{proof}
Let $x=x_i$, and let $x,f,\dots$ be a six-cup with an unpaid last point in some order of the class. By Lemma~\ref{move}(i) $f$ is unpaid. The five-cup that starts at $f$ has unpaid ends. By Lemma~\ref{keep} it is a five-cup in all orders of the class. In all orders in which $x$ comes before $f$, the triple of $x$ and the first two points of this five-cup has the same sign. So the sequence $x,f,\dots$ is a six-cup in the orders of the class with $q(x)<f$ and in no other one, since for $q(x)\ge f$ it is not increasing. This is a statement on the sequence. The same six points can form a six-cup in another order again, which then begins with another point. The mirror statement holds for a sequence that ends with $d,x$: it is a six-cup exactly for $q(x)\ge d$. By \eqref{witness} and Lemma~\ref{persist} there is a six-cup of the first kind in the left extreme order. Let $f_i$ be the largest second point of such six-cups there. Let $d_i$ be the smallest second to last point of the six-cups of the second kind in the right extreme order. Then (i) and (ii) hold, since every six-cup of the first kind exists in the left extreme order, too. By Lemma~\ref{persist} $L(x)<d_i$ and $f_i\le R(x)$. As $f_i>L(x)$, there is an order with $q(x)=f_i$ by Lemma~\ref{extreme}. In it there is no six-cup of the first kind, so by \eqref{witness} there is one of the second kind, and $d_i\le f_i$.

Let $y=x_{i+1}$. In the left extreme order let $x,f_i,\dots$ be the six-cup in (ii). If $y<f_i$, then $y,f_i,\dots$ is a six-cup by Lemma~\ref{move}(ii), so $f_{i+1}\ge f_i$. If $f_i<y$, then $f_{i+1}>f_i$ is clear. The statement for $d_i$ follows by reflection.
\end{proof}

\subsection*{Arms}
Let $j$ be unpaid. An \emph{arm into $j$} is a five-cup $w_0,w_1,w_2,w_3,j$ in all orders of the class, and an \emph{arm from $j$} is a five-cup $j,w_3,w_2,w_1,w_0$ in all orders of the class, where in both cases one of the following holds:
\begin{enumerate}
\item[(A1)] $w_0$ is unpaid, or
\item[(A2)] $w_0$ is a payment, $w_1$ is unpaid, and there is an unpaid point $a$ strictly between $w_0$ and $w_1$ in all orders of the class such that the five-cup is still a five-cup in all these orders if $w_0$ is replaced by $a$.
\end{enumerate}
We call $j$ the \emph{mark} of the arm, $w_0$ its \emph{remote point} and $w_i$ its point in \emph{slot} $i$. The mark is in slot $4$. By Lemma~\ref{keep} every five-cup with unpaid ends is an arm. In case (A2) we may \emph{replace the remote point}: we get an arm with the remote point $a$ and the same points in the slots $1$ to $4$.

By Lemma~\ref{dandf} there are an arm into each $d_i$ and an arm from each $f_i$.

\begin{lemma}\label{armfacts}
\begin{enumerate}
\item[(i)] Let $w_0,w_1,w_2,w_3,j$ be an arm into $j$. If $h>j$ and $[w_3,j,h]=+$ in an order of the class, then $h$ is paid.
\item[(ii)] Let a payment $w$ and an unpaid point $u$ be on the same arm. If $w<u$, then $R(w)<u$. If $u<w$, then $u\le L(w)$.
\item[(iii)] Let $(x,j)$ be a label. All payments on an arm into $j$ are smaller than $x$, and all payments on an arm from $j$ are larger than $x$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) If $h$ is unpaid, $w_0,\dots,w_3,j,h$ or the same six-cup with $a$ in place of $w_0$ has unpaid ends. (ii) The arm has the same order in both extreme orders. (iii) By (ii) $R(w)<j\le R(x)$ for a payment $w$ on an arm into $j$, and $L(x)<j\le L(w)$ for one on an arm from $j$.
\end{proof}

\section{Selecting six-cups}\label{paths}

In this section let $n\in\{12,13,14\}$, let $x_1<\dots<x_m$ be the points of $H$, and put
\[
k=m-(n-12).
\]
By Lemma~\ref{ten} $k\ge2$. We call a six-cup \emph{relevant} if all its payments are in $H$. By \eqref{noeleven}
\begin{equation}\label{cost}
\text{in every order of the class the relevant six-cups have cost at least $k$,}
\end{equation}
since otherwise the $n-m$ points of $B\setminus H$ and $k-1$ other points meet all six-cups.

\subsection*{The two lists}
For $0\le t\le N$ let the \emph{cut} at $t$ be the order of the class with
\[
q(x)=\max(L(x),\min(t,R(x)))\qquad\text{for all $x\in B$.}
\]
Let $\mathcal I_t$ be the set of relevant six-cups of the right extreme order that end at a payment and whose second to last point is unpaid and at most $t$. Let $\mathcal O_t$ be the set of relevant six-cups of the left extreme order that start at a payment and whose second point is unpaid and larger than $t$.

\begin{lemma}\label{lists}
Every relevant six-cup of the cut at $t$ belongs, with the same order of its points, to $\mathcal I_t$ or $\mathcal O_t$.
\end{lemma}
\begin{proof}
If $q(w)<t$ in the cut, then $q(w)=R(w)$. If $q(w)>t$, then $q(w)=L(w)$.

Suppose that the six-cup ends at a payment $y$ with $q(y)\le t$. By the mirror statement of Lemma~\ref{move}(i) its second to last point $j$ is unpaid. As $j<y$, we have $j\le q(y)\le t$. For all other payments $w$ of the six-cup $q(w)<j\le t$, so $q(w)=R(w)$. If we go to the right extreme order, only $y$ moves among the points of the six-cup, and it moves to the right. So the six-cup is in $\mathcal I_t$. In the same way it is in $\mathcal O_t$ if it starts at a payment $x$ with $q(x)\ge t$: its second point $f$ is unpaid with $f>q(x)\ge t$, and all other payments $w$ on it have $q(w)\ge f>t$ and $q(w)=L(w)$.

By (P1) the six-cup has a paid end. Suppose that neither case applies. If it ends at a payment $y$, then $q(y)>t$, so $q(y)=L(y)$, and $y$ cannot be moved to the left past an unpaid point. By the mirror statement of Lemma~\ref{move}(iii) we can replace $y$ by an unpaid point. If it starts at a payment $x$, then $q(x)<t$, so $q(x)=R(x)$, and we can replace $x$ by an unpaid point. If both ends are paid, we replace both. This is possible, since the second point and the second to last point are different, and the two replacements do not change each other's assumptions. In all cases we get a six-cup with unpaid ends, a contradiction to (P1).
\end{proof}

For a six-cup in $\mathcal I_t$ we call the last point its \emph{owner} and the second to last point its \emph{mark}. For one in $\mathcal O_t$ the first point is the owner and the second one the mark.

\begin{lemma}\label{rows}
Let a six-cup in $\mathcal I_t$ or $\mathcal O_t$ have the owner $y$ and the mark $j$. Then $(y,j)$ is a label, and the other five points form an arm into $j$ or from $j$.
\end{lemma}
\begin{proof}
By reflection we may consider $\mathcal I_t$. Let $w_0,w_1,w_2,w_3,j,y$ be the six-cup in the right extreme order. If $w_0$ is unpaid, (A1) holds. Let $w_0$ be paid. By Lemma~\ref{move} $w_1$ is unpaid, and since $w_0$ cannot be moved to the right, there is an unpaid point $a$ with $w_0<a<w_1$ that can replace $w_0$. So $R(w_0)<a<w_1$. Hence $w_0<a<w_1$ in all orders of the class. The five-cup $a,w_1,w_2,w_3,j$ has unpaid ends, so it is a five-cup in all orders of the class. Since $w_0<w_1<w_2$ in all these orders, too, $w_0,w_1,w_2,w_3,j$ is a five-cup in them. This is (A2).

We have $j\le R(y)$. Suppose $j\le L(y)$. Let $w_0'$ be $w_0$ or, if $w_0$ is paid, the point $a$. In the left extreme order $w_0',w_1,w_2,w_3,j$ is a five-cup and $j<y$. So $w_0',\dots,j,y$ is a six-cup from an unpaid point to $y$, against Lemma~\ref{persist}.
\end{proof}

\subsection*{The network}
We use the slopes $\mu$ of \eqref{slopes} for each of the two extreme orders. We define a directed network $\mathcal N_t$ with a source and a sink. It has a node $g_x$ for each $x\in H$ and an arc of capacity $1$ from the source to $g_x$, the \emph{gate} of $x$. The rest consists of two parts, one for $\mathcal O_t$ and one for $\mathcal I_t$.

The part for $\mathcal O_t$ uses the left extreme order. For each point $v$ that is unpaid or in $H$ and each $i\in\{1,2,3,4\}$ it has a \emph{ladder} $\Lambda_i(v)$. This is a directed path with one node for each pair of such points that contains $v$. The nodes are ordered by increasing slope, and the arcs between consecutive nodes have capacity $1$. We call these arcs \emph{gaps}. There is a node $e(v)$ for each $v$, with an arc of capacity $1$ to the sink. There are the following arcs without a bound for the capacity:
\begin{itemize}
\item from $g_x$ to the node of $xv$ in $\Lambda_1(v)$, if $x<v$ and $v$ is unpaid with $v>t$ as a number,
\item from the node of $vw$ in $\Lambda_i(v)$ to the node of $vw$ in $\Lambda_{i+1}(w)$, if $v<w$ and $1\le i\le3$,
\item from the node of $vw$ in $\Lambda_4(v)$ to $e(w)$, if $v<w$.
\end{itemize}
The part for $\mathcal I_t$ is the mirror image, built from the reversal of the right extreme order, with the condition $v\le t$ in the first item. The gates belong to both parts.

A path from the source to the sink through the part for $\mathcal O_t$ gives points $x<v_1<\dots<v_5$. It enters a ladder at the node of one pair and leaves it at the node of another pair with a larger slope. So $[x,v_1,v_2]=[v_1,v_2,v_3]=\dots=+$, and $x,v_1,\dots,v_5$ is a six-cup in $\mathcal O_t$. Conversely every six-cup in $\mathcal O_t$ gives a path. The same holds for $\mathcal I_t$. We say that two arms into marks, or two arms from marks, are \emph{independent} if
\begin{enumerate}
\item[(I1)] their remote points are different,
\item[(I2)] if they have the same point $v$ in the same slot $i\in\{1,2,3\}$, then the two crossed triples are not both positive. These are the triples that consist of the neighbour of $v$ in slot $i-1$ of one arm, of $v$, and of the neighbour of $v$ in slot $i+1$ of the other arm.
\end{enumerate}
This does not depend on the order of the class, because in both crossed triples one neighbour comes before $v$ and one after $v$ in all orders.

\begin{proposition}\label{flow}
For every $t$ the network $\mathcal N_t$ has an integral flow of value $k$. An integral flow in $\mathcal N_t$ of value $r$ gives $r$ six-cups in $\mathcal I_t\cup\mathcal O_t$ with different owners. All their marks are different, and the arms of any two of the six-cups in $\mathcal I_t$, and of any two in $\mathcal O_t$, are independent.
\end{proposition}
\begin{proof}
Consider a cut of the network with a capacity less than $k$. It consists of arcs of capacity $1$. Each of them belongs to one point: the gate of $x$ to $x$, a gap of $\Lambda_i(v)$ to $v$, and the arc from $e(v)$ to $v$. Every relevant six-cup of the cut at $t$ gives a path by Lemma~\ref{lists}, and the path contains an arc of the cut of the network. So the six-cup contains the point of this arc. This gives fewer than $k$ points that meet all relevant six-cups of an order of the class, against \eqref{cost}. By the max-flow min-cut theorem there is a flow of value $k$, and since the capacities are integers, there is an integral one.

Every arc leads to a later ladder, to a later node of the same ladder or to the sink. So the network has no directed cycles, and an integral flow of value $r$ is a sum of $r$ paths. The owners are different because of the gates. (I1) holds because of the arcs that leave the nodes $e(v)$. Let two paths in the part for $\mathcal O_t$ have the same point $v$ in the same ladder $\Lambda_i(v)$. Suppose that both crossed triples are positive. Then both slopes at which the paths enter are smaller than both slopes at which they leave. So both paths use the gap after the larger one of the two entering nodes, a contradiction. For $i=2,3,4$ this is (I2), since $v_i$ is in slot $5-i$ of the arm. For $i=1$ let the paths have the same mark $v$, the owners $x,x'$ and the next points $w,w'$. By Lemma~\ref{move}(i) $[x,v,w']=[x',v,w]=+$, so this is not possible. So the marks of six-cups in $\mathcal O_t$ are different. The same holds for $\mathcal I_t$, and a mark of the first kind is larger than $t$, while one of the second kind is at most $t$.
\end{proof}

From now on all flows are integral. This is important in the next lemma, whose statement (iii) can fail for other flows: if the value $r$ is not an integer, $r+1$ can be larger than the maximum. Let $\rho(t)$ be the largest value of an integral flow in $\mathcal N_t$ that uses only the part for $\mathcal I_t$ and the gates, and $\omega(t)$ the same number for $\mathcal O_t$.

\begin{lemma}\label{ranksteps}
\begin{enumerate}
\item[(i)] $\rho(0)=\omega(N)=0$ and $\rho(N)\ge k$, $\omega(0)\ge k$. If $\rho(t)=i\le k$, there is an integral flow of value $k$ in $\mathcal N_t$ with exactly $i$ six-cups in $\mathcal I_t$ and $k-i$ in $\mathcal O_t$. In particular $\omega(t)\ge k-\rho(t)$.
\item[(ii)] $\rho(t-1)\le\rho(t)\le\rho(t-1)+1$ and $\omega(t)\le\omega(t-1)\le\omega(t)+1$.
\item[(iii)] If an integral flow in $\mathcal N_t$ that uses only the part for $\mathcal I_t$ has the value $r<\rho(t)$, there is an integral one with the value $r+1$ whose owners include the owners of the first one.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) The lists $\mathcal I_0$ and $\mathcal O_N$ are empty, so the second claim follows from Proposition~\ref{flow}. Take an integral flow of value $i$ in the part for $\mathcal I_t$. We increase it to the value $k$ in $\mathcal N_t$ along augmenting paths, by one unit each time, so the flow stays integral. An augmenting path from the source to the sink is simple, so it does not return to the sink. It uses exactly one arc into the sink, and it does not use one in the opposite direction. So the flow that enters the sink from the part for $\mathcal I_t$ does not become smaller. At the end the paths through this part form an integral flow in it, so their number is at most $\rho(t)=i$, and it is $i$.

(ii) A flow for $t-1$ is one for $t$ in the part for $\mathcal I_t$. An integral flow for $t$ is a sum of paths, and by Proposition~\ref{flow} at most one of them has the mark $t$. If we omit it, we have an integral flow for $t-1$. The second claim is the mirror statement.

(iii) As the flow is integral and not maximal in this part, there is an augmenting path for one unit in it. It is simple and does not return to the source. So a gate that is used by the flow remains used.
\end{proof}
Neither (i) nor (iii) says that a certain six-cup or a certain mark is preserved.

\begin{lemma}\label{sort}
Let labels $(y_1,j_1),\dots,(y_r,j_r)$ with different users and different marks be given. If $y'_1<\dots<y'_r$ are the users and $j'_1<\dots<j'_r$ the marks in increasing order, then all $(y'_i,j'_i)$ are labels.
\end{lemma}
\begin{proof}
Use \eqref{uncross} repeatedly.
\end{proof}

\subsection*{Paid remote points}

\begin{lemma}\label{remote}
Let two independent arms into $j<j'$ be given, and let $(y,j)$, $(y',j')$ be labels with $y<y'$. By replacing remote points we get two independent arms into $j$ and $j'$ whose remote points are unpaid or payments smaller than $y$. In particular, if $y=x_1$ and all payments of the arms are in $H$, both remote points are unpaid.
\end{lemma}
\begin{proof}
All payments on the first arm are smaller than $y$ by Lemma~\ref{armfacts}(iii). Let the remote point $w$ of the second arm be a payment with $w\ge y$. We replace it by an unpaid $a$. Then $a>R(w)\ge R(y)\ge j$, so all points of the new second arm come after all points of the first one. So the arms are independent.
\end{proof}

\subsection*{Thresholds}
The next lemma is used for $n=14$ and for $n=13$, $m=3$. In both cases $k\ge2$, and this is all that is needed.

\begin{lemma}\label{threshold}
Let $p$ and $c$ be the smallest $t$ with $\rho(t)\ge1$ and with $\rho(t)\ge2$. Let $z$ and $f$ be the largest $j$ with $\omega(j-1)\ge1$ and with $\omega(j-1)\ge2$. Then $p<c$, $f<z$, $p\le f$ and $c\le z$. Let $r$ be the first point of $H$ with $R(r)\ge p$ and $s$ the first point of $H$ after $r$ with $R(s)\ge c$. Let $v$ be the last point of $H$ with $L(v)<z$ and $u$ the last point of $H$ before $v$ with $L(u)<f$. Then these points exist, and the following holds.
\begin{enumerate}
\item[(i)] There are an $a$ with $p\le a<c$ and a $d$ with $f<d\le z$ such that $(r,p)$, $(r,a)$, $(s,c)$, $(u,f)$, $(v,d)$ and $(v,z)$ are labels.
\item[(ii)] There are independent arms into $a$ and $c$ whose payments are in $H$ and whose remote points are unpaid or smaller than $r$. There are independent arms from $f$ and $d$ whose payments are in $H$ and whose remote points are unpaid or larger than $v$. There are an arm into $p$ and an arm from $z$ with unpaid remote points whose payments are in $H$. If a remote point is paid, the arm is that of a six-cup in the flow, and together with the owner of this six-cup, which need not be the user of the mark, it is a six-cup of the right extreme order (for arms into marks) or of the left one (for arms from marks).
\item[(iii)] $r\le u$ and $s\le v$. If $w\in H$ and $r<w<s$, then $R(w)<c$. If $w\in H$ and $u<w<v$, then $L(w)\ge f$. So if there is a $w\in H$ with $r<w<s$, $u\le w$, or one with $u<w<v$, $w\le s$, then $f<c$.
\item[(iv)] $R(w)<p$ for all $w\in H$ with $w<r$, and $L(w)\ge z$ for all $w\in H$ with $w>v$.
\end{enumerate}
\end{lemma}
\begin{proof}
By Lemma~\ref{ranksteps} $\rho$ and $\omega$ take all values from $0$ to $k\ge2$, so $p,c,z,f$ exist, and $p<c$, $f<z$. We have $\rho(p-1)=0$, so $\omega(p-1)\ge k\ge2$ and $f\ge p$. We have $\rho(c-1)=1$, so $\omega(c-1)\ge1$ and $z\ge c$. Statement (iv) is the definition of $r$ and $v$.

There is a six-cup in $\mathcal I_p$. Its mark is $p$, since $\rho(p-1)=0$. Let $y$ be its owner. As $(y,p)$ is a label, $r$ exists and $r\le y$. If $r<y$, then in the right extreme order $p<r<y$, and by the mirror statement of Lemma~\ref{move}(ii) we can replace $y$ by $r$. So there is an integral flow of value $1$ in the part for $\mathcal I_p$ that uses the gate of $r$. We have $L(r)\le L(y)<p\le R(r)$, so $(r,p)$ is a label. The arm of this six-cup is an arm into $p$, and we replace its remote point if it is paid. This is also a flow in $\mathcal N_c$. By Lemma~\ref{ranksteps}(iii) there is one of value $2$ in the part for $\mathcal I_c$ whose owners are $r$ and another point $w$. The larger one of its two marks is $c$, since $\rho(c-1)=1$. Let $a$ be the smaller one. No six-cup in any $\mathcal I_t$ has a mark smaller than $p$, so $p\le a<c$ and $R(w)\ge p$. So $r<w$. By Lemma~\ref{sort} $(r,a)$ and $(w,c)$ are labels. As $R(w)\ge c$, $s$ exists and $s\le w$. So $L(s)\le L(w)<c$, and $(s,c)$ is a label. The arms of the two six-cups are independent. By Lemma~\ref{armfacts}(iii) and Lemma~\ref{remote} we get the first part of (ii). Lemma~\ref{sort} changes only the labels, and Lemma~\ref{remote} only replaces paid remote points by unpaid ones. So an arm whose remote point is still paid is the arm of one of the two six-cups, and its owner is the owner of that six-cup in the flow. The user that Lemma~\ref{sort} assigns to the mark can be another point. The statements on $u,v,f,d$ follow by reflection.

As $\omega(z)=0$ and $\omega(z-1)\ge1$, there is a six-cup in $\mathcal O_{z-1}$ with the mark $z$. Let $y$ be its owner. Then $L(y)<z$, so $y\le v$, and $R(v)\ge R(y)\ge z$. So $(v,z)$ is a label. We replace the remote point of the arm from $z$ if it is paid.

(iii) $R(u)\ge f\ge p$ gives $r\le u$, and $L(s)<c\le z$ gives $s\le v$. The next two statements are the definitions of $s$ and $u$. If $r<w<s$ and $u\le w$, then $f\le R(u)\le R(w)<c$. If $u<w<v$ and $w\le s$, then $f\le L(w)\le L(s)<c$.
\end{proof}

\section{Placements}\label{places}

We need orders of the class in which the users come shortly before their marks. We have two ways to choose them. For a payment $w$ and an unpaid point $j$ the statement $q(w)=j-1$ says that $j$ is the next unpaid point after $w$.

\begin{lemma}\label{blocks}
Let $G_1,\dots,G_g$ be nonempty sets of payments, each of them consisting of all payments from its first to its last one, where all points of $G_i$ come before all points of $G_{i+1}$. Let $j_1\le e_1<j_2\le e_2<\dots<j_g\le e_g$ be unpaid points, where $j_i=e_i$ unless $G_i$ has one point. For the first and the last point $x$ of each $G_i$ let $(x,j_i)$ and $(x,e_i)$ be labels. Then there is an order of the class with the following properties.
\begin{enumerate}
\item[(i)] The points of $G_i$ and then $j_i$ are consecutive in the order.
\item[(ii)] If $w$ is a payment after the points of $G_i$, then $w>e_i$. If it is also before the points of $G_{i+1}$, then $w<j_{i+1}$.
\item[(iii)] For $w\in G_i$ we have $[v,w,j_i]=-$ for all $v<w$ and $[w,j_i,k]=+$ for all $k>j_i$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $q(w)=j_i-1$ for $w\in G_i$. For a payment $w$ in no $G_i$ let $q(w)$ be the maximum of $L(w)$ and $e_i$, where $G_i$ is the last set before $w$, and $q(w)=L(w)$ if there is none. If $w$ is between $G_i$ and $G_{i+1}$, then $e_i\le R(w)$, because $R$ is nondecreasing, and $q(w)<j_{i+1}$, because $L(w)\le L(x)<j_{i+1}$ for the first point $x$ of $G_{i+1}$. For $w\in G_i$ we have $L(w)<j_i\le R(w)$ for the same reason. So $q$ is nondecreasing and $L\le q\le R$. The order exists by Lemma~\ref{extreme}, and (i) and (ii) hold.

Exchange $j_i$ with the points of $G_i$, the last one first. All these exchanges are allowed by Lemma~\ref{extreme}. When $w$ is exchanged, the points before $w$ are the same as in the original order, and the points after $j_i$ include those that were after $j_i$. This gives (iii).
\end{proof}

\begin{lemma}\label{labels}
Let $\mathcal L$ be a set of labels. For a payment $w$ let
\[
q(w)=\min\bigl(R(w),\ \min\{j-1:(x,j)\in\mathcal L,\ x\ge w\}\bigr),
\]
where the inner minimum is left out if there is no such label. This defines an order of the class. In this order the following holds for $(x,j)\in\mathcal L$.
\begin{enumerate}
\item[(i)] $x<j$.
\item[(ii)] If $w>x$ is a payment and $w<j$, there is a label $(x',j')\in\mathcal L$ with $x'\ge w$ and $j'\le j$.
\item[(iii)] If $g$ is unpaid and $x<g<j$, there is a label $(x',j')\in\mathcal L$ with $x'\ge x$ and $j'\le g$.
\end{enumerate}
\end{lemma}
\begin{proof}
The function is nondecreasing, and $q\le R$. If $(x,j)\in\mathcal L$ and $x\ge w$, then $L(w)\le L(x)\le j-1$. So $q\ge L$. (i) is clear. In (ii) $q(w)<j\le R(x)\le R(w)$, so $q(w)=j'-1$ for some label as required. (iii) $q(x)<g<j\le R(x)$, so $q(x)=j'-1<g$ for some label with $x'\ge x$.
\end{proof}

\begin{lemma}\label{cross}
Let $(x,j)$ be a label, and consider an order of the class with $x<j$. Let $w\ge x$ be a payment and $h$ an unpaid point with $w<h\le j$. For every other point $v$
\[
\begin{array}{ll}
[v,w,h]=-&\text{if }v<w,\\{}
[w,h,v]=+&\text{if }v>h,\\{}
[w,v,h]=+&\text{if $w<v<h$ and $v$ is unpaid,}\\{}
[w,v,h]=-&\text{if $w<v<h$ and $v$ is paid.}
\end{array}
\]
\end{lemma}
\begin{proof}
Let $q'(w')=\max(q(w'),j)$ for payments $w'\ge x$ and $q'(w')=q(w')$ for the others. Since $R(w')\ge R(x)\ge j$, this defines an order of the class, and we can reach it by exchanges to the right. At some moment $w$ and $h$ are exchanged. Just before that they are consecutive. The payments before $w$ and the unpaid points before $h$ come before both of them, and all other points come after both. The point $v$ has changed its position relative to $w$ or $h$ only in the last two cases. If $v$ is unpaid, it now comes before $w$, and $[w,v,h]=-\chi(v,w,h)=+$. If $v$ is paid, it now comes after $h$, and $[w,v,h]=-\chi(w,h,v)=-$. The first two cases are clear.
\end{proof}

\begin{lemma}\label{marks}
Let $(x,j)$ be a label, and consider an order of the class with $x<j$.
\begin{enumerate}
\item[(i)] No six-cup starts at $j$. No six-cup that starts before $x$ ends at $j$. If only payments are between $x$ and $j$ and $[v,w,j]=-$ for these payments $w$ and all $v<w$, no six-cup ends at $j$.
\item[(ii)] Let $j,w_3,w_2,w_1,w_0$ be an arm from $j$. Then $x,j,w_3,\dots,w_0$ is a six-cup.
\item[(iii)] Let $w_0,w_1,w_2,w_3,j$ be an arm into $j$. Then $[w_0,v,x]=+$ for $w_0<v<x$, and $[v,w_0,w_1]=-$ for all $v<w_0$ that are unpaid or smaller than $x$. In the order that we get by moving $x$ to the place directly after $j$, as in the proof of Lemma~\ref{cross}, $w_0,\dots,w_3,j,x$ is a six-cup.
\item[(iv)] In the order there is a cap with three or more edges whose last edge is $xj$.
\end{enumerate}
Let $(x',j')$ be another label with $x\ne x'$ and $j<j'$. Then there is no five-cup from $j$ to $j'$ in any order of the class.
\end{lemma}
\begin{proof}
By Lemma~\ref{cross} $[v,x,j]=-$ for $v<x$ and $[x,j,v]=+$ for $v>j$. So (ii) holds, and a six-cup that starts at $j$ can be extended by $x$. A guard point for $\mathsf D(x)$ gives (iv).

We use the exchanges to the right in the proof of Lemma~\ref{cross} up to the moment at which $x$ has been exchanged with $j$. They move only payments $\ge x$. At the end $j$ and $x$ are consecutive, and $[v,j,x]=+$ for all $v<j$. A six-cup that ends at $j$ and starts before $x$ is not lost by Lemma~\ref{keep}, because its first point is not moved. At the end $x$ comes after $j$. So $x$ is not on the six-cup, and the six-cup can be extended by $x$, a contradiction. For the last claim of (i) consider a six-cup that ends at $j$ and starts at $x$ or later. Its second to last point is a payment between $x$ and $j$, and this contradicts the assumption on these payments. This proves (i).

(iii) At the end of these exchanges the arm is still a five-cup, so with $x$ it is a six-cup. The first two statements are the chord property and nonextension for this six-cup. The points $v$ in question and $w_0$ are unpaid or smaller than $x$ by Lemma~\ref{armfacts}(iii). So their positions relative to $w_0,w_1$ and $x$ have not changed, as far as they are used.

For the last claim suppose that there is such a five-cup. By \eqref{uncross} we may suppose $x<x'$. By Lemma~\ref{blocks} there is an order in which $x$ and $j$ are consecutive and $x'$ and $j'$ are consecutive. The five-cup has unpaid ends, so it is a five-cup in this order. It does not contain $x'$, because $[v,x',j']=-$ for $v<x'$. After the exchange of $x'$ and $j'$ we can extend it by $x'$ at the end and by $x$ at the start. This is a seven-cup, a contradiction.
\end{proof}
The lemma says nothing about two marks of the same user. In a class for which \eqref{noeleven} is not assumed there can be a five-cup between them.

\section{The cases}\label{cases}

We keep the assumptions of Section~\ref{exchange}: $(Q,B)$ is a minimal state, $n=|B|$, and \eqref{noeleven} holds. In each case we show that the class contains an order with a certain configuration of arms and labels. A propositional formula says that this is not possible. The formulas have the names $17.1$ to $12.8$. They are described in Section~\ref{formulas}, where we give the reasons for all their clauses. Together they give the following statement.

\begin{proposition}[29 formulas]\label{none}
None of the configurations $17.1$ to $12.8$ that are described in this section exists.
\end{proposition}

The letters $a,c,d,e,f,p,z$ for marks are chosen anew in each case. The sets $H$ and $H_0$ have to be distinguished. For $16$ payments we use $H_0$, and for fewer payments $H$. They are equal if $|H|=n-10$, by Lemma~\ref{ten}.

By an \emph{early} orientation we mean the following. We compare the sequence of the $n$ truth values ``the payment with the rank $i$ is in $H$'' with the one for the reversal. We may replace the state by its reversal and assume that the first one is not smaller in the lexicographic order, where true is larger than false. This choice must be made before other choices.

\subsection*{At least 17 payments}
\begin{proposition}[formula 17.1]\label{seventeen}
A signed order without a four-cap has at most $16$ points.
\end{proposition}
By (P3) $B$ has no four-cap. So $n\le16$. We need a second consequence.

\begin{lemma}\label{fourcap}
Let $n=16$ and let $u$ be unpaid. In every order of the class there is a four-cap that consists of $u$ and three payments and starts or ends at $u$. If it starts with $u,w$, then $[v,u,w]=+$ for all $v<u$. If it ends with $w,u$, then $[w,u,v]=+$ for all $v>u$.
\end{lemma}
\begin{proof}
By Proposition~\ref{seventeen} $B\cup\{u\}$ contains a four-cap. By (P3) it contains $u$, and $u$ is one of its ends. If it starts with $u,w$ and $[v,u,w]=-$, there is a five-cap that ends in $B$, against (P2).
\end{proof}

\subsection*{16 payments}
Here we use $H_0$. Let $x_1<\dots<x_m$ be its points. By Lemma~\ref{ten} $m\ge6$. Lemma~\ref{dandf} holds for $H_0$, and we use the points $d_i$ and $f_i$ for $H_0$.

\smallskip\noindent\emph{Configuration 16.1.} Suppose that there are $i<l$ with $d_l<f_i$. Put $d=d_l$, $f=f_i$, and let $G$ consist of all payments from $x_i$ to $x_l$. For $w\in G$ we have $L(w)\le L(x_l)<d$ and $f\le R(x_i)\le R(w)$. So the following function $q$ gives an order of the class: $q=d$ on $G$, $q=L$ before $G$, and $q=R$ after $G$. Here $L(w)\le L(x_i)<d_i\le d$ for $w<x_i$, and $R(w)\ge f$ for $w>x_l$. So the points of $G$ come directly after $d$ in this order, and they are the only payments between $d$ and $f$. At least two of them are in $H_0$. There are an arm into $d$ and an arm from $f$ with unpaid remote points. Every $w\in G$ can be exchanged with $d$ to the left and with $f$ to the right, in a suitable order. As in Lemma~\ref{cross} we get
\begin{equation}\label{between}
\begin{aligned}
{}[v,d,w]&=+\ \text{ for }v<d,&\qquad[d,w,v]&=-\ \text{ for }v>w,\\
[v,w,f]&=-\ \text{ for }v<w,&[w,f,v]&=+\ \text{ for }v>f .
\end{aligned}
\end{equation}
In the third case $v$ is paid or $v\le d$, since the points of $G$ come directly after $d$.

\smallskip
From now on $d_l\ge f_i$ for all $i<l$. So $d_1\le f_1\le d_2\le f_2\le\dots\le d_m\le f_m$.

\smallskip\noindent\emph{Configuration 16.2.} Suppose that an unpaid $c$ satisfies $d_i\le c\le f_i$ for three indices $i<l<l'$. Then $c\le f_i\le d_l\le f_l\le d_{l'}\le c$. So $d_l=f_l=c$, and there are an arm into $c$ and an arm from $c$ with unpaid remote points. As $L(x_i)<d_i\le c\le f_i\le R(x_i)$, $c$ is a mark for all three points. We use Lemma~\ref{blocks} with one set $G_1$, which consists of all payments from $x_i$ to $x_{l'}$, and $j_1=c$. So a set of consecutive payments with at least three points of $H_0$ comes immediately before $c$.

\smallskip
From now on every value occurs at most twice among $d_1,\dots,d_m$ and at most twice among $f_1,\dots,f_m$. Let $\pi$ be the smallest index with $d_\pi>d_1$ and $\kappa$ the largest one with $f_\kappa<f_m$. Then $\pi\in\{2,3\}$ and $\kappa\in\{m-2,m-1\}$. As $m\ge6$, we have $\pi<\kappa$ and $d_1<d_\pi\le f_\kappa<f_m$.

\smallskip\noindent\emph{Configuration 16.3.} Let $d_\pi=f_\kappa=c$. Then $d_i=f_i=c$ for $\pi\le i\le\kappa$. So $\kappa=\pi+1$, and hence $\pi=3$, $\kappa=4$, $m=6$. We have $d_1=d_2<c$ and $c<f_5=f_6$. We use Lemma~\ref{blocks} with the marks $d_1<c<f_6$, where the three sets reach from $x_1$ to $x_2$, from $x_3$ to $x_4$ and from $x_5$ to $x_6$. There are arms into $d_1$ and into $c$ and arms from $c$ and from $f_6$, all with unpaid remote points.

\smallskip\noindent\emph{Configuration 16.4.} Let $d_\pi<f_\kappa$. We use Lemma~\ref{blocks} with the marks $d_1<d_\pi<f_\kappa<f_m$ and the sets that reach from $x_1$ to $x_{\pi-1}$, from $x_\pi$ to $x_\pi$, from $x_\kappa$ to $x_\kappa$ and from $x_{\kappa+1}$ to $x_m$. The first and the last one contain one or two points of $H_0$. The points of $H_0$ between $x_\pi$ and $x_\kappa$ come after $d_\pi$ and before $f_\kappa$. There are arms into the first two marks and from the last two marks. Here we choose an early orientation for $H_0$ in advance.

\smallskip
So $n\ne16$.

\subsection*{15 payments}
Let $x_1<\dots<x_m$ be the points of $H$. By Lemma~\ref{ten} $m\ge5$. We choose an early orientation and use the points $d_i$, $f_i$ of Lemma~\ref{dandf}. Put $a=d_1$ and $z=f_m$. Let $\pi$ be the smallest index with $d_\pi>a$, or $m+1$ if there is none, and let $\kappa$ be the largest index with $f_\kappa<z$, or $0$. All arms below have unpaid remote points. Their other points may be any payments.

\smallskip\noindent\emph{Configuration 15.1:} $a=z$. Then $d_i=f_i=a$ for all $i$. We use Lemma~\ref{blocks} with the mark $a$ and the set that reaches from $x_1$ to $x_m$. There are an arm into $a$ and an arm from $a$.

\smallskip\noindent\emph{Configuration 15.2:} $a<z$ and $\pi>\kappa$. Let $\sigma=\max(1,\kappa)$. Then $\sigma<\pi$ and $\sigma<m$. So $d_i=a$ for $i\le\sigma$ and $f_i=z$ for $i>\sigma$. We use the marks $a<z$ and the sets that reach from $x_1$ to $x_\sigma$ and from $x_{\sigma+1}$ to $x_m$. There are an arm into $a$ and an arm from $z$.

\smallskip
If $\pi\le\kappa$, then $2\le\pi\le\kappa\le m-1$ and $a<d_\pi\le f_\pi\le f_\kappa<z$. We write $c=d_\pi$ and $e=f_\kappa$. There are arms into $a$ and $c$ and arms from $e$ and $z$. The first set reaches from $x_1$ to $x_{\pi-1}$ and belongs to the mark $a$. The last one reaches from $x_{\kappa+1}$ to $x_m$ and belongs to $z$. Moreover,
\begin{equation}\label{extension}
\begin{aligned}
&\text{no point of $H$ that comes after $a$ extends the arm into $a$ to a six-cup,}\\
&\text{no point of $H$ that comes before $e$ extends the arm from $z$ to a six-cup.}
\end{aligned}
\end{equation}
Indeed the first kind of points are $x_i$ with $i\ge\pi$, and by Lemma~\ref{dandf}(i) a six-cup from an unpaid point with the last points $a,x_i$ would give $d_i\le a$. The second statement is the mirror statement: these points are $x_i$ with $i\le\kappa$, and $f_i<z$.

\smallskip\noindent\emph{Configuration 15.3:} $\pi\le\kappa$ and $c=e$. Then $d_i=f_i=c$ for $\pi\le i\le\kappa$. We use a second set, which reaches from $x_\pi$ to $x_\kappa$ and belongs to $c$.

\smallskip\noindent\emph{Configuration 15.4:} $\pi<\kappa$ and $c<e$. We use the sets $\{x_\pi\}$ for $c$ and $\{x_\kappa\}$ for $e$. The points of $H$ between them come after $c$ and before $e$.

\smallskip\noindent\emph{Configuration 15.5:} $\pi=\kappa$ and $c<e$. We use the set $\{x_\pi\}$ with the two marks $c<e$ in Lemma~\ref{blocks}. So no payment comes between $c$ and $e$.

\smallskip
So $n\ne15$. In these cases, and for $n=16$, we have not used \eqref{noeleven}, only that no payment can be dropped.

\subsection*{14 payments}
Now $m\ge4$ and $k=m-2$. We choose an early orientation and use Lemma~\ref{threshold}. We call the situation \emph{aligned} if $a\le f$ and $c\le d$. Suppose that it is not aligned. If $d<c$, we change nothing. Otherwise $f<a$, and we take the reversal of the state together with the labels and arms that we have chosen. The labels $(r,p),(r,a),(s,c),(u,f),(v,d),(v,z)$ become $(v,z),(v,d),(u,f),(s,c),(r,a),(r,p)$ with the names for the reversal, the arms into $p,a,c$ become the arms from $z,d,f$, and the other way round. All statements of Lemma~\ref{threshold} remain true, and now $d<c$. So $f<d<c\le z$ in both cases. We give up the early orientation. Only after this we choose an order of the class. We do not reverse an order in which the users have been placed. In all cases we use Lemma~\ref{labels}. The set $\mathcal L$ consists of $(r,a)$, $(s,c)$, $(u,f)$, $(v,d)$ and, in the second configuration, $(v,z)$.

\begin{lemma}\label{outside}
Let $c\le f$. Then the number of points of $H$ before $s$ and the number of points of $H$ after $u$ have a sum of at most $4$. If $m\ge5$, then $c\le f$. If $m\ge6$, then $c<f$.
\end{lemma}
\begin{proof}
Let $m\ge5$. By Lemma~\ref{ranksteps} there is a flow of value $m-2$ in $\mathcal N_{c-1}$ with one six-cup in $\mathcal I_{c-1}$ and $m-3$ in $\mathcal O_{c-1}$. So $\omega(c-1)\ge2$ and $c\le f$. As $\omega(f)\le1$, at most one of the $m-3$ marks in $\mathcal O_{c-1}$ is larger than $f$. So at least $m-4$ different marks lie between $c$ and $f$, and $c<f$ if $m\ge6$. Let $y_1<\dots<y_{m-2}$ be the owners and $j_1<\dots<j_{m-2}$ the marks. By Lemma~\ref{sort} $(y_i,j_i)$ are labels. As $R(y_1)\ge j_1\ge p$, we have $y_1\ge r$. As $j_2\ge c$, we have $R(y_2)\ge c$ and $y_2\ge s$. As $L(y_{m-2})<j_{m-2}\le z$, we have $y_{m-2}\le v$. As $j_{m-3}\le f$, we have $L(y_{m-3})<f$ and $y_{m-3}\le u$. So if $s=x_i$ and $u=x_l$, then $l-i\ge m-5$, and the sum is $(i-1)+(m-l)\le4$.

Let $m=4$. If $s\le u$, the sum is at most $3$. Let $u<s$. We have $r\le u$ and $R(u)\ge f\ge c$. So $u=r$ by the choice of $s$, and $s=v$ by reflection. If there were a $w\in H$ with $r<w<s$, we would get $L(w)\ge f\ge c>R(w)$ by Lemma~\ref{threshold}(iii), a contradiction. So $r$ and $s$ are neighbours in $H$, and the sum is $4$.
\end{proof}

If $c\le f$, then $a<c\le f<d$, and the situation is aligned. So we have one of the following.

\smallskip\noindent\emph{Configuration 14.1:} $m=4$, $a\le f<c\le d$, early orientation.

\smallskip\noindent\emph{Configuration 14.2:} $m=4$, $a<c$, $f<d<c\le z$, with the additional arm from $z$ and the label $(v,z)$.

\smallskip\noindent\emph{Configuration 14.3:} $m\ge4$, $a<c\le f<d$, early orientation, with the bounds of Lemma~\ref{outside}.

\smallskip
In the first two configurations $m=4=n-10$, so $H=H_0$ by Lemma~\ref{ten}. In all of them the arms have the properties in Lemma~\ref{threshold}(ii). For 14.3 we choose the remote points as follows.

\begin{lemma}\label{visible}
One can choose the independent arms into $a$ and $c$ such that at most one of the remote points is a payment. If the remote point $w$ of one arm is a payment, the unpaid remote point $t$ of the other arm can replace $w$: we have $R(w)<t<w_1$, where $w_1$ is the point in slot $1$ of the arm of $w$, and $t$ can be taken as the point $a$ in \textup{(A2)}. The mirror statement holds for the arms from $f$ and $d$.
\end{lemma}
\begin{proof}
Start with the arms of Lemma~\ref{threshold}. A payment that is a remote point is smaller than $r$, and its arm is the arm of a six-cup of the right extreme order. Replace every paid remote point as in (A2). If the new arms are independent, we take them. Otherwise consider (I2). The slots $2$ and $3$ are not affected, since their triples do not contain a remote point. Let the two arms have the same point $h$ in slot $1$, and let $w$ be a paid remote point of one of them. In the right extreme order $w,h,\dots$ is the beginning of the six-cup that consists of the arm and its owner. So $[w,h,v]=+$ for all $v>h$ by Lemma~\ref{move}(i). So the crossed triple that contains $w$ was positive before the replacement. Then the other crossed triple is negative, and it does not contain $w$. So (I2) still holds after $w$ has been replaced. If both remote points were paid, both crossed triples would have been positive, which is impossible.

So (I1) fails: the two remote points are now the same unpaid point $t$. Then the slots $1$ contain different points, since otherwise both crossed triples would be positive. We take one arm whose remote point $w$ was a payment, and undo its replacement. The two remote points are $w$ and $t$, and (I1) and (I2) hold.
\end{proof}

\subsection*{13 payments}
Now $m\ge3$ and $k=m-1$. We choose an early orientation.

\smallskip\noindent\textbf{Three points.} Let $m=3$. Then $H=H_0$ and $k=2$, and we use Lemma~\ref{threshold}. By (iii) of this lemma the pairs $(r,s)$ and $(u,v)$ are one of
\begin{equation}\label{sixpairs}
\begin{gathered}
(x_1,x_2),(x_2,x_3);\quad(x_1,x_2),(x_1,x_3);\quad(x_1,x_3),(x_2,x_3);\\
(x_1,x_3),(x_1,x_3);\quad(x_2,x_3),(x_2,x_3);\quad(x_1,x_2),(x_1,x_2),
\end{gathered}
\end{equation}
and if one of the two pairs is $(x_1,x_3)$, then $f<c$. As for $14$ payments there are two configurations. In the second one the labels and arms are reflected first, if necessary, including those for $p$ and $z$. The list \eqref{sixpairs} does not change under a reflection. Then we use Lemma~\ref{labels}.

\smallskip\noindent\emph{Configuration 13.7:} $m=3$, $a\le f$, $c\le d$, early orientation.

\smallskip\noindent\emph{Configuration 13.8:} $m=3$, $a<c$, $f<d<c\le z$, with the additional arm from $z$ and the label $(v,z)$.

\smallskip
A paid remote point is $x_1$ if it is on an arm into $a$ or $c$, and then $r=x_2$. It is $x_3$ if it is on an arm from $f$ or $d$, and then $v=x_2$.

\smallskip\noindent\textbf{Four or more points.} Let $m\ge4$.

\begin{lemma}\label{four}
After a reflection, if necessary, there are labels
\[
(y_1,a),\ (y_2,c),\ (x_{m-1},f),\ (x_m,d)\qquad\text{with }a<c\le f<d,\quad y_1<y_2\le x_{m-1},
\]
independent arms into $a$ and $c$ and independent arms from $f$ and $d$, all with payments in $H$. If $c=f$, then $y_2=x_{m-1}$. If $m\ge5$, then $y_2<x_{m-1}$ and $c<f$. The points $y_1,y_2$ are $x_1,x_2$ or $x_1,x_3$ or $x_2,x_3$. If they are $x_1,x_2$, no reflection was necessary. If a remote point of an arm is paid, the arm together with its owner in the flow is a six-cup of the right extreme order (for arms into marks) or of the left one (for arms from marks). This owner need not be the user in the label.
\end{lemma}
\begin{proof}
Let $t$ be the smallest number with $\rho(t)=2$. It exists by Lemma~\ref{ranksteps}, since $k\ge3$.

Let $m\ge5$. There is a flow of value $m-1$ in $\mathcal N_t$ with exactly two six-cups in $\mathcal I_t$ and $m-3\ge2$ in $\mathcal O_t$. By Lemma~\ref{sort} we may assign the marks to the owners in increasing order. We keep the two marks in $\mathcal I_t$ and the last two marks in $\mathcal O_t$. Only one point of $H$ is not an owner. So the first two owners are $x_1,x_2$ or the last two are $x_{m-1},x_m$. After a reflection, if necessary, the second one is the case, and the first two owners are as claimed.

Let $m=4$, so $k=3$. There is a flow of value $3$ in $\mathcal N_{t-1}$ with one six-cup in $\mathcal I_{t-1}$, whose owner we call $y$, and two in $\mathcal O_{t-1}$. Let $u_1<u_2<u_3$ be the owners, and let $f<d$ be the marks of the two six-cups in $\mathcal O_{t-1}$. Then $f\ge t$, and by Lemma~\ref{sort} $(u_2,f)$ and $(u_3,d)$ are labels. By Lemma~\ref{ranksteps}(iii) there is a flow of value $2$ in the part for $\mathcal I_t$ whose owners $v_1<v_2$ include $y$. Let $j_1<j_2$ be its marks. Then $j_2=t$, since $\rho(t-1)=1$, and $(v_i,j_i)$ is a label. We claim that $(\min(u_i,v_i),j_i)$ is a label for $i=1,2$. As $L(\min(u_i,v_i))\le L(v_i)<j_i$, we have to show $R(u_i)\ge j_i$. Suppose $R(u_1)<j_1$. Then $R(u_1)<t$, so $u_1$ is not the owner of a mark in $\mathcal O_{t-1}$, and $u_1=y$. But $y$ is the owner of one of the marks $j_1,j_2$, a contradiction. Suppose $R(u_2)<j_2=t$. Then neither $u_1$ nor $u_2$ is the owner of a mark in $\mathcal O_{t-1}$, but there is only one other owner, a contradiction.

Put $a=j_1$, $c=t$, $y_1=\min(u_1,v_1)$ and $y_2=\min(u_2,v_2)$. Then $y_1<y_2\le u_2<u_3$ and $a<c\le f<d$. If $c=f$, we replace $y_2$ by $u_2$. This is possible, since $(u_2,f)$ is a label. If $y_2<u_2$, we have four users, so they are $x_1,x_2,x_3,x_4$. If $y_2=u_2$, we have three users. After a reflection, if necessary, the last two are $x_3,x_4$. This works because at most one point of $H$ is missing, and $u_2$ stays the user of $c$ and $f$ under a reflection.

For the last claim we note for each arm the owner of its six-cup before Lemma~\ref{sort} is used. This lemma changes labels and no arm. If Lemma~\ref{remote} replaces a remote point, the new one is unpaid. So an arm with a paid remote point is still the one of its six-cup. The six-cups in $\mathcal I_t$ belong to the right extreme order and those in $\mathcal O_t$ to the left one. A reflection exchanges the two orders and the two directions.
\end{proof}

The reflection in this lemma is one of the state, the labels and the arms. The independence of arms is not affected. After it we choose the order: we use Lemma~\ref{blocks} with the four sets $\{y_1\},\{y_2\},\{x_{m-1}\},\{x_m\}$, or with three sets if $y_2=x_{m-1}$. In this case the second set has the marks $c\le f$. By Lemma~\ref{remote} the remote points of the arms from $f$ and $d$ are unpaid. If $y_1=x_1$, those of the arms into $a$ and $c$ are unpaid, too. If $y_1=x_2$, a paid remote point of these arms is $x_1$. We get the following configurations.

\smallskip\noindent\emph{Configuration 13.1:} $m=4$, users $y_1\in\{x_1,x_2\}$, $x_3$, $x_4$, marks $a<c=f<d$, all remote points unpaid.

\smallskip\noindent\emph{Configuration 13.2:} $m=4$, users $y_1\in\{x_1,x_2\}$, $x_3$, $x_3$, $x_4$, marks $a<c<f<d$. If $y_1=x_2$, a remote point of an arm into $a$ or $c$ may be $x_1$.

\smallskip\noindent\emph{Configuration 13.3:} $m\ge5$, users $x_2,x_3,x_{m-1},x_m$, marks $a<c<f<d$, all remote points unpaid.

\smallskip\noindent\emph{Configuration 13.4:} $m\ge5$, users $x_1,x_3,x_{m-1},x_m$, marks $a<c<f<d$, all remote points unpaid.

\smallskip\noindent\emph{Configuration 13.5:} $m\ge4$, users $x_1,x_2,x_{m-1},x_m$, marks $a<c<f<d$, all remote points unpaid, early orientation.

\smallskip\noindent\emph{Configuration 13.6:} $m\ge4$, users $x_1,x_2,x_{m-1},x_m$, marks $p<a<f<d$, where the arm into $p$ has an unpaid remote point and its other points may be any payments, all points of the arm into $a$ are unpaid and come after $p$, and the arms from $f$ and $d$ are as before.

\smallskip
It remains to consider $y_1=x_2$ with $c=f$ or $m\ge5$, where $x_1$ is a remote point. We replace all paid remote points of the arms into $a$ and $c$ by unpaid ones. If the arms are still independent, we have the configuration 13.1 or 13.3. Otherwise we argue as in the proof of Lemma~\ref{visible}. It uses only that an arm with a paid remote point forms a six-cup of the right extreme order with its owner, and this is the last claim of Lemma~\ref{four}. So the two remote points are now the same unpaid point $t$, and one of them has replaced $x_1$. So $R(x_1)<t$. All payments on the arm into $a$ are smaller than $x_2$, so $x_1$ is the only possible one, and it comes before $t$. So all points of the new arm into $a$ are unpaid. Put $p=d_1$, as in Lemma~\ref{dandf}. There is an arm into $p$ with an unpaid remote point, and $(x_1,p)$ is a label. We have $p\le R(x_1)<t$. So all points of the arm into $p$ come before all points of the arm into $a$. We omit the arm into $c$ and the label $(y_2,c)$. This is the configuration 13.6. Here we use Lemma~\ref{blocks} anew, for the class and not for an order chosen before, where the set $\{x_1\}$ has the mark $p$, the set $\{x_2\}$ the mark $a$, and the sets $\{x_{m-1}\}$ and $\{x_m\}$ the marks $f$ and $d$. This step uses that $x_1$ cannot be dropped. In an order with $q(x_1)=R(x_1)$ no six-cup goes from $x_1$ to an unpaid point, by Lemma~\ref{persist}. If none went from an unpaid point to $x_1$ either, $x_1$ could be dropped, against the minimality of $n$. So $d_1$ exists. So this branch uses the minimality of $n$ in addition to \eqref{noeleven}, and it does not give eleven points when $x_1$ can be dropped.

\subsection*{12 payments}
Now $m\ge2$ and $k=m$. We choose an early orientation. In a flow of value $m$ all points of $H$ are owners. By Lemma~\ref{sort} the $i$-th mark is a mark of $x_i$.

\smallskip\noindent\textbf{Four or more points.} Let $m\ge4$. Put $i=2$ for $m\le5$ and $i=3$ for $m\ge6$. Take a $t$ with $\rho(t)=i$ and a flow of value $m$ in $\mathcal N_t$ with exactly $i$ six-cups in $\mathcal I_t$ (Lemma~\ref{ranksteps}). By Lemma~\ref{remote} we may assume that all remote points are unpaid. We use Lemma~\ref{blocks} with sets of one point. All arms have their payments in $H$.

\smallskip\noindent\emph{Configurations 12.3, 12.4, 12.5:} $m=4,5,6$, the marks $j_1<\dots<j_m$ of $x_1,\dots,x_m$, arms into the first $2$, $2$, $3$ marks and from the last $2$, $3$, $3$ marks. The arms into $j_1,j_2$ are independent, and so are the arms from $j_{m-1},j_m$.

\smallskip\noindent\emph{Configuration 12.6:} $m\in\{7,8\}$, the same with arms into the first $3$ marks, which belong to $x_1,x_2,x_3$, and from the last $4$ marks, which belong to $x_{m-3},\dots,x_m$. For $m=8$ we omit the mark of $x_4$. The point $x_4$ comes after $j_3$ and before the next mark in Lemma~\ref{blocks}.

\smallskip
There are no more cases, since $H$ has only the ranks from $2$ to $9$.

\smallskip\noindent\textbf{Three points.} Let $m=3$, and let $t$ be the smallest number with $\rho(t)=2$. We take two flows. The first one is a flow of value $3$ in $\mathcal N_t$ with two six-cups in $\mathcal I_t$. Their marks $a<c$ are marks of $x_1$ and $x_2$, and $c=t$. The second one is a flow of value $3$ in $\mathcal N_{t-1}$ with one six-cup in $\mathcal I_{t-1}$ and two in $\mathcal O_{t-1}$. The marks $f<d$ of the last two are marks of $x_2$ and $x_3$, and $f\ge t=c$. We use Lemma~\ref{blocks} with the sets $\{x_1\},\{x_2\},\{x_3\}$, where $x_2$ has the marks $c\le f$.

\smallskip\noindent\emph{Configuration 12.1:} $m=3$, marks $a<c=f<d$ of $x_1,x_2,x_3$. \emph{Configuration 12.2:} $m=3$, marks $a<c<f<d$ of $x_1,x_2,x_2,x_3$. In both cases all remote points are unpaid, the arms into $a$ and $c$ are independent, and those from $f$ and $d$ are independent.

\smallskip\noindent\textbf{Two points.} Let $m=2$. By Lemma~\ref{ten} $H=H_0$. We write $x<y$ for the points of $H$. By \eqref{noeleven} the eleven points of $B\setminus\{h\}$ do not meet all six-cups, for $h=x$ and for $h=y$. So in every order of the class
\begin{equation}\label{private}
\text{for $h\in\{x,y\}$ there is a six-cup whose only payment is $h$.}
\end{equation}
By (P1) $h$ is an end of it. We call such a six-cup \emph{private}. The proof of Lemma~\ref{dandf} works for private six-cups in place of all six-cups with an unpaid other end, with \eqref{private} in place of \eqref{witness}: in the last step the six-cup is still private if $x$ is replaced by $y$. So for each $h$ there are a smallest mark $d(h)$ of a private six-cup that ends at $h$ in the right extreme order and a largest mark $f(h)$ of a private six-cup that starts at $h$ in the left extreme order, both are marks of $h$, and $d(x)\le d(y)$, $f(x)\le f(y)$. Put $p=d(x)$ and $z=f(y)$.

\begin{lemma}
$\mathcal O_z$ and $\mathcal I_{p-1}$ are empty.
\end{lemma}
\begin{proof}
Let a six-cup in $\mathcal O_z$ have the owner $h$ and the mark $j>z$. Every other payment $w$ on it comes after $j$ in the left extreme order. So $L(w)\ge j>z$. But $w\in H$ and $L(w)\le L(y)<z$, a contradiction. So the six-cup is private, and $j\le f(h)\le f(y)=z$, a contradiction. The second claim is the mirror statement.
\end{proof}
So by Proposition~\ref{flow} there are flows of value $2$ in $\mathcal N_z$ with two six-cups in $\mathcal I_z$ and in $\mathcal N_{p-1}$ with two six-cups in $\mathcal O_{p-1}$. Let $a<c$ and $f<d$ be their marks. Then $c\le z$ and $p\le f$, and $(x,a)$, $(y,c)$, $(x,f)$, $(y,d)$ are labels. The arms of each pair are independent, and by Lemma~\ref{remote} we may assume that their remote points are unpaid. The arm into $a$ and the arm from $d$ contain no payment, the arm into $c$ contains no payment except possibly $x$, and the arm from $f$ none except possibly $y$. There is also an arm from $z$ without a payment, and $(y,z)$ is a label.

\smallskip\noindent\emph{Configuration 12.7:} $a\le f$ and $c\le d$, early orientation. We use Lemma~\ref{blocks} with the set $\{x\}$ for $a$ and $\{y\}$ for $c$.

\smallskip\noindent\emph{Configuration 12.8:} Otherwise we may suppose $d<c$ after a reflection of the state, the labels and the arms. Indeed, there is also an arm into $p$ without a payment, and $(x,p)$ is a label. A reflection exchanges $a,c$ with $d,f$, $p$ with $z$ and $x$ with $y$, and the inequalities $c\le z$ and $p\le f$ are exchanged. So $f<d<c\le z$ and $a<c$. We use the additional arm from $z$. After this we choose the order. In Lemma~\ref{blocks} the set $\{x\}$ has the marks $\min(a,f)\le f$, and the set $\{y\}$ has the marks $d<z$.

\smallskip
This finishes the proof of Theorem~\ref{eleven}, if Proposition~\ref{none} holds.\qed

\section{The count}\label{count}

\begin{proof}[Proof of Theorem~\textup{\ref{general}}]
Let $P$ be a finite set of points in the plane, no three on a line, without a convex heptagon. We show $|P|\le b+15$. We may suppose that $P$ is not empty. By Theorem~\ref{three} we can delete at most three points such that the rest $M$ is not empty and has a free hull vertex $o$. The view $Q_0$ of $M$ from $o$ is a signed order with $|M|-1$ points. By Lemma~\ref{saturates} no six-cup of $Q_0$ is supported. By Theorem~\ref{paid} it has a paid set $B_0$. By Theorem~\ref{eleven} there are a signed order $Q$ with the same number of points and a set $X$ of at most eleven points that meets all six-cups of $Q$. So $Q\setminus X$ is a signed order without six-cups, and it has at most $b$ points. Hence
\[
|P|\le|M|+3=|Q|+1+3\le b+11+1+3=b+15 .\qedhere
\]
\end{proof}
The order $Q$ does not have to come from points in the plane. This is why $b$ has to be a bound for all signed orders.
\begin{proof}[Proof of Theorem~\textup{\ref{main}}]
By \cite[Theorem~92]{L} we can use $b=42$ in Theorem~\ref{general}. So $\ES(7)\le42+16=58$.
\end{proof}

\section{The formulas}\label{formulas}

In this section we prove Proposition~\ref{none}, with the help of a SAT solver. For each configuration we choose names for some points of the order, describe the situation by a propositional formula, and give the reason why every clause is true. The $29$ formulas are unsatisfiable, so the configurations do not exist. Only one direction matters: an order with the configuration must give an assignment that satisfies all clauses. The formulas may leave out information, and they do. The description is meant to be complete enough for a reader who wants to write other programs. Such a reader may leave out clauses or use other variables.

There are ten programs. Table~\ref{ledger} lists the formulas. The programs share the header \key{order.hpp}. The comments in the sources use the words of this paper.

\subsection{Names and variables}
The names $0,\dots,n-1$ are the payments in their order. The other names stand for marks and for the points of arms. All payments have names, except that we do not use this for formula 17.1, where the names are any $17$ payments. The configuration gives an order of the class, and all variables describe this order $Q$.
\begin{itemize}
\item \emph{Order.} For two names $i,j$ there is a variable for $i<j$. Two names may belong to the same point. This is allowed for a payment and a name of an arm that may be paid, and for two names of different arms or a mark and a name of an arm. Then there is a variable for $i=j$. The variable is left out if the configuration shows that the two points are different. For each name of an arm that may be paid there is a variable that says that its point is unpaid. If it is paid, it is equal to one of the names $0,\dots,n-1$, since all payments have names.
\item \emph{Signs.} For three names there is a variable for the sign of the three points in their order in $Q$. If two of the points are equal, the variable has a fixed value that is the same for all names of the same points.
\item \emph{Ranks.} For $i<j$ and $e\ge2$ there are variables that say $I(i,j)\ge e$, $D(i,j)\ge e$, $O(i,j)\ge e$ and $W(i,j)\ge e$. They are computed in $Q$, so points without a name count.
\item \emph{Ends.} For $i<j$ there are variables that say that there is a four-cup, a four-cap or a six-cup from $i$ to $j$. For $i<j<k$ there are variables that say that there is a four-cup, a four-cap or a five-cup that starts at $i$ and ends with $j,k$. These chains may use points without a name.
\item \emph{Guards.} For each payment $x$ there are variables for $\mathsf D(x)$ and $\mathsf E(x)$ and for the two conditions in the definition of $H_0$.
\item \emph{Users.} For a payment $x$ and a mark $j$ there is a variable that says that $x$ is an \emph{assigned user} of $j$. Its meaning depends on the formula, and we give the value that satisfies the clauses:
\begin{enumerate}
\item[(U1)] 16.2: $x$ is a point of $H_0$ in the set $G_1$ in front of the mark.
\item[(U2)] 16.3 and 15.1 to 15.3, the first and the last mark of 16.4, 15.4 and 15.5: $x$ is a point of $H$ (in 16.3 and 16.4 of $H_0$) that comes before $j$ and after the preceding mark, if there is one. These are the points of $H$ or $H_0$ in the set $G_i$ in front of $j$.
\item[(U3)] The middle marks of 16.4, 15.4 and 15.5 and all marks of 12.1 to 12.6 and 13.1 to 13.6: $x$ is the last payment before $j$, and it is in $H$ or $H_0$.
\item[(U4)] 12.7, 12.8, 13.7, 13.8 and 14.1 to 14.3: $x$ is the user that is named in the configuration.
\end{enumerate}
A mark can have further users in the sense of Section~\ref{exchange}, that is, labels that are not assigned. The formulas do not speak about them.
\item \emph{Counters.} The programs count the points of $H$ or $H_0$ among the first or the last payments. A counter has its true value.
\end{itemize}

\subsection{Clauses that hold for all states}\label{base}
\begin{enumerate}
\item[(F1)] The order is a linear order of the points, and equal names have equal comparisons and signs.
\item[(F2)] The four-sign rule. The clauses exclude the patterns $+,-,+$ and $-,+,-$ in the first, second and third place and in the first, third and fourth place. Every sequence of four signs with two or more changes contains one of them.
\item[(F3)] The inequalities \eqref{sums} and \eqref{grow}, and $I(i,j),O(i,j)\le5$, $D(i,j),W(i,j)\le4$.
\item[(F4)] A chain is extended by a triple of the same sign. By (S2) there are no four-cup and five-cap, and no four-cap and five-cup, with the same ends, and a six-cup has the chord property.
\item[(F5)] The rules for paid sets: no six-cup has two unpaid ends, no five-cap has a paid end, and no four-cap has two paid ends.
\item[(F6)] If $[i,j,k]$ has one sign, the ranks of the other sign satisfy a weak inequality: if $[i,j,k]=+$, then $D(i,k)\le D(i,j)$ and $W(i,k)\le W(j,k)$, and if $[i,j,k]=-$, then $I(i,k)\le I(i,j)$ and $O(i,k)\le O(j,k)$. The ranks need not be equal.
\item[(F7)] If $\mathsf D(x)$ holds, the second point of a six-cup that starts at $x$ is unpaid. If a negative triple ends at $x$ and starts at a payment, or if a four-cap ends at $x$, then $\mathsf D(x)$ holds. If $\mathsf D(x)$ holds, then $I(x,w)\ge2$ for all payments $w>x$. If in addition $W(x,k)\ge2$, then $I(x,k)\ge2$. The mirror statements hold.
\item[(F8)] Let $i<x$ be payments with $I(i,x)\ge e$. Then at most $5-e$ payments $w>x$ do not satisfy $\mathsf D(w)$, and there are at most six payments that do not satisfy $\mathsf D$. The mirror statements hold. The same is true with the guards of $H_0$ in place of $\mathsf D$ and $\mathsf E$.
\end{enumerate}
We give the reasons for the last three groups.

For (F6) let $[i,j,k]=+$ and let $g,i,k$ be the last three points of a cap. The four signs of $g<i<j<k$ are $[g,i,j]$, $[g,i,k]=-$, $[g,j,k]$, $[i,j,k]=+$. So $[g,i,j]=-$, and the cap up to $i$ can be continued with $j$. If $D(i,k)=1$, there is nothing to show. The other three inequalities follow by reflection and by the exchange of all signs.

(F7) The first claim is Lemma~\ref{move}(i), and the second one is the definition. The others are \eqref{guard}: for a guard point $g$ of $x$ we have $[g,x,w]=+$, and if there is a $k'$ with $[x,k,k']=-$, then $[g,x,k]=+$.

(F8) Let $w_1<w_2<\dots$ be the payments after $x$ without the guard $\mathsf D$. A negative triple whose first point is a payment does not end at $w_i$. So $[i,x,w_1]=[x,w_1,w_2]=[w_1,w_2,w_3]=\dots=+$. So the cup that ends with $i,x$ can be extended by all of them, and it has at most six points. In the same way the payments without $\mathsf D$ are a cup.

\subsection{Clauses for arms, marks and users}\label{arms}
\begin{enumerate}
\item[(F9)] The five points of each arm are a cup. They have their order in $Q$, and the names of arms are compared with marks and with the payments of a certain rank as the configuration says. For example, if $i$ users come before a mark and $l$ users after it, the mark comes after the payment $1+i$ and before the payment $n-2-l$, since all users have ranks between $2$ and $n-3$.
\item[(F10)] In all formulas except 16.1 each mark of the configuration has an assigned user $x$ with $x<j$. Here and in (F11) and (F12) we go through the names of the marks. So a point with two names can have two assigned users, and a payment can be the assigned user of several marks. The payments between a user and its mark and the signs with a user and its mark satisfy Lemma~\ref{blocks} or Lemma~\ref{labels} and Lemma~\ref{cross}.
\item[(F11)] No six-cup starts at a mark. No six-cup ends at a mark, if it starts before an assigned user of the mark or if only payments with the signs in Lemma~\ref{marks}(i) are between the user and the mark. No five-cup joins two marks with different assigned users.
\item[(F12)] If $x$ is a user of $j$, then $D(x,j)\ge3$. If there is an arm from $j$, then $O(x,j)=5$. The chords and the nonextension for the six-cups in Lemma~\ref{marks}(ii) and (iii).
\item[(F13)] \emph{Extensions.} For an arm $w_0,\dots,w_3,j$ into $j$ and a point $h>j$ let $\mathsf P(j,h)$ say $[w_3,j,h]=+$. Then $h$ is paid, $I(j,h)=5$, and $[j,h,k]=-$ for all $k>h$. If $j<i<h$, $\mathsf P(j,h)$ and $[j,i,h]=-$, then $\mathsf P(j,i)$. If moreover $\mathsf E(h)$ holds, then $[i,j,h]=+$ for all $i<j$, and $[j,w,h]=-$ for all payments $w$ between $j$ and $h$. The mirror statements define and restrict $\mathsf Q(h,j)$ for an arm from $j$.
\item[(F14)] Let $j,h,k,i$ be a four-cap from a mark $j$ with an arm into it. If there is an arm from the mark $i$, then $\mathsf P(j,h)$ or $\mathsf Q(k,i)$. If $i$ is a payment, then $\mathsf P(j,h)$. If a five-cap starts with $j,h$, then $\mathsf P(j,h)$. The mirror statements hold.
\item[(F15)] The two independence conditions (I1) and (I2) for the pairs of arms that are independent in the configuration.
\end{enumerate}
The groups (F10) to (F12) need $x<j$. In 16.1 the payments come after the mark $d$, so these groups are not used there. In 12.2, 13.2 and 15.5 one user has two marks, and we call them its \emph{first} and its \emph{second} mark. The first one is directly after the user. Unpaid points without a name can come between the user and the second one. So for the second mark (F11) does not say that no six-cup ends at it, and it does not say anything about five-cups from the first to the second mark. The signs with the user and the second mark in (F10) come from Lemma~\ref{cross}. No other named point of an arm comes between the two marks. In 12.7 and 12.8 a user has two or three marks, and between it and the later ones there can be unpaid points without a name. There the clauses of (F11) are restricted as described in Section~\ref{single}.

The reasons are as follows. (F9) is part of the configuration, together with Lemma~\ref{armfacts}. In particular the second to last point of an arm into a mark $j$ comes before all payments in the set $G_i$ in front of $j$, by the negative signs in Lemma~\ref{blocks}(iii). (F10) to (F12) are the lemmas of Section~\ref{places}. If Lemma~\ref{blocks} is used, the remote point of an arm into $j$ comes before the user. So all points before this remote point are unpaid or smaller than the user, and the second statement of Lemma~\ref{marks}(iii) holds for all of them.

(F13) By Lemma~\ref{armfacts}(i) $h$ is paid. As $w_0,\dots,w_3,j,h$ is a six-cup, $I(j,h)=5$, and the next signs are nonextension. From $w_3<j<i<h$ with $[w_3,j,h]=+$ and $[j,i,h]=-$ we get $[w_3,j,i]=+$. Let $\mathsf E(h)$ hold and let $h,k,\dots$ be the beginning of a negative triple that ends at a payment or of a four-cap. By nonextension $[j,h,k]=-$. If $[i,j,h]=-$ for some $i<j$, then $i,j,h,k,\dots$ is a five-cap that ends in $B$ or a six-cap. If $w$ is a payment with $j<w<h$, then $[w,h,k]=+$ by \eqref{guard}. The four signs of $j<w<h<k$ give $[j,w,h]=-$.

(F14) If $[w_3,j,h]=-$ and $[k,i,w'_3]=-$, where $w'_3$ is the point after $i$ on the arm from $i$, then $w_3,j,h,k,i,w'_3$ is a six-cap. In the other two cases we would get a five-cap with a paid end and a six-cap.

(F15) is part of the configuration.

\subsection{The single formulas}\label{single}
Besides the groups (F1) to (F15) the formulas contain the following.

\smallskip\noindent\emph{Formula 17.1} (program \key{paid}) has only the names of $17$ payments and the groups (F1) to (F5). It says that they are a signed order without a four-cap. This proves Proposition~\ref{seventeen}: if there is a signed order with $17$ or more points and without a four-cap, we take $17$ of its points and call all of them paid. Then (P1) to (P3) hold.

\smallskip\noindent\emph{Formula 16.1} (\key{overlap}) has names for $d$, $f$ and the two arms. The remote points are unpaid, and the other points of the arms may be payments. For each payment between $d$ and $f$ there are the signs \eqref{between}, and at least two of these payments are in $H_0$. The mark $d$ comes before the payment $12$ and $f$ after the payment $3$, since two points of $H_0$ lie between them. The program writes the groups (F1) to (F5) and (F8) for the guards of $H_0$. The groups (F10) to (F14) are not used, because the payments come after $d$. For each unpaid name the program writes Lemma~\ref{fourcap}. Here the remote point $w_0$ of the arm into $d$ is not the last point of such a four-cap. Indeed, let $w$ be the first payment after $d$. By \eqref{between} $w_0,\dots,w_3,d,w$ is a six-cup in the same order. If a four-cap of three payments and $w_0$ ended at $w_0$, then by nonextension it could be extended by $w_1$ to a five-cap that starts at a payment, against (P2). In the same way the last payment before $f$ together with the arm from $f$ is a six-cup, and the remote point of this arm is not the first point of such a four-cap.

\smallskip\noindent\emph{Formula 16.2} (\key{triple}) has one mark $c$ and the two arms. It uses the groups (F1) to (F5) and the parts of (F9) to (F14) that do not need the guards in the full order. For each payment there are variables for the two conditions in the definition of $H_0$, which have their true values, and a variable that says that the payment is \emph{selected}. A selected payment is in $H_0$. The clauses do not say that every point of $H_0$ is selected. This is important: every selected payment is assigned to $c$, and the last selected payment is directly in front of $c$, in the sense that the next payment comes after $c$. The configuration says that the set $G_1$ in front of $c$ contains at least three points of $H_0$, and that its first and its last point are in $H_0$. There may be other points of $H_0$. We select exactly the points of $H_0$ in $G_1$. Then all clauses hold. The last clause says that three selected payments are assigned to $c$.

\smallskip\noindent\emph{Formulas 16.3 and 16.4} (\key{sixteen}). Only the arm into the first mark and the arm from the last mark have names. The other arms are used through $\mathsf P$ and $\mathsf Q$, whose rules (F13) and (F14) do not need the names. Each point of $H_0$ is assigned to a mark, except those between the second and the third mark in 16.4. No mark has three assigned users, since the sets in front of the marks contain at most two points of $H_0$. In 16.3 $H_0$ has six points, in 16.4 at least six. The program writes Lemma~\ref{fourcap} for all unpaid names. If the four-cap starts with a mark $j$ and $h$ and there is an arm into $j$, then $\mathsf P(j,h)$, since the sign with $w_3$ is positive by the lemma. The remote point $w_0$ of the first arm is excluded as the last point of a four-cap of $w_0$ and three payments. To see this, let $x$ be the last user of the first mark $j$. We exchange $x$ and $j$. Then $w_0,\dots,w_3,j,x$ is a six-cup. The four-cap consists of $w_0$ and points before $w_0$. They come before the set in front of $j$, so they are not moved, and it is still a four-cap. By nonextension $w_1$ extends it to a five-cap that starts at a payment, against (P2). The remote point of the last arm is excluded as the first point, because the last user of the last mark and this arm form a six-cup in the given order. In 16.4 there are also (F8) for the guards of $H_0$, the early orientation, and the statement that the second mark has the second or the third point of $H_0$ as its user, with the mirror statement for the third mark.

\smallskip\noindent\emph{Formulas 15.1 to 15.5} (\key{fifteen}) have names for all arms of the configuration, that is, for two arms in 15.1 and 15.2 and for four arms in the others. The remote points are unpaid, and the other points may be payments. There are the early orientation, $|H|\ge5$, and in 15.3 to 15.5 the statement \eqref{extension}. In 15.5 the marks $c$ and $e$ are the first and the second mark of the same user.

\smallskip\noindent\emph{Formulas 14.1 to 14.3} (\key{fourteen}) use the placement of Lemma~\ref{labels}, so there are no sets in front of the marks. They contain:
\begin{itemize}
\item the order of the marks, one user for each mark, $r<s$, $u<v$, $r\le u$, $s\le v$, and Lemma~\ref{threshold}(iii), where $f<c$ follows if there is a point $w$ of $H$ as described there,
\item Lemma~\ref{labels}(ii) and (iii) and Lemma~\ref{cross} for all labels,
\item Lemma~\ref{armfacts}(ii) in the following form: let the payment $w$ and the unpaid $h$ be on the same arm, and let $(x,k)$ be one of the labels. If $w<h$ and $x\le w$, then $k<h$, since $k\le R(x)\le R(w)<h$. If $h<w$ and $w\le x$, then $h<k$,
\item a paid remote point $w$ satisfies $w<r$ on an arm into $a$ or $c$ and $w>v$ on an arm from $f$ or $d$, and the next point of the arm is unpaid. The remote point of the arm from $z$ is unpaid,
\item Lemma~\ref{persist} for the points $w$ of $H$ that come before $r$ and for all payments $w$ after $v$: if $\mathsf D(w)$ holds, no six-cup goes from $w$ to an unpaid point. The clauses contain the condition $\mathsf D(w)$, which a payment after $v$ need not satisfy. By Lemma~\ref{threshold}(iv) $R(w)<p$ for the first ones, and all marks are at least $p$. For the others there is no label $(x,j)$ with $x\ge w$. So $q(w)=R(w)$ in both cases,
\item $|H|\ge4$, and in 14.1 and 14.2 $|H|=4$. If $|H|=4$, then $H=H_0$. The early orientation, except in 14.2.
\end{itemize}
Marks of different directions may have the same user, and in 14.2 the marks $d$ and $z$ have the same user $v$. In these cases there is no statement about five-cups between them. The places of the marks are also bounded: since no user has a rank larger than $n-3$, every mark comes before the payment $n-2$, by Lemma~\ref{labels}(ii).

Formula 14.3 contains in addition:
\begin{itemize}
\item the bounds of Lemma~\ref{outside}, and $s\le u$ if $m\ge5$. The proof of this lemma gives $s\le y_2\le y_{m-3}\le u$ in this case,
\item Lemma~\ref{visible}: if a remote point $w$ is paid, then the arm with $w$ replaced by the remote point $t$ of the other arm is an arm. So its triples are positive, and the statements in (F12) hold for it. Moreover $[w,t,w_1]=-$. Indeed, consider an arm into a mark. In the right extreme order the arm with $w$ and its owner in the flow form a six-cup (Lemma~\ref{threshold}(ii)). This owner is meant here, and not the user of the mark. The arm with $t$ in place of $w$ and this owner form a six-cup, too, that starts with $t,w_1$. So $[w,t,w_1]=-$ by nonextension. Since $w<t<w_1$ in all orders of the class, the sign is the same in the order that the formula describes. For an arm from a mark we use the left extreme order,
\item no $y\in H$ with $y<s$ and $y\ne r$ extends the arm from $f$ or from $d$. Otherwise there is a six-cup from $y$ to an unpaid point, if we replace the remote point where necessary, and Lemma~\ref{dandf}(ii) gives $f\le R(y)$ or $d\le R(y)$. But $R(y)<c\le f<d$ by the choice of $r$ and $s$. The mirror statement holds for $y>u$, $y\ne v$ and the arms into $a$ and $c$,
\item if $x$ is the last payment before a mark $j$, then $x$ is the user of a mark that is not later than $j$. This follows from Lemma~\ref{labels}(ii) for the user of $j$.
\end{itemize}
The second item is the \emph{replacement rule} and the third one the \emph{priority rule}. We do not know a proof without them. In the case $c=f$ and $|H|=5$ the statement is satisfiable in the encoding of Section~\ref{another} if the replacement rule is omitted. A reader who writes another program for 14.3 should include both.

\smallskip\noindent\emph{Formulas 13.1 to 13.6} (\key{thirteen}) use the placement of Lemma~\ref{blocks} with sets of one point. All four arms have names. The users are points of $H$ with the numbers in the configuration, counted from both ends. In 13.1 and 13.2 $|H|=4$, in 13.3 and 13.4 $|H|\ge5$, and in 13.5 and 13.6 $|H|\ge4$. The payments on an arm are in $H$, except on the first arm in 13.6. The arm from $d$ contains no payment, and the arm from $f$ none except the last point of $H$, by Lemma~\ref{armfacts}(iii). In 13.4 to 13.6 the arm into the mark of $x_1$ (in 13.6 the arm into the mark of $x_2$) contains no payment. In 13.2 a paid remote point is the first point of $H$, the next point is unpaid, and this happens only if $y_1=x_2$. The early orientation is used in 13.5 only.

\smallskip\noindent\emph{Formulas 13.7 and 13.8} (\key{thirteen\_three}) are written like 14.1 and 14.2, with the six pairs \eqref{sixpairs} and $H=H_0$. The remote points of the arms into $a$ and $c$ are unpaid unless $r=x_2$. The early orientation is used in 13.7 only.

\smallskip\noindent\emph{Formulas 12.1 to 12.6} (\key{twelve}) are written like 13.1 to 13.5. The arms into the first two marks and from the last two marks have names. The other arms are used through $\mathsf P$ and $\mathsf Q$. The arm into the first mark and the arm from the last mark contain no payment. The arm into the second mark contains none except $x_1$, and the arm from the last mark but one none except $x_m$. The early orientation is used. Table~\ref{users} gives the assigned users for 12.1 to 13.6. In 12.6 with $m=8$ the point $x_4$ is not an assigned user. It comes between the third and the fourth mark.

The formula 12.3 is about $m=4$ and has four marks. For $m=5$ and $m=6$ the statement with only the marks $j_1,j_2,j_{m-1},j_m$ is satisfiable in the encoding of Section~\ref{another}. So 12.4 to 12.6 have more marks. This is a remark on these formulas. It does not show that every proof needs the additional marks.

\begin{table}[!ht]
\centering\footnotesize
\begin{tabular}{@{}l@{\quad}l@{\quad}l@{\quad}l@{}}
\toprule
formula & $m$ & marks & assigned users in the order of the marks\\
\midrule
12.1 & $3$ & $a<c=f<d$ & $x_1,x_2,x_3$\\
12.2 & $3$ & $a<c<f<d$ & $x_1,x_2,x_2,x_3$\\
12.3 & $4$ & four & $x_1,x_2,x_3,x_4$\\
12.4 & $5$ & five & $x_1,x_2,x_3,x_4,x_5$\\
12.5 & $6$ & six & $x_1,x_2,x_3,x_4,x_5,x_6$\\
12.6 & $7,8$ & seven & $x_1,x_2,x_3,x_{m-3},x_{m-2},x_{m-1},x_m$\\
\addlinespace
13.1 & $4$ & $a<c=f<d$ & $y_1,x_3,x_4$ with $y_1\in\{x_1,x_2\}$\\
13.2 & $4$ & $a<c<f<d$ & $y_1,x_3,x_3,x_4$ with $y_1\in\{x_1,x_2\}$\\
13.3 & $\ge5$ & $a<c<f<d$ & $x_2,x_3,x_{m-1},x_m$\\
13.4 & $\ge5$ & $a<c<f<d$ & $x_1,x_3,x_{m-1},x_m$\\
13.5 & $\ge4$ & $a<c<f<d$ & $x_1,x_2,x_{m-1},x_m$\\
13.6 & $\ge4$ & $p<a<f<d$ & $x_1,x_2,x_{m-1},x_m$\\
\bottomrule
\end{tabular}
\medskip
\caption{The assigned users in the formulas that use Lemma~\ref{blocks} with sets of one point. The points of $H$ are $x_1<\dots<x_m$.}\label{users}
\end{table}

\smallskip\noindent\emph{Formulas 12.7 and 12.8} (\key{twelve\_two}). The user of $a$ and $f$ is the first point of $H$ and that of $c,d$ (and $z$) the second one, and $H$ has two points. The payments on the arms are as described before the configurations. In 12.8 $\min(a,f)$ comes directly after $x$, the next payment comes after $f$, $d$ comes directly after $y$, and the next payment comes after $z$. The early orientation is used in 12.7 only. The five-cups between the marks $a,f$ and the marks $c,d,z$ are excluded, in both directions. A six-cup that ends at a mark is excluded only if it starts before the user.

\subsection{The runs}\label{runs}
The formulas have $78{,}254{,}006$ clauses together. Table~\ref{ledger} gives the sizes, and Table~\ref{hashes} gives the SHA-256 of each file. All $29$ formulas were refuted three times by AI systems of Mack Grenfell and once by AI systems of Wilhelm Klopp. The three runs used CaDiCaL 3.1.1 \cite{Cad}, the option \key{{-}{-}seed=0}, and for the formulas 13.1, 13.2, 13.5 to 13.8, 14.1 and 14.2 also \key{{-}{-}plain}.

The folder \key{check} that belongs to this paper contains the programs, the table and one script. The script writes a formula, compares it with the table, solves it, and replays the certificate with the program \key{es7.py}. This program checks each derived clause from the clauses before it and does not trust the solver.

\emph{The run with this folder.} The script was started for all $29$ formulas, with a copy of the folder that was not changed during the run. All $29$ formulas have the SHA-256 of Table~\ref{hashes}, all are unsatisfiable, and all certificates were accepted, with $16{,}989{,}377$ steps together. The run took place on 26 December 2026 on one computer, with Apple clang 17.0.0, Python 3.10.9 and CaDiCaL 3.1.1. After the start of the run some names of variables and comments in \key{triple} were changed, and the way in which the script records its results. The formulas are the same. The script also rejected five damaged copies of the certificate for 17.1. The table lists the number of steps for each formula. A step is a derived clause. The steps are a property of the certificate and not of the formula. Another version or another option of the solver can give a certificate with another length, and it proves the same if it is accepted.

\emph{The two earlier runs.} Each formula was refuted for the first time when it was found. After that all $29$ were written, solved and replayed again in one run. In the second run two programs, other than \key{es7.py}, replayed each certificate. For the first one our records name both programs for the $24$ formulas with $12$ to $15$ payments, and one program for the other five. The numbers of steps are those of Table~\ref{ledger}. These two replay programs and the certificates are not in the folder, so a reader cannot repeat these runs from it. For the folder the comments were rewritten, parts that are not used were removed, and four versions of the header were merged into one. All $29$ files are the same as before, byte for byte. This compares the formulas. It is not a check that they are unsatisfiable.

\emph{The run by another author.} AI systems of Wilhelm Klopp built all $29$ formulas from the programs, with the same SHA-256, refuted them in solver runs of their own and replayed the certificates. We have their table with the time, the number of steps and the SHA-256 of the certificate for each formula. For $14$ of the formulas the number of steps differs from Table~\ref{ledger}. The formulas are the same, so this is no second encoding.

\begin{table}[!ht]
\centering\footnotesize
\begin{tabular}{@{}l@{\quad}l@{\quad}r@{\quad}r@{\quad}r@{}}
\toprule
formula & program and parameters & variables & clauses & steps\\
\midrule
$17.1$ & \key{paid 17} & $5{,}033$ & $53{,}381$ & $36{,}485$\\
\addlinespace
$16.1$ & \key{overlap 16 2} & $34{,}040$ & $809{,}564$ & $325{,}531$\\
$16.2$ & \key{triple 16 1 4 3} & $25{,}571$ & $751{,}708$ & $202{,}418$\\
$16.3$ & \key{sixteen 6} & $36{,}371$ & $892{,}481$ & $140{,}338$\\
$16.4$ & \key{sixteen 7} & $38{,}720$ & $960{,}225$ & $429{,}067$\\
\addlinespace
$15.1$ & \key{fifteen 1} & $21{,}247$ & $560{,}260$ & $17{,}643$\\
$15.2$ & \key{fifteen 2} & $23{,}415$ & $639{,}291$ & $266{,}385$\\
$15.3$ & \key{fifteen 3} & $62{,}318$ & $2{,}770{,}563$ & $175{,}409$\\
$15.4$ & \key{fifteen 4} & $64{,}731$ & $2{,}863{,}131$ & $597{,}461$\\
$15.5$ & \key{fifteen 5} & $66{,}793$ & $3{,}025{,}505$ & $538{,}023$\\
\addlinespace
$14.1$ & \key{fourteen 1}$^{*}$ & $73{,}611$ & $3{,}809{,}139$ & $251{,}305$\\
$14.2$ & \key{fourteen 2}$^{*}$ & $125{,}926$ & $8{,}861{,}877$ & $408{,}063$\\
$14.3$ & \key{fourteen 3} & $68{,}852$ & $3{,}333{,}656$ & $3{,}618{,}045$\\
\addlinespace
$13.1$ & \key{thirteen 1}$^{*}$ & $51{,}937$ & $2{,}130{,}864$ & $155{,}414$\\
$13.2$ & \key{thirteen 2}$^{*}$ & $55{,}756$ & $2{,}344{,}980$ & $158{,}604$\\
$13.3$ & \key{thirteen 3} & $51{,}750$ & $2{,}031{,}551$ & $864{,}210$\\
$13.4$ & \key{thirteen 4} & $51{,}166$ & $1{,}970{,}269$ & $1{,}101{,}034$\\
$13.5$ & \key{thirteen 5}$^{*}$ & $53{,}201$ & $2{,}122{,}203$ & $302{,}607$\\
$13.6$ & \key{thirteen 6}$^{*}$ & $48{,}803$ & $1{,}772{,}579$ & $225{,}533$\\
$13.7$ & \key{thirteen\_three 1}$^{*}$ & $75{,}473$ & $4{,}343{,}997$ & $615{,}180$\\
$13.8$ & \key{thirteen\_three 2}$^{*}$ & $115{,}331$ & $7{,}949{,}631$ & $316{,}124$\\
\addlinespace
$12.1$ & \key{twelve 1} & $46{,}637$ & $1{,}804{,}415$ & $207{,}088$\\
$12.2$ & \key{twelve 2} & $50{,}095$ & $1{,}974{,}502$ & $546{,}882$\\
$12.3$ & \key{twelve 3} & $47{,}679$ & $1{,}800{,}860$ & $352{,}071$\\
$12.4$ & \key{twelve 4} & $48{,}556$ & $1{,}777{,}349$ & $721{,}119$\\
$12.5$ & \key{twelve 5} & $49{,}245$ & $1{,}734{,}122$ & $778{,}826$\\
$12.6$ & \key{twelve 6} & $49{,}735$ & $1{,}670{,}238$ & $345{,}189$\\
$12.7$ & \key{twelve\_two 1} & $73{,}540$ & $4{,}300{,}725$ & $902{,}592$\\
$12.8$ & \key{twelve\_two 2} & $121{,}500$ & $9{,}194{,}940$ & $2{,}390{,}731$\\
\midrule
sum & & & $78{,}254{,}006$ & $16{,}989{,}377$\\
\bottomrule
\end{tabular}
\medskip
\caption{The $29$ formulas. The steps are the derived clauses in the certificates. They are the same in the two earlier runs and in the run with this folder. The output file is a further argument of the programs, before the parameters. An asterisk means that the solver was run with \key{{-}{-}plain}.}\label{ledger}
\end{table}

\begin{table}[!ht]
\centering\footnotesize
\begin{tabular}{@{}l@{\quad}l@{}}
\toprule
formula & SHA-256\\
\midrule
$17.1$ & \hash{938234c94534e729d66dd6411379262b7a96fd546741b5dac4f76e2bda81f3f2}\\
$16.1$ & \hash{17626b70645d107d4669e5da7b69cb421f31ca6e511799473d738dafa8bcc448}\\
$16.2$ & \hash{70eadc015a4fccec6cfc28635d170c197de3918241ce66b4ab4236aff091007e}\\
$16.3$ & \hash{5df45cbc9f6f35ac01cb0e0430f7c6e896af68bbc8ba46f30cec780f0923319a}\\
$16.4$ & \hash{fa095066a3cfe26590131b8f62b584594d2b0bddffa7c0eab6d5334b1027a109}\\
$15.1$ & \hash{0814aceaaa78f6672ac6350073664ccad5602d972ff1d4d7aae6c6428c7327d7}\\
$15.2$ & \hash{9dd7d45e50874472b07e838fcfbc1b474eb7bcf82273c0de34ec778f9a593dab}\\
$15.3$ & \hash{3b1ed3227a66b90fe6fd42a6a75d7fce8b6534891db55b561986ce414ea54ad5}\\
$15.4$ & \hash{ab685b8433721c9e50e166b2dcd985692b434dc40fa167efa60cb519db108715}\\
$15.5$ & \hash{16f24ada85c20ae780280b51bca7534cc8d7a6a00c52aa61ca74ad35ee2bb71e}\\
$14.1$ & \hash{1bb93680ddd9fa89a6ee144ba5dca58e461c45d7b96fb92c2efe152a56cb05fe}\\
$14.2$ & \hash{11fa28280feed8aad5f416361a32c6775b223d3b41d05ea23e225746583dd75e}\\
$14.3$ & \hash{67ef3760248904fb68527d0b30e253ace607ba69e6ab37eb2bb578e3ae1edf90}\\
$13.1$ & \hash{9e55e8ab03597c60cfbba3013a98ca293dad6b4fece733e77ccf02015e40a5f2}\\
$13.2$ & \hash{4cb2c9e0aa88976133971051fa873b3e63d979977b20268398e0df9dc0f7dbc1}\\
$13.3$ & \hash{603859f26ed3aba956c5e0b4b851fb01ca75b321b256e8baca58010810322fb1}\\
$13.4$ & \hash{b3b5c9c7966b083519d5fbbbf6ceee54f347d408647d04d493ace05ef6e64ebb}\\
$13.5$ & \hash{911c854edb1c079962e916356ff3a9cb6ef59676645f837d3ca5e86276a52e35}\\
$13.6$ & \hash{eb9b8eff204e7f69dde6a197f275815bf89fbd7ed59023584785c7b6fb46f1f2}\\
$13.7$ & \hash{5b83e8313448c13303f36de1885e243aa7513588f689654459484c3bb8928756}\\
$13.8$ & \hash{bfe187c07ee24bc90393a2357cd79d80f00bc64eb91d50046554bc7cd645ef0c}\\
$12.1$ & \hash{9541b35352021b28c475de32b0773a6c38ff0c094a7211f44b1a58f450f6113b}\\
$12.2$ & \hash{2e517a081354295c0e1cf1bf5e46b7cfbb85201c43bb9dce4dbadf3e46f6e9af}\\
$12.3$ & \hash{dafbda36d23cd89b78d482b13375c0d4a442ec0992dfc788913121508d2f6ce8}\\
$12.4$ & \hash{91206d58630eead931bb3c3a537111467969d0fc0120ddfb631ff4f4e9e68260}\\
$12.5$ & \hash{e8782201b796af233bb89045ef57a34b1b0efe1101e5fc35335666cad4d4a77f}\\
$12.6$ & \hash{6439bdd2ebf5cedc706c21d294f350742954057c89360fa6f85021c2ea7f1108}\\
$12.7$ & \hash{4f9c8e693dc2c19c22547050dcdf6926043ccc1390609235aeffeab6763e9b6a}\\
$12.8$ & \hash{3e64c607764654d9bb50aff9ed4c19a7a14322953c03da080857f24c94299d21}\\
\bottomrule
\end{tabular}
\medskip
\caption{The SHA-256 of the $29$ formulas.}\label{hashes}
\end{table}

\subsection{Controls}\label{controls}
A formula could be unsatisfiable because of a mistake in a program. The following tests are meant to find such mistakes.
\begin{itemize}
\item \emph{Reading the sources.} An AI system that had not written the programs compared each group of clauses with the argument by hand and found a reason for all of them. When this text was written, the sources were read again against the groups (F1) to (F15).
\item \emph{Tests of single statements on small orders.} An AI system enumerated all orders with five and with six points and all their paid sets, for $K=4,5,6$. Here $K$ takes the place of $6$ in the rules for cups: there is no cup with $K+1$ points, a cup and a cap with the same ends have together at most $K+2$ points, and (P1) is about cups with $K$ points. The rules for caps are unchanged. Together these are $110{,}974$ states, of which $45{,}828$ belong to $K=6$, and $95{,}900$ exchanges, where an exchange to the right and its inverse are counted separately. Another AI system enumerated the case $K=6$ with a program of its own and found the same number of states. The rules for exchanges, guards and drops hold in all of them. Random larger examples were tested for the statements on extreme orders, cuts, networks and placements. In none of the random examples was a flow of value two needed. So these tests say little about the difficult cases.
\end{itemize}

\subsection{Another encoding}\label{another}
An AI system of Mack Grenfell wrote all $29$ statements in a different way, from the working notes for this text and without opening the programs. The notes describe the clauses of the programs in words. It used $41$ formulas with $162{,}946{,}659$ clauses together: 14.3 is split into twelve cases by the order of the users and their places in $H$, and 15.5 was done in two versions. All are unsatisfiable, and the certificates were replayed with \key{es7.py}, with $28{,}657{,}342$ steps. It also refuted the negation of Lemma~\ref{ten} for $11$ to $16$ payments. For every statement there are satisfiable variants, with fewer payments or without one of the hypotheses, whose solutions were checked against the definitions.

In this encoding the set $H$ is described in three ways. For 16.1 to 16.4, 15.1 to 15.5, 14.1, 13.7, 12.7 and two cases of 14.3 the set $H_0$ is used in place of $H$. For 14.2, 13.8 and 12.8 the formula says that no other payment has both guards. For the rest $H$ is the full set. For the case $c=f$ of 14.3 and for seven of its cases with $c<f$ the replacement rule and the priority rule are used.

Four first versions of this encoding were satisfiable, for 12.8, 13.8, 14.3 and for 12.3 with more than four points of $H$. In each case the version had left out a hypothesis that the argument has: that $H$ is the full set, the additional marks, and the replacement rule. We mention these places in Section~\ref{exchange} and Section~\ref{single}. No case is missing, and no mistake was found.

This encoding takes the following from the text and does not derive it: that exchanges keep the rules, the orders in Lemmas~\ref{extreme}, \ref{blocks} and~\ref{labels}, the selections of six-cups for $14$, $13$ and $12$ payments, and Lemma~\ref{visible}. So it is a check of the formulas and not of the lemmas. It does not concern the three deletions, the paid set and the value of $b$ either. Because of a slip some of its clauses have one literal too many. This makes them weaker, so the refutations remain valid. Its author trusts 14.3 least, and after that 12.4 to 12.6. The programs are not in the folder.

\section{What was checked}\label{checks}
All checks were made by AI systems. No person has checked anything. This section is about Theorem~\ref{general}. What was checked for the bound $b=42$ is described in \cite[Section~14.6 and Appendix~A]{L}. There are three complete readings of the argument, made separately by AI systems of Mack Grenfell. One reader had the working notes from which this text was written. The other two had versions of this text. The reader of the notes also saw the report of an earlier partial reading. The two readers of the text saw no notes and no other report. AI systems of other authors read parts of the notes, see below.

\subsection*{The reading of the working notes}
This reader had the notes and the original programs, but not this text. Only for its last test, the one of the replacement rule, it also used the folder and Lemma~\ref{visible}. It found no error that breaks the proof. Where its remarks concern this text, they have been taken into account.

\smallskip\noindent\emph{What was checked.}
\begin{itemize}
\item \emph{The three deletions.} The reader wrote formulas of its own for the signs in the view from a hull vertex, without using the proofs. They cover the matching of two saturated triangles, the sign of three colours, the excluded pairs in Lemma~\ref{linked}, and the statements that correspond to Lemmas~\ref{transition}, \ref{fourth} and \ref{crossing} and Proposition~\ref{late}, with all types of third corners and with equal points allowed. All were unsatisfiable, as claimed. Several controls with an assumption removed were satisfiable. One of them is Proposition~\ref{late} without \eqref{qcc}. The remaining steps were read by hand.
\item \emph{Payments, exchanges and the count.} These parts were read by hand. The reader also compiled the Lean files that are described below.
\item \emph{The formulas.} The reader went through the sources of all $29$ formulas clause by clause and found no clause that is too strong. It wrote the $29$ files again and got the same SHA-256. It solved the formulas 17.1 and 16.2. For $13$ of the formulas a program tested all clauses with signs in the case that two names belong to the same point, and found no clause that fails.
\item \emph{Small examples.} The reader built signed orders with $6$ to $8$ payments and with the configurations 12.7, 12.8, 13.7, 13.8, 14.1, 14.2 and 15.5, and tested them against the programs, compiled for these numbers of payments. None of these $35$ orders was rejected. This is a direct test for clauses that are too strong. For the replacement rule in 14.3 the reader built $95$ orders with $8$ and $9$ payments in which a remote point is paid, at each of the four arms. No clause of the rule failed. For $568$ choices of arms the whole formula, written for this number of payments, was satisfied.
\end{itemize}
\emph{What was not checked.} The reader did not check any value of $b$. It did not solve the other $27$ formulas and did not replay any of the $29$ certificates. Its own formulas were solved without a proof check. For the configurations that are not in the list above there are no small examples. The reader trusts the meaning of the clauses for $13$ and $14$ payments least.

\subsection*{The first reading of this text}
This reader had only an earlier version of this paper and its folder. It found no error that breaks the proof. It asked for a major revision and would not certify the bound $58$ on the evidence it had: the run with the folder was not finished, and no certificates were supplied. The run is now finished. The certificates are still not archived. It asked for corrections, which have been made after the reading.

\smallskip\noindent\emph{What was checked.}
\begin{itemize}
\item \emph{The argument.} The reader derived it by hand again, from the four-sign rule to the count, including \eqref{slopes} and Lemma~\ref{heptagon}, which we only quote.
\item \emph{The formulas.} The reader compared all groups of clauses with the sources of the programs, and the tables in Section~\ref{formulas} with the table in the folder. It read the part of the script that checks certificates.
\item \emph{Small examples.} With a program of its own it tested single statements on all signed orders with five and six points and all their paid sets, on random larger orders, and on random sets of points, some of them with two saturated triangles. No statement failed.
\end{itemize}
\emph{What was not checked.} The reader took the $29$ refutations as given. It did not run a solver, the programs or the script, and it did not compute the SHA-256 of the formulas. It compared the statement for $b=42$ in \cite{L} with what is needed here, but did not check its proof. It did not see the Lean files. Its examples do not reach the difficult cases with $12$ to $14$ payments.

\subsection*{The second reading of this text}
This reader had a later version of this text, as a part of a longer manuscript, and its folder. It found no error that breaks the proof and no clause that is too strong. Its remarks on this part have been taken into account. The most important ones were these. In Lemma~\ref{dandf} an ordered sequence is meant and not a set. The rule (F6) for the ranks is a weak inequality. For a paid remote point the owner of the arm in the flow has to be kept apart from the user of the mark (Lemma~\ref{four}).

\smallskip\noindent\emph{What was checked.} The reader derived the argument by hand again and read all programs for the $29$ formulas clause by clause. With programs of its own it tested the statements on $178$ sets of points and on $1{,}123$ small signed orders, and it found the $45{,}828$ states of Section~\ref{controls} again.

\smallskip\noindent\emph{What was not checked.} It did not run a solver, did not replay a certificate and did not compute the SHA-256 of a formula. Its examples do not reach the difficult configurations with flows of value two or more. The corrections that followed were not read by this reader again.

\subsection*{Other checks}
\begin{itemize}
\item \emph{Partial readings.} Before this text was written, one AI system derived the three deletions again and rewrote them. Sections~\ref{view} to \ref{closing} follow its version. In a partial reading of the later sections it was noticed that a minimal state under exchanges and drops says nothing about the original order. This is why Theorem~\ref{eleven} is stated for a reachable state.
\item \emph{Tests for this text.} While writing we tested statements about the signs in one order with a SAT solver, by a new program that knows only the rules (S1) to (S3). The order of the points, where it is not given, and equalities between points were left open. In Lemmas~\ref{separation}, \ref{capfinite} and \ref{crossing} and Proposition~\ref{late} we took the assumptions that the proof has derived up to the point where it argues in one view. These proofs are indirect, so the assumptions have to be contradictory. In Lemmas~\ref{contain}, \ref{shorten} and \ref{splice} the assumptions can be satisfied, and we added the negation of the conclusion. All systems are unsatisfiable, as claimed. There were four controls, all of them satisfiable: the two cases of Lemma~\ref{separation} with $p<r$ in place of $r\le p$, Proposition~\ref{late} with $d=a_m$ without \eqref{qcc}, and Lemma~\ref{splice} without the negated conclusion. These tests do not cover the steps that compare different views. The certificates of these runs were not kept, and the program is not in the folder.
\item \emph{The three deletions in another encoding.} An AI system of Leo Ubbiali wrote every local lemma of the three deletions as a statement about signs, in an encoding of its own, with all relative orders and with equal points allowed. It also did this for Lemmas~\ref{shorten} and~\ref{splice}. These are $73$ formulas. All are unsatisfiable, and the certificates were replayed. A second program checked the meaning of each clause. The choice of the corners, the counts of deletions and the proof of Theorem~\ref{paid} from the lemmas were only read.
\item \emph{Readings by another author.} AI systems of Wilhelm Klopp, from more than one developer, read the working notes with the aim to find a mistake: the three deletions, the paid set, the exchanges and the cases. They found no mistake and asked for some missing reasons, which are now in the text. They also wrote the main contradictions of the three deletions and Lemmas~\ref{shorten} and~\ref{splice} as statements about signs. All were unsatisfiable, but these certificates were not replayed. They also read all programs for the $29$ formulas clause by clause and found no clause that is too strong.
\item \emph{Sharpness.} An AI system of Mack Grenfell computed the least number of deletions for $12{,}398$ random sets of points without a convex heptagon, with repetitions, and no set needed three. But there are sets that need three. The smallest one that we know has $21$ points. It was found by an AI system of Dave Askey, and other systems confirmed it. These data are not in the folder, and the proof does not use them.
\item \emph{Lean.} Theorem~\ref{paid}, the lemmas on exchanges and guards, and Lemma~\ref{move} were formalized in Lean~4 for abstract orders, in a slightly different form. The reader of the notes reports that Lean 4.37.1 accepts these files and that they use only the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. They are not part of the folder, and nothing in this paper relies on them.
\end{itemize}
The controls for the $29$ formulas and the second encoding are described in Sections~\ref{controls} and~\ref{another}.

\subsection*{What is not checked}
\begin{itemize}
\item No person has checked the argument, the programs or the runs.
\item No proof checker has checked the argument as a whole. The passage from points in the plane to signed orders, the three deletions, the networks, the cases, the count and the reasons in Section~\ref{formulas} have not been formalized.
\item The second encoding of the $29$ formulas takes the lemmas of Sections~\ref{exchange} to~\ref{places} from the notes.
\item The bound $b=42$ was not checked again for this paper. In particular no second encoding covers all of its formulas \cite[Section~14.6]{L}.
\end{itemize}

\subsection*{Data}
The public folder \href{https://github.com/macklpgr/convex-heptagon-58}{\key{convex-heptagon-58}} contains the ten programs that write the $29$ formulas, their table \key{ledger.tsv}, and the program \key{replay.py}. It writes and solves the formulas and replays the certificates with \key{es7.py}. The program \key{quick.py} is a quick test, which takes about a minute. The folder does not contain the certificates, the programs of the second encoding, the $73$ formulas for the three deletions, or the Lean files mentioned above. The formulas for the bound $42$ are in the folder \href{https://github.com/macklpgr/convex-heptagon-60}{\key{convex-heptagon-60}} of \cite{L}.

\section*{Contributions and use of AI}
The mathematics and the text were produced by AI systems run by the authors. AI systems found the proof and carried out the readings, encodings and replays that are described above. No person has checked the proof, and the paper has not been peer reviewed.
\begin{itemize}
\item \emph{Mack Grenfell}: GPT-6 Codex systems found the proof of $\ES(7)\le b+16$ and produced the $29$ formulas and the programs. GPT-6.3 Astra and Claude Opus~5.6 reviewed the argument, and Claude Opus~5.6 wrote the second encoding of the $29$ formulas. Claude Opus~5.6 wrote this text and the folder.
\item \emph{Wilhelm Klopp} (Claude Opus~5.6, GPT-6 Codex, Gemini~4 Neon and other systems): the bound $42$ with its formulas and its Lean proof, on which Theorem~\ref{main} rests. Readings of the proof of $b+16$ and of all programs for the $29$ formulas with the aim to find a mistake, and the replay of all $29$ formulas in runs of their own.
\item \emph{Leo Ubbiali} (Claude Opus~5.6): the encoding of the three deletions in $73$ formulas, with replayed certificates, and a reading of this part. Runs for the bound $42$ in an encoding of their own.
\item \emph{Dave Askey} (GPT-6 Codex and Claude Fable): the set of $21$ points that needs three deletions. A reading of the reduction for the bound $42$, a second program for its files, and runs for it.
\item \emph{James Robert Brisbourne} (Claude Opus~5.6): a second encoding for the weights $43$ to $46$ of the bound $42$, with runs, and a reading of its reduction.
\item \emph{Josh McStay} (Claude Opus~5 and~5.6): another encoding for the bound $42$, with runs.
\item \emph{Johann Klopp} (Claude Opus~5.6), \emph{Lorenz K\"obis} and \emph{Lukas Koebis}: the joint work of 24 and 25 December 2026 from which \cite{G} to \cite{L} and this paper came. Their parts are described there.
\end{itemize}

The authors are grateful to Carlos Rey Gonz\'alez \cite{RG} and Ali Uyar \cite{U}, on whose public work the bounds $44$ and $42$ depend, and to Michael Schroeder, who first proved the bound $25$ for points in the plane. The formulas T24 and Y12 are Uyar's. The reduction for the bound $22$ is Rey Gonz\'alez's. The idea to name points by diagrams is from a description by Jiho Lee, after Schroeder. See \cite[Section~14]{L} for the sources.

\end{document}